\documentclass[11pt,a4paper]{article}
\usepackage[top=23mm,bottom=22mm,left=20mm,right=20mm,headheight=15pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,array,graphicx,fancyhdr}
\usepackage[table]{xcolor}
\input{glyphtounicode}
\pdfglyphtounicode{Delta}{0394}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{bardbl}{2016}
\pdfglyphtounicode{mapsto}{21A6}
\def\PTdelims#1{%
  \pdfglyphtounicode{parenleft#1}{0028}\pdfglyphtounicode{parenright#1}{0029}%
  \pdfglyphtounicode{bracketleft#1}{005B}\pdfglyphtounicode{bracketright#1}{005D}%
  \pdfglyphtounicode{floorleft#1}{230A}\pdfglyphtounicode{floorright#1}{230B}%
  \pdfglyphtounicode{ceilingleft#1}{2308}\pdfglyphtounicode{ceilingright#1}{2309}}
\PTdelims{big}\PTdelims{Big}\PTdelims{bigg}\PTdelims{Bigg}

\pdftrailerid{}
\newcommand{\PTlink}[2]{\leavevmode\pdfstartlink attr{/Border [0 0 0]} user{/Subtype /Link /A << /S /URI /URI (\pdfescapestring{#1}) >>}#2\pdfendlink}
\makeatletter
\newbox\PTbox
\newif\ifPTopen
\def\PTbold{b}\def\PTboldx{bx}
\protected\def\PTchar#1#2#3#4{%
  \leavevmode
  \ifPTopen\else\ifnum#1=1 \else\hskip0pt plus .025em\relax\fi\fi
  \ifnum#1=2 \PTopentrue\else\PTopenfalse\fi
  \begingroup
  \ifx\f@series\PTbold \def\PTstyle{B}\def\PTid{#4}%
  \else\ifx\f@series\PTboldx \def\PTstyle{B}\def\PTid{#4}%
  \else\edef\PTsf{\sfdefault}%
    \ifx\f@family\PTsf \def\PTstyle{S}\def\PTid{#3}%
    \else\def\PTstyle{R}\def\PTid{#2}\fi
  \fi\fi
  \edef\PTkey{PTglyph@\PTstyle @\PTid}%
  \ifcsname\PTkey\endcsname\else
    \setbox\PTbox=\hbox to 10bp{\vrule width0pt height8.8bp depth1.2bp%
      \pdfliteral{BT /TC 10 Tf <\PTid> Tj ET}\hss}%
    \immediate\pdfxform resources{/Font << /TC \csname PTfont\PTstyle\endcsname\space >>}\PTbox
    \expandafter\xdef\csname\PTkey\endcsname{\the\pdflastxform}%
  \fi
  \resizebox{\f@size pt}{!}{\pdfrefxform\csname\PTkey\endcsname\relax}%
  \endgroup}
\makeatother

\begingroup
\immediate\pdfobj stream attr {/Subtype /CIDFontType0C /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\PTfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /PTMCUB+PTSerifTC
/Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 80
/CapHeight 740 /ItalicAngle 0 /FontFile3 \PTfile\space >>}
\edef\PTdescriptor{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType0 /BaseFont /PTMCUB+PTSerifTC
/CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >>
/DW 1000 /FontDescriptor \PTdescriptor\space >>}
\edef\PTcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /PTUCSR def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
96 beginbfchar
<057B> <3000>
<F64C> <3001>
<F64D> <3002>
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<2527> <4E00>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2545> <4E14>
<2554> <4E1F>
<255D> <4E26>
<2565> <4E2D>
<256D> <4E32>
<2578> <4E3B>
<2585> <4E45>
<258E> <4E4B>
<2591> <4E4E>
<25A0> <4E58>
<25A6> <4E5D>
<25A9> <4E5F>
<25DE> <4E86>
<25E5> <4E8C>
<25EE> <4E92>
<25F0> <4E94>
<25F9> <4E9B>
<260B> <4EA4>
<260F> <4EA6>
<2617> <4EAB>
<2633> <4EBA>
<2639> <4EC0>
<2648> <4ECB>
<264C> <4ECD>
<2657> <4ED6>
<265A> <4ED8>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<2687> <4EF6>
<268D> <4EFB>
<2691> <4EFD>
<26D2> <4F30>
<26D7> <4F34>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FC> <4F4E>
<26FD> <4F4F>
<2703> <4F54>
<2704> <4F55>
<270E> <4F5C>
<2715> <4F60>
<2731> <4F75>
<2743> <4F7F>
<274F> <4F86>
<2755> <4F8B>
<276D> <4F9B>
<2771> <4F9D>
<27A5> <4FBF>
<27AE> <4FC2>
<27D6> <4FDD>
<27EF> <4FEE>
<281E> <500B>
<2822> <500D>
<2828> <5011>
<282A> <5012>
<2832> <5016>
<2839> <5019>
<2874> <503C>
<2886> <5047>
<F236> <504F>
<28A9> <505A>
<28AD> <505C>
<28DA> <5074>
<28DD> <5076>
<291D> <5099>
<2951> <50B3>
<2974> <50C5>
<29D7> <50F9>
<2A2C> <512A>
<2A5A> <5141>
<2A5D> <5143>
<2A61> <5145>
<2A65> <5148>
<2A92> <5165>
<2A96> <5167>
<F243> <5168>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
endbfchar
96 beginbfchar
<2AB1> <5176>
<2ACE> <518D>
<2B74> <51F8>
<2B78> <51FA>
<2B7D> <51FD>
<2B8D> <5206>
<2B8F> <5207>
<2BA2> <5217>
<2BB4> <5224>
<2BB5> <5225>
<2BBC> <5229>
<2BBD> <522A>
<2BC5> <5230>
<2BCE> <5236>
<2BCF> <5237>
<2BD6> <523B>
<2BE6> <5247>
<2BEE> <524D>
<2C03> <525B>
<2C1D> <5269>
<2C2F> <5272>
<2C35> <5275>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2C88> <52A9>
<2CC8> <52D5>
<F263> <5305>
<2D32> <5316>
<2D78> <5339>
<2D8C> <5340>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D96> <534A>
<2DCA> <5370>
<2DCE> <5373>
<2DDC> <537B>
<2E0C> <539F>
<2E3D> <53BB>
<2E4A> <53C3>
<2E52> <53C8>
<2E53> <53C9>
<F273> <53CA>
<2E58> <53CD>
<2E64> <53D6>
<2E66> <53D7>
<2E7A> <53E3>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2EA3> <5404>
<2EA7> <5408>
<2EAB> <540C>
<2EAC> <540D>
<2EB1> <5411>
<2ED0> <5426>
<2EDC> <542B>
<2F0F> <544A>
<2F39> <5468>
<2F57> <547D>
<2F6A> <548C>
<2FEE> <54EA>
<3053> <552F>
<308C> <554F>
<3129> <55AE>
<3271> <5668>
<32FA> <56B4>
<3342> <56DB>
<3346> <56DE>
<334A> <56E0>
<3373> <56FA>
<338A> <5708>
<3396> <570D>
<339F> <5713>
<33A3> <5716>
<33BC> <5728>
<33C6> <5730>
<33E5> <5747>
<3447> <578B>
<34BB> <57DF>
<34E7> <57F7>
<34EB> <57FA>
<3549> <5831>
<354D> <5834>
<356A> <584A>
<35FD> <589E>
<3658> <58D3>
<36CF> <5916>
<36D3> <591A>
<36D7> <591C>
<36DC> <5920>
<36E6> <5927>
<36EA> <5929>
endbfchar
96 beginbfchar
<36F5> <5931>
<3712> <5947>
<372F> <5957>
<3777> <5979>
<3781> <597D>
<378D> <5982>
<3841> <59CB>
<3BEC> <5B50>
<3BF5> <5B57>
<3BF7> <5B58>
<3C08> <5B64>
<3C2B> <5B78>
<3C42> <5B83>
<3C50> <5B89>
<3C56> <5B8C>
<3C73> <5B9A>
<3C82> <5BA3>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3D0E> <5BE6>
<3D17> <5BE9>
<3D1B> <5BEB>
<3D1E> <5BEC>
<3D44> <5C01>
<3D48> <5C04>
<3D4F> <5C07>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5C> <5C0E>
<3D5D> <5C0F>
<3D62> <5C11>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DA5> <5C3A>
<3DAA> <5C3E>
<3DAC> <5C40>
<3DEA> <5C64>
<3DFB> <5C6C>
<3FD2> <5D4C>
<411B> <5DE5>
<411C> <5DE6>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<4143> <5E03>
<4181> <5E2D>
<4190> <5E36>
<41EE> <5E73>
<41EF> <5E74>
<4203> <5E7E>
<4222> <5E8F>
<4248> <5EA6>
<424A> <5EA7>
<4251> <5EAB>
<42F6> <5EF6>
<42FF> <5EFA>
<4324> <5F0F>
<432F> <5F15>
<4356> <5F27>
<4373> <5F35>
<4377> <5F37>
<43CD> <5F62>
<43E7> <5F71>
<4409> <5F85>
<4410> <5F8B>
<4413> <5F8C>
<441A> <5F91>
<4422> <5F97>
<442D> <5F9E>
<443E> <5FA9>
<4458> <5FB5>
<446F> <5FC3>
<4471> <5FC5>
<44AE> <5FEB>
<44E2> <600E>
<4509> <6027>
<4533> <6046>
<4579> <6070>
<464B> <60F3>
<4680> <610F>
<46EF> <614B>
<4734> <616E>
<477E> <6191>
<47E4> <61C9>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<491B> <627E>
<491D> <627F>
<492E> <628A>
<4942> <6298>
<4958> <62AC>
endbfchar
96 beginbfchar
<4966> <62B5>
<496E> <62BD>
<F320> <62D2>
<4991> <62D3>
<49B3> <62EC>
<49CF> <6301>
<49D7> <6307>
<49DD> <6309>
<4A9F> <6388>
<4AA0> <6389>
<4AAE> <6392>
<4AC7> <63A1>
<4AD0> <63A5>
<4AD4> <63A7>
<4AD6> <63A8>
<4B12> <63CF>
<4B13> <63D0>
<4B16> <63D2>
<4B29> <63DB>
<4B7C> <640D>
<4C06> <6458>
<4CA5> <64B0>
<4CD1> <64C7>
<4CD6> <64CB>
<4CDB> <64CE>
<4CF7> <64DA>
<4D2F> <64F4>
<4D34> <64F7>
<4DB1> <652F>
<4DBB> <6536>
<4DC0> <6539>
<4DC8> <653E>
<4DD0> <6545>
<4DD4> <6548>
<4DEA> <6557>
<4E11> <6574>
<4E1B> <6578>
<4E35> <6587>
<4E54> <6599>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4EB5> <65CF>
<4EC4> <65D7>
<4EDD> <65E2>
<4EE3> <65E5>
<4EE8> <65E9>
<4F20> <660E>
<4F2A> <6613>
<4F3A> <661F>
<4F3C> <6620>
<4F52> <662F>
<4F6C> <6642>
<4F8E> <665A>
<4FAB> <666E>
<4FAD> <666F>
<5089> <66F4>
<5091> <66F8>
<509D> <66FF>
<50A1> <6700>
<50A8> <6703>
<50B3> <6709>
<50D3> <671B>
<50DA> <671F>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<5123> <6750>
<5135> <675F>
<5163> <677F>
<518F> <679A>
<5191> <679C>
<51B4> <67B6>
<51DC> <67D0>
<51FC> <67E5>
<5279> <6838>
<527B> <6839>
<527E> <683C>
<528E> <6846>
<5293> <6848>
<5317> <689D>
<533A> <68AF>
<5375> <68D2>
<549E> <6975>
<553E> <69CB>
<55CC> <6A19>
<55DE> <6A21>
<55E0> <6A23>
<5603> <6A39>
<564B> <6A5F>
<56A5> <6A94>
<56C1> <6AA2>
<56ED> <6ABB>
<E5A7> <6B04>
<5784> <6B0A>
endbfchar
96 beginbfchar
<57AE> <6B20>
<57B1> <6B21>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<584F> <6B77>
<5850> <6B78>
<58AB> <6BB5>
<58E0> <6BCD>
<58E4> <6BCF>
<58F1> <6BD4>
<5993> <6C38>
<599E> <6C42>
<59F3> <6C7A>
<5A18> <6C92>
<5A59> <6CBF>
<5A77> <6CD5>
<5B08> <6D3B>
<5B12> <6D41>
<5B6F> <6D88>
<5BB3> <6DB5>
<5C24> <6DF1>
<5C31> <6DF7>
<5C35> <6DFA>
<5C46> <6E05>
<5C61> <6E1B>
<5C80> <6E2C>
<5D22> <6E90>
<5D2B> <6E96>
<5DEF> <6EFF>
<5E0C> <6F0F>
<5E17> <6F14>
<6125> <70BA>
<61E5> <7121>
<620F> <7136>
<6276> <7167>
<644E> <7246>
<6450> <7247>
<6453> <7248>
<64AC> <7279>
<6517> <72C0>
<65A0> <731C>
<6628> <7368>
<664D> <737B>
<6665> <7387>
<6705> <73FE>
<670D> <7403>
<6712> <7406>
<6933> <751F>
<6937> <7522>
<693F> <7528>
<694E> <7531>
<6975> <754C>
<6987> <7559>
<699D> <7565>
<69A4> <756A>
<69A5> <756B>
<69AE> <7570>
<69B6> <7576>
<69D2> <758A>
<6BB3> <767C>
<6BBC> <7684>
<6BC0> <7686>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C7E> <76FE>
<6C83> <7701>
<6CAB> <771F>
<6DDD> <77DB>
<6DF1> <77E5>
<F402> <77E9>
<6DFD> <77ED>
<6E3C> <7814>
<6F19> <78B0>
<6F2B> <78BA>
<6F2E> <78BC>
<700F> <793A>
<7118> <79C1>
<7131> <79D2>
<7171> <79FB>
<F414> <7A0B>
<71CB> <7A2E>
<71D3> <7A31>
<71EF> <7A3F>
<7256> <7A76>
<7260> <7A7A>
<727B> <7A84>
<72AE> <7A97>
<72DE> <7AAE>
<7331> <7ACB>
<7356> <7ADF>
<737A> <7AEF>
<73E0> <7B26>
endbfchar
96 beginbfchar
<73EF> <7B2C>
<741E> <7B46>
<7424> <7B49>
<74C6> <7B97>
<74DD> <7BA1>
<74F7> <7BB1>
<7515> <7BC0>
<751B> <7BC4>
<75EC> <7C21>
<767F> <7C64>
<773E> <7CBE>
<77CC> <7CFB>
<77D3> <7D00>
<77DB> <7D04>
<77F0> <7D0D>
<780A> <7D19>
<781B> <7D20>
<781F> <7D22>
<7837> <7D30>
<7859> <7D42>
<785D> <7D44>
<7875> <7D50>
<787E> <7D55>
<78A1> <7D66>
<78B5> <7D71>
<78F9> <7D93>
<793F> <7DB2>
<7943> <7DB4>
<7973> <7DCA>
<7995> <7DDA>
<79B3> <7DE8>
<7A48> <7E2E>
<7A6A> <7E3D>
<7A9A> <7E54>
<7BE7> <7F3A>
<7C47> <7F6E>
<7C4E> <7F72>
<7CAF> <7FA9>
<7D6C> <7FFB>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<F46D> <8017>
<7E53> <806F>
<7E5D> <8072>
<7F11> <80CC>
<7F7B> <80FD>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<81B5> <8207>
<81B9> <8209>
<81BC> <820A>
<8206> <822C>
<82B3> <8272>
<83A1> <82E5>
<867B> <843D>
<87D1> <84CB>
<8B9C> <8655>
<8BB0> <865F>
<8F04> <884C>
<8F0F> <8853>
<8F2E> <8868>
<8FB2> <88AB>
<9019> <88DC>
<9025> <88E1>
<9065> <88FD>
<9076> <8907>
<919F> <8981>
<91A8> <8986>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<921B> <89D2>
<9242> <89E3>
<926D> <89F8>
<9280> <8A00>
<9284> <8A02>
<928F> <8A08>
<929A> <8A0E>
<92B1> <8A18>
<92DE> <8A2D>
<92E5> <8A31>
<92EB> <8A34>
<9334> <8A55>
<9346> <8A5E>
<9356> <8A66>
<936E> <8A71>
<9370> <8A72>
<9372> <8A73>
<93A4> <8A8C>
<93A7> <8A8D>
<93D7> <8AA4>
<93E6> <8AAA>
<93F4> <8AB0>
<9412> <8ABF>
endbfchar
96 beginbfchar
<942E> <8ACB>
<9448> <8AD6>
<94B1> <8B02>
<955E> <8B49>
<9585> <8B58>
<958D> <8B5C>
<95BA> <8B6F>
<95BC> <8B70>
<95CA> <8B77>
<95E2> <8B80>
<95FA> <8B8A>
<960F> <8B93>
<9713> <8C61>
<977A> <8CA0>
<977C> <8CA2>
<978E> <8CAC>
<97A1> <8CBB>
<97B6> <8CC7>
<97EC> <8CEA>
<97FA> <8CF4>
<98A5> <8D70>
<F512> <8D77>
<98C3> <8D85>
<98CA> <8D8A>
<991D> <8DB3>
<994A> <8DD1>
<F515> <8DDD>
<9969> <8DE8>
<9972> <8DEF>
<9977> <8DF3>
<9A86> <8E8D>
<9AC3> <8EAB>
<9B43> <8EF8>
<9B4F> <8F03>
<9B57> <8F09>
<9B67> <8F14>
<9B94> <8F2A>
<9B9E> <8F2F>
<9BB0> <8F38>
<9BD1> <8F49>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9CFB> <8FEB>
<9D09> <8FF0>
<9D11> <8FF4>
<9D37> <9000>
<9D3A> <9001>
<9D40> <9003>
<9D49> <9006>
<9D61> <9010>
<9D6B> <9014>
<9D7A> <9019>
<9D7D> <901A>
<9D8C> <901F>
<9D90> <9020>
<9D9C> <9023>
<9DBC> <9031>
<9DC0> <9032>
<9DD9> <903C>
<9DF7> <9047>
<9E01> <904B>
<9E07> <904D>
<9E0B> <904E>
<9E1B> <9053>
<9E1E> <9054>
<9E3B> <905E>
<9E3F> <9060>
<9E59> <9069>
<9E66> <906E>
<9E83> <9078>
<9EA9> <9084>
<9EB9> <908A>
<9EE4> <90A3>
<9F49> <90E8>
<9F6B> <90FD>
<9FCC> <9130>
<A00C> <914D>
<A12E> <91CB>
<A130> <91CD>
<A132> <91CF>
<A141> <91DD>
<A307> <9304>
<A346> <9328>
<A350> <932F>
<A3C8> <9375>
<A462> <93C8>
<A498> <93E1>
<A500> <9418>
<A6BC> <9577>
<A6C8> <9580>
<A6D2> <9589>
<A6D4> <958B>
<A6E1> <9593>
<A712> <95B1>
<A75D> <95DC>
<A7D0> <963B>
endbfchar
49 beginbfchar
<A7DB> <9644>
<A7E7> <964D>
<A7EC> <9650>
<A809> <9664>
<A823> <9673>
<A857> <968E>
<A86D> <969B>
<A884> <96A8>
<A8C3> <96C6>
<A8EB> <96D9>
<A901> <96E2>
<A929> <96F6>
<A941> <9700>
<AA26> <975E>
<AA2C> <9760>
<AA33> <9762>
<AB4C> <97FF>
<AB50> <9801>
<AB51> <9802>
<AB56> <9805>
<AB57> <9806>
<AB59> <9808>
<AB63> <9810>
<ABBC> <9846>
<ABC5> <984C>
<ABC7> <984D>
<ABE2> <985E>
<ABF4> <9867>
<AC01> <986F>
<AD3F> <9918>
<AE42> <9996>
<AE90> <99C1>
<AF95> <9A57>
<AFA6> <9A5F>
<B07C> <9AD4>
<B089> <9AD8>
<B1A0> <9B54>
<B72E> <9EBC>
<B77A> <9EDE>
<B868> <9F4A>
<E666> <FF08>
<E667> <FF09>
<E669> <FF0B>
<F64F> <FF0C>
<E66D> <FF0F>
<E678> <FF1A>
<E67B> <FF1D>
<E67D> <FF1F>
<E6BA> <FF5C>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\PTunicode{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /PTMCUB+PTSerifTC-Identity-H
/Encoding /Identity-H /DescendantFonts [\PTcid] /ToUnicode \PTunicode\space >>}
\xdef\PTfontR{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream attr {/Subtype /CIDFontType0C /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\PTfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /PTMCUB+PTSansTC
/Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 80
/CapHeight 740 /ItalicAngle 0 /FontFile3 \PTfile\space >>}
\edef\PTdescriptor{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType0 /BaseFont /PTMCUB+PTSansTC
/CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >>
/DW 1000 /FontDescriptor \PTdescriptor\space >>}
\edef\PTcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /PTUCSS def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
96 beginbfchar
<0574> <3000>
<F6A9> <3001>
<F6AA> <3002>
<057E> <300A>
<057F> <300B>
<0580> <300C>
<0581> <300D>
<2509> <4E00>
<250E> <4E03>
<2514> <4E09>
<2515> <4E0A>
<2516> <4E0B>
<2518> <4E0D>
<2526> <4E14>
<2536> <4E1F>
<253E> <4E26>
<2548> <4E2D>
<254F> <4E32>
<255A> <4E3B>
<2566> <4E45>
<256F> <4E4B>
<2572> <4E4E>
<2580> <4E58>
<2586> <4E5D>
<2589> <4E5F>
<25BD> <4E86>
<25C5> <4E8C>
<25CE> <4E92>
<25D1> <4E94>
<25DA> <4E9B>
<25EC> <4EA4>
<25F0> <4EA6>
<25F8> <4EAB>
<2615> <4EBA>
<261C> <4EC0>
<262E> <4ECB>
<2631> <4ECD>
<263E> <4ED6>
<2640> <4ED8>
<264F> <4EE3>
<2652> <4EE4>
<2653> <4EE5>
<266D> <4EF6>
<2674> <4EFB>
<2678> <4EFD>
<26BD> <4F30>
<26C2> <4F34>
<26CD> <4F3C>
<26D9> <4F46>
<26E4> <4F4D>
<26E7> <4F4E>
<26E9> <4F4F>
<26EF> <4F54>
<26F0> <4F55>
<26FC> <4F5C>
<2703> <4F60>
<2721> <4F75>
<2733> <4F7F>
<273F> <4F86>
<2746> <4F8B>
<2760> <4F9B>
<2764> <4F9D>
<2798> <4FBF>
<27A1> <4FC2>
<27CB> <4FDD>
<27E3> <4FEE>
<2815> <500B>
<2819> <500D>
<281F> <5011>
<2821> <5012>
<2829> <5016>
<2830> <5019>
<286C> <503C>
<287E> <5047>
<2890> <504F>
<28A2> <505A>
<28A6> <505C>
<28D0> <5074>
<28D3> <5076>
<2915> <5099>
<2949> <50B3>
<296A> <50C5>
<29CE> <50F9>
<2A24> <512A>
<2A52> <5141>
<2A55> <5143>
<2A59> <5145>
<2A5D> <5148>
<2A8C> <5165>
<2A90> <5167>
<F294> <5168>
<2A94> <5169>
<2A9B> <516B>
<2A9E> <516C>
<2AA0> <516D>
<2AA6> <5171>
endbfchar
96 beginbfchar
<2AAD> <5176>
<2ACB> <518D>
<2B71> <51F8>
<2B74> <51FA>
<2B79> <51FD>
<2B88> <5206>
<2B8A> <5207>
<2B9B> <5217>
<2BAE> <5224>
<2BAF> <5225>
<2BB5> <5229>
<2BB6> <522A>
<2BBD> <5230>
<2BC6> <5236>
<2BC7> <5237>
<2BCE> <523B>
<2BDE> <5247>
<2BE6> <524D>
<2BFA> <525B>
<2C12> <5269>
<2C22> <5272>
<2C2A> <5275>
<2C71> <529B>
<2C75> <529F>
<2C76> <52A0>
<2C82> <52A9>
<2CC2> <52D5>
<2D0E> <5305>
<2D2D> <5316>
<2D70> <5339>
<2D86> <5340>
<2D87> <5341>
<2D89> <5343>
<2D8D> <5347>
<2D90> <534A>
<2DC6> <5370>
<2DCA> <5373>
<2DD9> <537B>
<2E0A> <539F>
<2E3C> <53BB>
<2E49> <53C3>
<2E52> <53C8>
<2E54> <53C9>
<2E57> <53CA>
<2E5A> <53CD>
<2E66> <53D6>
<2E68> <53D7>
<2E7E> <53E3>
<2E81> <53E6>
<2E86> <53EA>
<2E8E> <53EF>
<2E92> <53F2>
<2E93> <53F3>
<2EA8> <5404>
<2EAD> <5408>
<2EB1> <540C>
<2EB2> <540D>
<2EB8> <5411>
<2ED6> <5426>
<2EE2> <542B>
<2F14> <544A>
<2F3E> <5468>
<2F5D> <547D>
<2F70> <548C>
<2FF5> <54EA>
<305B> <552F>
<3096> <554F>
<3132> <55AE>
<327B> <5668>
<3305> <56B4>
<334C> <56DB>
<3351> <56DE>
<3355> <56E0>
<337E> <56FA>
<3396> <5708>
<33A0> <570D>
<33A8> <5713>
<33AC> <5716>
<33C7> <5728>
<33D1> <5730>
<33F1> <5747>
<3454> <578B>
<34CA> <57DF>
<34F5> <57F7>
<34F9> <57FA>
<3555> <5831>
<3559> <5834>
<3576> <584A>
<360D> <589E>
<366A> <58D3>
<36DB> <5916>
<36E1> <591A>
<36E5> <591C>
<36ED> <5920>
<36FB> <5927>
<36FF> <5929>
endbfchar
96 beginbfchar
<370A> <5931>
<3726> <5947>
<3744> <5957>
<3788> <5979>
<3792> <597D>
<379E> <5982>
<3850> <59CB>
<3BF9> <5B50>
<3C05> <5B57>
<3C07> <5B58>
<3C1E> <5B64>
<3C44> <5B78>
<3C5A> <5B83>
<3C68> <5B89>
<3C6E> <5B8C>
<3C8B> <5B9A>
<3C9B> <5BA3>
<3CC4> <5BB6>
<3CCB> <5BB9>
<3D28> <5BE6>
<3D31> <5BE9>
<3D35> <5BEB>
<3D38> <5BEC>
<3D5F> <5C01>
<3D65> <5C04>
<3D6B> <5C07>
<F31C> <5C0B>
<3D74> <5C0D>
<3D77> <5C0E>
<3D78> <5C0F>
<3D7D> <5C11>
<3D89> <5C1A>
<3D97> <5C24>
<3DA9> <5C31>
<3DB9> <5C3A>
<3DBE> <5C3E>
<3DC0> <5C40>
<3DFB> <5C64>
<3E0B> <5C6C>
<3FCB> <5D4C>
<4104> <5DE5>
<4105> <5DE6>
<4110> <5DEE>
<4115> <5DF1>
<4116> <5DF2>
<412D> <5E03>
<416B> <5E2D>
<4178> <5E36>
<41D6> <5E73>
<41D7> <5E74>
<41ED> <5E7E>
<420C> <5E8F>
<4232> <5EA6>
<4234> <5EA7>
<423C> <5EAB>
<42DF> <5EF6>
<42E7> <5EFA>
<430B> <5F0F>
<4316> <5F15>
<433C> <5F27>
<4357> <5F35>
<435B> <5F37>
<43AC> <5F62>
<43C6> <5F71>
<43E9> <5F85>
<43F1> <5F8B>
<43F4> <5F8C>
<43FA> <5F91>
<4402> <5F97>
<440D> <5F9E>
<441E> <5FA9>
<4439> <5FB5>
<4450> <5FC3>
<4452> <5FC5>
<448E> <5FEB>
<44C3> <600E>
<44EA> <6027>
<4515> <6046>
<455E> <6070>
<4636> <60F3>
<466C> <610F>
<46DE> <614B>
<4722> <616E>
<476C> <6191>
<47D5> <61C9>
<4857> <6210>
<4858> <6211>
<485D> <6216>
<48A6> <6240>
<48C6> <624B>
<48C9> <624D>
<4913> <627E>
<4916> <627F>
<4927> <628A>
<493D> <6298>
<4953> <62AC>
endbfchar
96 beginbfchar
<4961> <62B5>
<4969> <62BD>
<F375> <62D2>
<498C> <62D3>
<49AE> <62EC>
<49D0> <6301>
<49D8> <6307>
<49DE> <6309>
<4AA7> <6388>
<4AA8> <6389>
<4AB6> <6392>
<4AD1> <63A1>
<4ADA> <63A5>
<4ADE> <63A7>
<4AE0> <63A8>
<4B1F> <63CF>
<4B20> <63D0>
<4B25> <63D2>
<4B37> <63DB>
<4B87> <640D>
<4C15> <6458>
<4CB5> <64B0>
<4CE2> <64C7>
<4CE7> <64CB>
<4CEC> <64CE>
<4D06> <64DA>
<4D39> <64F4>
<4D3E> <64F7>
<4DBA> <652F>
<4DC5> <6536>
<4DCA> <6539>
<4DD2> <653E>
<4DDA> <6545>
<4DDE> <6548>
<4DF4> <6557>
<4E1E> <6574>
<4E28> <6578>
<4E44> <6587>
<4E63> <6599>
<4E8E> <65B0>
<4E9D> <65B7>
<4EA1> <65B9>
<4EA5> <65BC>
<4ECE> <65CF>
<4EDD> <65D7>
<4EF6> <65E2>
<4EFC> <65E5>
<4F01> <65E9>
<4F3A> <660E>
<4F44> <6613>
<4F54> <661F>
<4F56> <6620>
<4F6D> <662F>
<4F88> <6642>
<4FAA> <665A>
<4FCB> <666E>
<4FCD> <666F>
<50AC> <66F4>
<50B4> <66F8>
<50C1> <66FF>
<F3AF> <6700>
<50CD> <6703>
<50D8> <6709>
<50F8> <671B>
<50FF> <671F>
<5114> <672A>
<5115> <672B>
<5117> <672C>
<514D> <6750>
<5160> <675F>
<518E> <677F>
<51BB> <679A>
<51BD> <679C>
<51E1> <67B6>
<5208> <67D0>
<5228> <67E5>
<52AD> <6838>
<52AF> <6839>
<52B2> <683C>
<52C2> <6846>
<52C7> <6848>
<534A> <689D>
<5370> <68AF>
<53AC> <68D2>
<54D7> <6975>
<5576> <69CB>
<5606> <6A19>
<5618> <6A21>
<561A> <6A23>
<563B> <6A39>
<5682> <6A5F>
<56DB> <6A94>
<56F8> <6AA2>
<5722> <6ABB>
<57A9> <6B04>
<57B7> <6B0A>
endbfchar
96 beginbfchar
<57DE> <6B20>
<57E1> <6B21>
<585B> <6B62>
<585C> <6B63>
<585E> <6B64>
<5860> <6B65>
<587D> <6B77>
<587E> <6B78>
<5900> <6BB5>
<5934> <6BCD>
<5937> <6BCF>
<5944> <6BD4>
<59E7> <6C38>
<59F3> <6C42>
<5A4B> <6C7A>
<5A6F> <6C92>
<5AB0> <6CBF>
<5ACF> <6CD5>
<5B68> <6D3B>
<5B73> <6D41>
<5BD6> <6D88>
<5C1D> <6DB5>
<5C92> <6DF1>
<5C9E> <6DF7>
<5CA2> <6DFA>
<5CB4> <6E05>
<5CCE> <6E1B>
<5CEE> <6E2C>
<5D8F> <6E90>
<5D97> <6E96>
<5E65> <6EFF>
<5E81> <6F0F>
<5E8C> <6F14>
<61A1> <70BA>
<625D> <7121>
<6287> <7136>
<62E8> <7167>
<64B3> <7246>
<64B5> <7247>
<64B8> <7248>
<6512> <7279>
<657B> <72C0>
<6607> <731C>
<6690> <7368>
<66B6> <737B>
<66CE> <7387>
<676F> <73FE>
<6777> <7403>
<677C> <7406>
<699F> <751F>
<69A3> <7522>
<69AB> <7528>
<69BA> <7531>
<69E1> <754C>
<69F4> <7559>
<6A0B> <7565>
<6A13> <756A>
<6A14> <756B>
<6A1F> <7570>
<6A27> <7576>
<6A44> <758A>
<6C2A> <767C>
<6C33> <7684>
<6C37> <7686>
<6CC1> <76E1>
<6CD8> <76EE>
<6CE2> <76F4>
<6CE8> <76F8>
<6CF4> <76FE>
<6CF9> <7701>
<6D21> <771F>
<6E5F> <77DB>
<6E73> <77E5>
<F459> <77E9>
<6E7F> <77ED>
<6EBF> <7814>
<6F9B> <78B0>
<6FAD> <78BA>
<6FB0> <78BC>
<7091> <793A>
<7197> <79C1>
<71AF> <79D2>
<71EF> <79FB>
<F46C> <7A0B>
<724A> <7A2E>
<7252> <7A31>
<726E> <7A3F>
<72D4> <7A76>
<72DE> <7A7A>
<72F9> <7A84>
<732C> <7A97>
<735C> <7AAE>
<73AF> <7ACB>
<73D4> <7ADF>
<73F8> <7AEF>
<745F> <7B26>
endbfchar
96 beginbfchar
<746E> <7B2C>
<749C> <7B46>
<74A2> <7B49>
<7541> <7B97>
<755A> <7BA1>
<7575> <7BB1>
<7592> <7BC0>
<7598> <7BC4>
<7669> <7C21>
<7700> <7C64>
<77C0> <7CBE>
<784E> <7CFB>
<7855> <7D00>
<785D> <7D04>
<7871> <7D0D>
<788B> <7D19>
<789C> <7D20>
<78A0> <7D22>
<78B8> <7D30>
<78DA> <7D42>
<78DE> <7D44>
<78F6> <7D50>
<78FF> <7D55>
<7922> <7D66>
<7936> <7D71>
<797A> <7D93>
<79C1> <7DB2>
<79C5> <7DB4>
<79F5> <7DCA>
<7A18> <7DDA>
<7A36> <7DE8>
<7ACB> <7E2E>
<7AED> <7E3D>
<7B1E> <7E54>
<7C6D> <7F3A>
<7CCC> <7F6E>
<7CD3> <7F72>
<7D36> <7FA9>
<7DFF> <7FFB>
<7E13> <8003>
<7E16> <8005>
<7E21> <800C>
<7E36> <8017>
<7EE4> <806F>
<7EEE> <8072>
<7F9D> <80CC>
<8008> <80FD>
<8205> <81EA>
<8218> <81F3>
<821B> <81F4>
<8243> <8207>
<8248> <8209>
<824B> <820A>
<8299> <822C>
<8348> <8272>
<8435> <82E5>
<86FE> <843D>
<884F> <84CB>
<8C0A> <8655>
<8C1D> <865F>
<8F66> <884C>
<8F71> <8853>
<8F91> <8868>
<9008> <88AB>
<9069> <88DC>
<9075> <88E1>
<90AF> <88FD>
<90C0> <8907>
<91D2> <8981>
<91DA> <8986>
<91E4> <898B>
<91E8> <898F>
<91F2> <8996>
<9248> <89D2>
<926E> <89E3>
<9295> <89F8>
<92A8> <8A00>
<92AC> <8A02>
<92B7> <8A08>
<92C1> <8A0E>
<92D8> <8A18>
<9304> <8A2D>
<930A> <8A31>
<9310> <8A34>
<9351> <8A55>
<9362> <8A5E>
<9372> <8A66>
<9388> <8A71>
<938A> <8A72>
<938C> <8A73>
<93BF> <8A8C>
<93C2> <8A8D>
<93F2> <8AA4>
<9401> <8AAA>
<940E> <8AB0>
<9429> <8ABF>
endbfchar
96 beginbfchar
<9443> <8ACB>
<945D> <8AD6>
<94BE> <8B02>
<955C> <8B49>
<9582> <8B58>
<958A> <8B5C>
<95B0> <8B6F>
<95B2> <8B70>
<95C0> <8B77>
<95D6> <8B80>
<95ED> <8B8A>
<9601> <8B93>
<9706> <8C61>
<9777> <8CA0>
<9779> <8CA2>
<978A> <8CAC>
<979E> <8CBB>
<97B4> <8CC7>
<97ED> <8CEA>
<97FB> <8CF4>
<98A6> <8D70>
<F56B> <8D77>
<98C3> <8D85>
<98C9> <8D8A>
<9909> <8DB3>
<9936> <8DD1>
<F56E> <8DDD>
<9956> <8DE8>
<995F> <8DEF>
<9965> <8DF3>
<9A73> <8E8D>
<9AB0> <8EAB>
<9B28> <8EF8>
<9B34> <8F03>
<9B3C> <8F09>
<9B4B> <8F14>
<9B79> <8F2A>
<9B83> <8F2F>
<9B98> <8F38>
<9BBA> <8F49>
<9CA5> <8FD1>
<9CAF> <8FD4>
<9CE2> <8FEB>
<9CEF> <8FF0>
<9CF7> <8FF4>
<9D1B> <9000>
<9D1E> <9001>
<9D24> <9003>
<9D2D> <9006>
<9D45> <9010>
<9D4F> <9014>
<9D5E> <9019>
<9D61> <901A>
<9D6F> <901F>
<9D73> <9020>
<9D7F> <9023>
<9D9D> <9031>
<9DA1> <9032>
<9DBA> <903C>
<9DD6> <9047>
<9DE0> <904B>
<9DE6> <904D>
<9DEA> <904E>
<9DFB> <9053>
<9DFE> <9054>
<9E1A> <905E>
<9E1E> <9060>
<9E38> <9069>
<9E45> <906E>
<9E61> <9078>
<9E85> <9084>
<9E95> <908A>
<9EC1> <90A3>
<9F28> <90E8>
<9F49> <90FD>
<9FAA> <9130>
<9FE6> <914D>
<A104> <91CB>
<A106> <91CD>
<A108> <91CF>
<A121> <91DD>
<A356> <9304>
<A39D> <9328>
<A3AD> <932F>
<A437> <9375>
<A4DD> <93C8>
<A516> <93E1>
<A589> <9418>
<A74F> <9577>
<A75B> <9580>
<A765> <9589>
<A767> <958B>
<A774> <9593>
<A7A5> <95B1>
<A7EF> <95DC>
<A862> <963B>
endbfchar
49 beginbfchar
<A86D> <9644>
<A87A> <964D>
<A87F> <9650>
<A89D> <9664>
<A8B7> <9673>
<A8EC> <968E>
<A902> <969B>
<A91A> <96A8>
<A959> <96C6>
<A981> <96D9>
<A997> <96E2>
<A9BC> <96F6>
<A9CF> <9700>
<AA9E> <975E>
<AAA4> <9760>
<AAAB> <9762>
<ABB7> <97FF>
<ABBB> <9801>
<ABBC> <9802>
<ABC1> <9805>
<ABC2> <9806>
<ABC4> <9808>
<ABCF> <9810>
<AC24> <9846>
<AC2D> <984C>
<AC2F> <984D>
<AC4A> <985E>
<AC5A> <9867>
<AC66> <986F>
<ADA0> <9918>
<AE99> <9996>
<AEE6> <99C1>
<AFE8> <9A57>
<AFF7> <9A5F>
<B0C9> <9AD4>
<B0D6> <9AD8>
<B1E9> <9B54>
<B777> <9EBC>
<B7C5> <9EDE>
<B8B6> <9F4A>
<E6AE> <FF08>
<E6AF> <FF09>
<E6B1> <FF0B>
<F6AC> <FF0C>
<E6B5> <FF0F>
<E6C0> <FF1A>
<E6C3> <FF1D>
<E6C5> <FF1F>
<E702> <FF5C>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\PTunicode{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /PTMCUB+PTSansTC-Identity-H
/Encoding /Identity-H /DescendantFonts [\PTcid] /ToUnicode \PTunicode\space >>}
\xdef\PTfontS{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream attr {/Subtype /CIDFontType0C /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\PTfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /PTMCUB+PTSansTC-Bold
/Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 80
/CapHeight 740 /ItalicAngle 0 /FontFile3 \PTfile\space >>}
\edef\PTdescriptor{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType0 /BaseFont /PTMCUB+PTSansTC-Bold
/CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >>
/DW 1000 /FontDescriptor \PTdescriptor\space >>}
\edef\PTcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /PTUCSB def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
96 beginbfchar
<0574> <3000>
<F6A9> <3001>
<F6AA> <3002>
<057E> <300A>
<057F> <300B>
<0580> <300C>
<0581> <300D>
<2509> <4E00>
<250E> <4E03>
<2514> <4E09>
<2515> <4E0A>
<2516> <4E0B>
<2518> <4E0D>
<2526> <4E14>
<2536> <4E1F>
<253E> <4E26>
<2548> <4E2D>
<254F> <4E32>
<255A> <4E3B>
<2566> <4E45>
<256F> <4E4B>
<2572> <4E4E>
<2580> <4E58>
<2586> <4E5D>
<2589> <4E5F>
<25BD> <4E86>
<25C5> <4E8C>
<25CE> <4E92>
<25D1> <4E94>
<25DA> <4E9B>
<25EC> <4EA4>
<25F0> <4EA6>
<25F8> <4EAB>
<2615> <4EBA>
<261C> <4EC0>
<262E> <4ECB>
<2631> <4ECD>
<263E> <4ED6>
<2640> <4ED8>
<264F> <4EE3>
<2652> <4EE4>
<2653> <4EE5>
<266D> <4EF6>
<2674> <4EFB>
<2678> <4EFD>
<26BD> <4F30>
<26C2> <4F34>
<26CD> <4F3C>
<26D9> <4F46>
<26E4> <4F4D>
<26E7> <4F4E>
<26E9> <4F4F>
<26EF> <4F54>
<26F0> <4F55>
<26FC> <4F5C>
<2703> <4F60>
<2721> <4F75>
<2733> <4F7F>
<273F> <4F86>
<2746> <4F8B>
<2760> <4F9B>
<2764> <4F9D>
<2798> <4FBF>
<27A1> <4FC2>
<27CB> <4FDD>
<27E3> <4FEE>
<2815> <500B>
<2819> <500D>
<281F> <5011>
<2821> <5012>
<2829> <5016>
<2830> <5019>
<286C> <503C>
<287E> <5047>
<2890> <504F>
<28A2> <505A>
<28A6> <505C>
<28D0> <5074>
<28D3> <5076>
<2915> <5099>
<2949> <50B3>
<296A> <50C5>
<29CE> <50F9>
<2A24> <512A>
<2A52> <5141>
<2A55> <5143>
<2A59> <5145>
<2A5D> <5148>
<2A8C> <5165>
<2A90> <5167>
<F294> <5168>
<2A94> <5169>
<2A9B> <516B>
<2A9E> <516C>
<2AA0> <516D>
<2AA6> <5171>
endbfchar
96 beginbfchar
<2AAD> <5176>
<2ACB> <518D>
<2B71> <51F8>
<2B74> <51FA>
<2B79> <51FD>
<2B88> <5206>
<2B8A> <5207>
<2B9B> <5217>
<2BAE> <5224>
<2BAF> <5225>
<2BB5> <5229>
<2BB6> <522A>
<2BBD> <5230>
<2BC6> <5236>
<2BC7> <5237>
<2BCE> <523B>
<2BDE> <5247>
<2BE6> <524D>
<2BFA> <525B>
<2C12> <5269>
<2C22> <5272>
<2C2A> <5275>
<2C71> <529B>
<2C75> <529F>
<2C76> <52A0>
<2C82> <52A9>
<2CC2> <52D5>
<2D0E> <5305>
<2D2D> <5316>
<2D70> <5339>
<2D86> <5340>
<2D87> <5341>
<2D89> <5343>
<2D8D> <5347>
<2D90> <534A>
<2DC6> <5370>
<2DCA> <5373>
<2DD9> <537B>
<2E0A> <539F>
<2E3C> <53BB>
<2E49> <53C3>
<2E52> <53C8>
<2E54> <53C9>
<2E57> <53CA>
<2E5A> <53CD>
<2E66> <53D6>
<2E68> <53D7>
<2E7E> <53E3>
<2E81> <53E6>
<2E86> <53EA>
<2E8E> <53EF>
<2E92> <53F2>
<2E93> <53F3>
<2EA8> <5404>
<2EAD> <5408>
<2EB1> <540C>
<2EB2> <540D>
<2EB8> <5411>
<2ED6> <5426>
<2EE2> <542B>
<2F14> <544A>
<2F3E> <5468>
<2F5D> <547D>
<2F70> <548C>
<2FF5> <54EA>
<305B> <552F>
<3096> <554F>
<3132> <55AE>
<327B> <5668>
<3305> <56B4>
<334C> <56DB>
<3351> <56DE>
<3355> <56E0>
<337E> <56FA>
<3396> <5708>
<33A0> <570D>
<33A8> <5713>
<33AC> <5716>
<33C7> <5728>
<33D1> <5730>
<33F1> <5747>
<3454> <578B>
<34CA> <57DF>
<34F5> <57F7>
<34F9> <57FA>
<3555> <5831>
<3559> <5834>
<3576> <584A>
<360D> <589E>
<366A> <58D3>
<36DB> <5916>
<36E1> <591A>
<36E5> <591C>
<36ED> <5920>
<36FB> <5927>
<36FF> <5929>
endbfchar
96 beginbfchar
<370A> <5931>
<3726> <5947>
<3744> <5957>
<3788> <5979>
<3792> <597D>
<379E> <5982>
<3850> <59CB>
<3BF9> <5B50>
<3C05> <5B57>
<3C07> <5B58>
<3C1E> <5B64>
<3C44> <5B78>
<3C5A> <5B83>
<3C68> <5B89>
<3C6E> <5B8C>
<3C8B> <5B9A>
<3C9B> <5BA3>
<3CC4> <5BB6>
<3CCB> <5BB9>
<3D28> <5BE6>
<3D31> <5BE9>
<3D35> <5BEB>
<3D38> <5BEC>
<3D5F> <5C01>
<3D65> <5C04>
<3D6B> <5C07>
<F31C> <5C0B>
<3D74> <5C0D>
<3D77> <5C0E>
<3D78> <5C0F>
<3D7D> <5C11>
<3D89> <5C1A>
<3D97> <5C24>
<3DA9> <5C31>
<3DB9> <5C3A>
<3DBE> <5C3E>
<3DC0> <5C40>
<3DFB> <5C64>
<3E0B> <5C6C>
<3FCB> <5D4C>
<4104> <5DE5>
<4105> <5DE6>
<4110> <5DEE>
<4115> <5DF1>
<4116> <5DF2>
<412D> <5E03>
<416B> <5E2D>
<4178> <5E36>
<41D6> <5E73>
<41D7> <5E74>
<41ED> <5E7E>
<420C> <5E8F>
<4232> <5EA6>
<4234> <5EA7>
<423C> <5EAB>
<42DF> <5EF6>
<42E7> <5EFA>
<430B> <5F0F>
<4316> <5F15>
<433C> <5F27>
<4357> <5F35>
<435B> <5F37>
<43AC> <5F62>
<43C6> <5F71>
<43E9> <5F85>
<43F1> <5F8B>
<43F4> <5F8C>
<43FA> <5F91>
<4402> <5F97>
<440D> <5F9E>
<441E> <5FA9>
<4439> <5FB5>
<4450> <5FC3>
<4452> <5FC5>
<448E> <5FEB>
<44C3> <600E>
<44EA> <6027>
<4515> <6046>
<455E> <6070>
<4636> <60F3>
<466C> <610F>
<46DE> <614B>
<4722> <616E>
<476C> <6191>
<47D5> <61C9>
<4857> <6210>
<4858> <6211>
<485D> <6216>
<48A6> <6240>
<48C6> <624B>
<48C9> <624D>
<4913> <627E>
<4916> <627F>
<4927> <628A>
<493D> <6298>
<4953> <62AC>
endbfchar
96 beginbfchar
<4961> <62B5>
<4969> <62BD>
<F375> <62D2>
<498C> <62D3>
<49AE> <62EC>
<49D0> <6301>
<49D8> <6307>
<49DE> <6309>
<4AA7> <6388>
<4AA8> <6389>
<4AB6> <6392>
<4AD1> <63A1>
<4ADA> <63A5>
<4ADE> <63A7>
<4AE0> <63A8>
<4B1F> <63CF>
<4B20> <63D0>
<4B25> <63D2>
<4B37> <63DB>
<4B87> <640D>
<4C15> <6458>
<4CB5> <64B0>
<4CE2> <64C7>
<4CE7> <64CB>
<4CEC> <64CE>
<4D06> <64DA>
<4D39> <64F4>
<4D3E> <64F7>
<4DBA> <652F>
<4DC5> <6536>
<4DCA> <6539>
<4DD2> <653E>
<4DDA> <6545>
<4DDE> <6548>
<4DF4> <6557>
<4E1E> <6574>
<4E28> <6578>
<4E44> <6587>
<4E63> <6599>
<4E8E> <65B0>
<4E9D> <65B7>
<4EA1> <65B9>
<4EA5> <65BC>
<4ECE> <65CF>
<4EDD> <65D7>
<4EF6> <65E2>
<4EFC> <65E5>
<4F01> <65E9>
<4F3A> <660E>
<4F44> <6613>
<4F54> <661F>
<4F56> <6620>
<4F6D> <662F>
<4F88> <6642>
<4FAA> <665A>
<4FCB> <666E>
<4FCD> <666F>
<50AC> <66F4>
<50B4> <66F8>
<50C1> <66FF>
<F3AF> <6700>
<50CD> <6703>
<50D8> <6709>
<50F8> <671B>
<50FF> <671F>
<5114> <672A>
<5115> <672B>
<5117> <672C>
<514D> <6750>
<5160> <675F>
<518E> <677F>
<51BB> <679A>
<51BD> <679C>
<51E1> <67B6>
<5208> <67D0>
<5228> <67E5>
<52AD> <6838>
<52AF> <6839>
<52B2> <683C>
<52C2> <6846>
<52C7> <6848>
<534A> <689D>
<5370> <68AF>
<53AC> <68D2>
<54D7> <6975>
<5576> <69CB>
<5606> <6A19>
<5618> <6A21>
<561A> <6A23>
<563B> <6A39>
<5682> <6A5F>
<56DB> <6A94>
<56F8> <6AA2>
<5722> <6ABB>
<57A9> <6B04>
<57B7> <6B0A>
endbfchar
96 beginbfchar
<57DE> <6B20>
<57E1> <6B21>
<585B> <6B62>
<585C> <6B63>
<585E> <6B64>
<5860> <6B65>
<587D> <6B77>
<587E> <6B78>
<5900> <6BB5>
<5934> <6BCD>
<5937> <6BCF>
<5944> <6BD4>
<59E7> <6C38>
<59F3> <6C42>
<5A4B> <6C7A>
<5A6F> <6C92>
<5AB0> <6CBF>
<5ACF> <6CD5>
<5B68> <6D3B>
<5B73> <6D41>
<5BD6> <6D88>
<5C1D> <6DB5>
<5C92> <6DF1>
<5C9E> <6DF7>
<5CA2> <6DFA>
<5CB4> <6E05>
<5CCE> <6E1B>
<5CEE> <6E2C>
<5D8F> <6E90>
<5D97> <6E96>
<5E65> <6EFF>
<5E81> <6F0F>
<5E8C> <6F14>
<61A1> <70BA>
<625D> <7121>
<6287> <7136>
<62E8> <7167>
<64B3> <7246>
<64B5> <7247>
<64B8> <7248>
<6512> <7279>
<657B> <72C0>
<6607> <731C>
<6690> <7368>
<66B6> <737B>
<66CE> <7387>
<676F> <73FE>
<6777> <7403>
<677C> <7406>
<699F> <751F>
<69A3> <7522>
<69AB> <7528>
<69BA> <7531>
<69E1> <754C>
<69F4> <7559>
<6A0B> <7565>
<6A13> <756A>
<6A14> <756B>
<6A1F> <7570>
<6A27> <7576>
<6A44> <758A>
<6C2A> <767C>
<6C33> <7684>
<6C37> <7686>
<6CC1> <76E1>
<6CD8> <76EE>
<6CE2> <76F4>
<6CE8> <76F8>
<6CF4> <76FE>
<6CF9> <7701>
<6D21> <771F>
<6E5F> <77DB>
<6E73> <77E5>
<F459> <77E9>
<6E7F> <77ED>
<6EBF> <7814>
<6F9B> <78B0>
<6FAD> <78BA>
<6FB0> <78BC>
<7091> <793A>
<7197> <79C1>
<71AF> <79D2>
<71EF> <79FB>
<F46C> <7A0B>
<724A> <7A2E>
<7252> <7A31>
<726E> <7A3F>
<72D4> <7A76>
<72DE> <7A7A>
<72F9> <7A84>
<732C> <7A97>
<735C> <7AAE>
<73AF> <7ACB>
<73D4> <7ADF>
<73F8> <7AEF>
<745F> <7B26>
endbfchar
96 beginbfchar
<746E> <7B2C>
<749C> <7B46>
<74A2> <7B49>
<7541> <7B97>
<755A> <7BA1>
<7575> <7BB1>
<7592> <7BC0>
<7598> <7BC4>
<7669> <7C21>
<7700> <7C64>
<77C0> <7CBE>
<784E> <7CFB>
<7855> <7D00>
<785D> <7D04>
<7871> <7D0D>
<788B> <7D19>
<789C> <7D20>
<78A0> <7D22>
<78B8> <7D30>
<78DA> <7D42>
<78DE> <7D44>
<78F6> <7D50>
<78FF> <7D55>
<7922> <7D66>
<7936> <7D71>
<797A> <7D93>
<79C1> <7DB2>
<79C5> <7DB4>
<79F5> <7DCA>
<7A18> <7DDA>
<7A36> <7DE8>
<7ACB> <7E2E>
<7AED> <7E3D>
<7B1E> <7E54>
<7C6D> <7F3A>
<7CCC> <7F6E>
<7CD3> <7F72>
<7D36> <7FA9>
<7DFF> <7FFB>
<7E13> <8003>
<7E16> <8005>
<7E21> <800C>
<7E36> <8017>
<7EE4> <806F>
<7EEE> <8072>
<7F9D> <80CC>
<8008> <80FD>
<8205> <81EA>
<8218> <81F3>
<821B> <81F4>
<8243> <8207>
<8248> <8209>
<824B> <820A>
<8299> <822C>
<8348> <8272>
<8435> <82E5>
<86FE> <843D>
<884F> <84CB>
<8C0A> <8655>
<8C1D> <865F>
<8F66> <884C>
<8F71> <8853>
<8F91> <8868>
<9008> <88AB>
<9069> <88DC>
<9075> <88E1>
<90AF> <88FD>
<90C0> <8907>
<91D2> <8981>
<91DA> <8986>
<91E4> <898B>
<91E8> <898F>
<91F2> <8996>
<9248> <89D2>
<926E> <89E3>
<9295> <89F8>
<92A8> <8A00>
<92AC> <8A02>
<92B7> <8A08>
<92C1> <8A0E>
<92D8> <8A18>
<9304> <8A2D>
<930A> <8A31>
<9310> <8A34>
<9351> <8A55>
<9362> <8A5E>
<9372> <8A66>
<9388> <8A71>
<938A> <8A72>
<938C> <8A73>
<93BF> <8A8C>
<93C2> <8A8D>
<93F2> <8AA4>
<9401> <8AAA>
<940E> <8AB0>
<9429> <8ABF>
endbfchar
96 beginbfchar
<9443> <8ACB>
<945D> <8AD6>
<94BE> <8B02>
<955C> <8B49>
<9582> <8B58>
<958A> <8B5C>
<95B0> <8B6F>
<95B2> <8B70>
<95C0> <8B77>
<95D6> <8B80>
<95ED> <8B8A>
<9601> <8B93>
<9706> <8C61>
<9777> <8CA0>
<9779> <8CA2>
<978A> <8CAC>
<979E> <8CBB>
<97B4> <8CC7>
<97ED> <8CEA>
<97FB> <8CF4>
<98A6> <8D70>
<F56B> <8D77>
<98C3> <8D85>
<98C9> <8D8A>
<9909> <8DB3>
<9936> <8DD1>
<F56E> <8DDD>
<9956> <8DE8>
<995F> <8DEF>
<9965> <8DF3>
<9A73> <8E8D>
<9AB0> <8EAB>
<9B28> <8EF8>
<9B34> <8F03>
<9B3C> <8F09>
<9B4B> <8F14>
<9B79> <8F2A>
<9B83> <8F2F>
<9B98> <8F38>
<9BBA> <8F49>
<9CA5> <8FD1>
<9CAF> <8FD4>
<9CE2> <8FEB>
<9CEF> <8FF0>
<9CF7> <8FF4>
<9D1B> <9000>
<9D1E> <9001>
<9D24> <9003>
<9D2D> <9006>
<9D45> <9010>
<9D4F> <9014>
<9D5E> <9019>
<9D61> <901A>
<9D6F> <901F>
<9D73> <9020>
<9D7F> <9023>
<9D9D> <9031>
<9DA1> <9032>
<9DBA> <903C>
<9DD6> <9047>
<9DE0> <904B>
<9DE6> <904D>
<9DEA> <904E>
<9DFB> <9053>
<9DFE> <9054>
<9E1A> <905E>
<9E1E> <9060>
<9E38> <9069>
<9E45> <906E>
<9E61> <9078>
<9E85> <9084>
<9E95> <908A>
<9EC1> <90A3>
<9F28> <90E8>
<9F49> <90FD>
<9FAA> <9130>
<9FE6> <914D>
<A104> <91CB>
<A106> <91CD>
<A108> <91CF>
<A121> <91DD>
<A356> <9304>
<A39D> <9328>
<A3AD> <932F>
<A437> <9375>
<A4DD> <93C8>
<A516> <93E1>
<A589> <9418>
<A74F> <9577>
<A75B> <9580>
<A765> <9589>
<A767> <958B>
<A774> <9593>
<A7A5> <95B1>
<A7EF> <95DC>
<A862> <963B>
endbfchar
49 beginbfchar
<A86D> <9644>
<A87A> <964D>
<A87F> <9650>
<A89D> <9664>
<A8B7> <9673>
<A8EC> <968E>
<A902> <969B>
<A91A> <96A8>
<A959> <96C6>
<A981> <96D9>
<A997> <96E2>
<A9BC> <96F6>
<A9CF> <9700>
<AA9E> <975E>
<AAA4> <9760>
<AAAB> <9762>
<ABB7> <97FF>
<ABBB> <9801>
<ABBC> <9802>
<ABC1> <9805>
<ABC2> <9806>
<ABC4> <9808>
<ABCF> <9810>
<AC24> <9846>
<AC2D> <984C>
<AC2F> <984D>
<AC4A> <985E>
<AC5A> <9867>
<AC66> <986F>
<ADA0> <9918>
<AE99> <9996>
<AEE6> <99C1>
<AFE8> <9A57>
<AFF7> <9A5F>
<B0C9> <9AD4>
<B0D6> <9AD8>
<B1E9> <9B54>
<B777> <9EBC>
<B7C5> <9EDE>
<B8B6> <9F4A>
<E6AE> <FF08>
<E6AF> <FF09>
<E6B1> <FF0B>
<F6AC> <FF0C>
<E6B5> <FF0F>
<E6C0> <FF1A>
<E6C3> <FF1D>
<E6C5> <FF1F>
<E702> <FF5C>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\PTunicode{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /PTMCUB+PTSansTC-Bold-Identity-H
/Encoding /Identity-H /DescendantFonts [\PTcid] /ToUnicode \PTunicode\space >>}
\xdef\PTfontB{\the\pdflastobj\space 0 R}
\endgroup
\DeclareUnicodeCharacter{3000}{\PTchar{0}{057B}{0574}{0574}}%
\DeclareUnicodeCharacter{3001}{\PTchar{1}{F64C}{F6A9}{F6A9}\allowbreak{}}
\DeclareUnicodeCharacter{3002}{\PTchar{1}{F64D}{F6AA}{F6AA}}
\DeclareUnicodeCharacter{300A}{\PTchar{2}{0585}{057E}{057E}}
\DeclareUnicodeCharacter{300B}{\PTchar{1}{0586}{057F}{057F}}
\DeclareUnicodeCharacter{300C}{\PTchar{2}{0587}{0580}{0580}}
\DeclareUnicodeCharacter{300D}{\PTchar{1}{0588}{0581}{0581}}
\DeclareUnicodeCharacter{4E00}{\PTchar{0}{2527}{2509}{2509}}
\DeclareUnicodeCharacter{4E03}{\PTchar{0}{252C}{250E}{250E}}
\DeclareUnicodeCharacter{4E09}{\PTchar{0}{2532}{2514}{2514}}
\DeclareUnicodeCharacter{4E0A}{\PTchar{0}{2533}{2515}{2515}}
\DeclareUnicodeCharacter{4E0B}{\PTchar{0}{2534}{2516}{2516}}
\DeclareUnicodeCharacter{4E0D}{\PTchar{0}{2536}{2518}{2518}}
\DeclareUnicodeCharacter{4E14}{\PTchar{0}{2545}{2526}{2526}}
\DeclareUnicodeCharacter{4E1F}{\PTchar{0}{2554}{2536}{2536}}
\DeclareUnicodeCharacter{4E26}{\PTchar{0}{255D}{253E}{253E}}
\DeclareUnicodeCharacter{4E2D}{\PTchar{0}{2565}{2548}{2548}}
\DeclareUnicodeCharacter{4E32}{\PTchar{0}{256D}{254F}{254F}}
\DeclareUnicodeCharacter{4E3B}{\PTchar{0}{2578}{255A}{255A}}
\DeclareUnicodeCharacter{4E45}{\PTchar{0}{2585}{2566}{2566}}
\DeclareUnicodeCharacter{4E4B}{\PTchar{0}{258E}{256F}{256F}}
\DeclareUnicodeCharacter{4E4E}{\PTchar{0}{2591}{2572}{2572}}
\DeclareUnicodeCharacter{4E58}{\PTchar{0}{25A0}{2580}{2580}}
\DeclareUnicodeCharacter{4E5D}{\PTchar{0}{25A6}{2586}{2586}}
\DeclareUnicodeCharacter{4E5F}{\PTchar{0}{25A9}{2589}{2589}}
\DeclareUnicodeCharacter{4E86}{\PTchar{0}{25DE}{25BD}{25BD}}
\DeclareUnicodeCharacter{4E8C}{\PTchar{0}{25E5}{25C5}{25C5}}
\DeclareUnicodeCharacter{4E92}{\PTchar{0}{25EE}{25CE}{25CE}}
\DeclareUnicodeCharacter{4E94}{\PTchar{0}{25F0}{25D1}{25D1}}
\DeclareUnicodeCharacter{4E9B}{\PTchar{0}{25F9}{25DA}{25DA}}
\DeclareUnicodeCharacter{4EA4}{\PTchar{0}{260B}{25EC}{25EC}}
\DeclareUnicodeCharacter{4EA6}{\PTchar{0}{260F}{25F0}{25F0}}
\DeclareUnicodeCharacter{4EAB}{\PTchar{0}{2617}{25F8}{25F8}}
\DeclareUnicodeCharacter{4EBA}{\PTchar{0}{2633}{2615}{2615}}
\DeclareUnicodeCharacter{4EC0}{\PTchar{0}{2639}{261C}{261C}}
\DeclareUnicodeCharacter{4ECB}{\PTchar{0}{2648}{262E}{262E}}
\DeclareUnicodeCharacter{4ECD}{\PTchar{0}{264C}{2631}{2631}}
\DeclareUnicodeCharacter{4ED6}{\PTchar{0}{2657}{263E}{263E}}
\DeclareUnicodeCharacter{4ED8}{\PTchar{0}{265A}{2640}{2640}}
\DeclareUnicodeCharacter{4EE3}{\PTchar{0}{2668}{264F}{264F}}
\DeclareUnicodeCharacter{4EE4}{\PTchar{0}{266B}{2652}{2652}}
\DeclareUnicodeCharacter{4EE5}{\PTchar{0}{266C}{2653}{2653}}
\DeclareUnicodeCharacter{4EF6}{\PTchar{0}{2687}{266D}{266D}}
\DeclareUnicodeCharacter{4EFB}{\PTchar{0}{268D}{2674}{2674}}
\DeclareUnicodeCharacter{4EFD}{\PTchar{0}{2691}{2678}{2678}}
\DeclareUnicodeCharacter{4F30}{\PTchar{0}{26D2}{26BD}{26BD}}
\DeclareUnicodeCharacter{4F34}{\PTchar{0}{26D7}{26C2}{26C2}}
\DeclareUnicodeCharacter{4F3C}{\PTchar{0}{26E2}{26CD}{26CD}}
\DeclareUnicodeCharacter{4F46}{\PTchar{0}{26EE}{26D9}{26D9}}
\DeclareUnicodeCharacter{4F4D}{\PTchar{0}{26F9}{26E4}{26E4}}
\DeclareUnicodeCharacter{4F4E}{\PTchar{0}{26FC}{26E7}{26E7}}
\DeclareUnicodeCharacter{4F4F}{\PTchar{0}{26FD}{26E9}{26E9}}
\DeclareUnicodeCharacter{4F54}{\PTchar{0}{2703}{26EF}{26EF}}
\DeclareUnicodeCharacter{4F55}{\PTchar{0}{2704}{26F0}{26F0}}
\DeclareUnicodeCharacter{4F5C}{\PTchar{0}{270E}{26FC}{26FC}}
\DeclareUnicodeCharacter{4F60}{\PTchar{0}{2715}{2703}{2703}}
\DeclareUnicodeCharacter{4F75}{\PTchar{0}{2731}{2721}{2721}}
\DeclareUnicodeCharacter{4F7F}{\PTchar{0}{2743}{2733}{2733}}
\DeclareUnicodeCharacter{4F86}{\PTchar{0}{274F}{273F}{273F}}
\DeclareUnicodeCharacter{4F8B}{\PTchar{0}{2755}{2746}{2746}}
\DeclareUnicodeCharacter{4F9B}{\PTchar{0}{276D}{2760}{2760}}
\DeclareUnicodeCharacter{4F9D}{\PTchar{0}{2771}{2764}{2764}}
\DeclareUnicodeCharacter{4FBF}{\PTchar{0}{27A5}{2798}{2798}}
\DeclareUnicodeCharacter{4FC2}{\PTchar{0}{27AE}{27A1}{27A1}}
\DeclareUnicodeCharacter{4FDD}{\PTchar{0}{27D6}{27CB}{27CB}}
\DeclareUnicodeCharacter{4FEE}{\PTchar{0}{27EF}{27E3}{27E3}}
\DeclareUnicodeCharacter{500B}{\PTchar{0}{281E}{2815}{2815}}
\DeclareUnicodeCharacter{500D}{\PTchar{0}{2822}{2819}{2819}}
\DeclareUnicodeCharacter{5011}{\PTchar{0}{2828}{281F}{281F}}
\DeclareUnicodeCharacter{5012}{\PTchar{0}{282A}{2821}{2821}}
\DeclareUnicodeCharacter{5016}{\PTchar{0}{2832}{2829}{2829}}
\DeclareUnicodeCharacter{5019}{\PTchar{0}{2839}{2830}{2830}}
\DeclareUnicodeCharacter{503C}{\PTchar{0}{2874}{286C}{286C}}
\DeclareUnicodeCharacter{5047}{\PTchar{0}{2886}{287E}{287E}}
\DeclareUnicodeCharacter{504F}{\PTchar{0}{F236}{2890}{2890}}
\DeclareUnicodeCharacter{505A}{\PTchar{0}{28A9}{28A2}{28A2}}
\DeclareUnicodeCharacter{505C}{\PTchar{0}{28AD}{28A6}{28A6}}
\DeclareUnicodeCharacter{5074}{\PTchar{0}{28DA}{28D0}{28D0}}
\DeclareUnicodeCharacter{5076}{\PTchar{0}{28DD}{28D3}{28D3}}
\DeclareUnicodeCharacter{5099}{\PTchar{0}{291D}{2915}{2915}}
\DeclareUnicodeCharacter{50B3}{\PTchar{0}{2951}{2949}{2949}}
\DeclareUnicodeCharacter{50C5}{\PTchar{0}{2974}{296A}{296A}}
\DeclareUnicodeCharacter{50F9}{\PTchar{0}{29D7}{29CE}{29CE}}
\DeclareUnicodeCharacter{512A}{\PTchar{0}{2A2C}{2A24}{2A24}}
\DeclareUnicodeCharacter{5141}{\PTchar{0}{2A5A}{2A52}{2A52}}
\DeclareUnicodeCharacter{5143}{\PTchar{0}{2A5D}{2A55}{2A55}}
\DeclareUnicodeCharacter{5145}{\PTchar{0}{2A61}{2A59}{2A59}}
\DeclareUnicodeCharacter{5148}{\PTchar{0}{2A65}{2A5D}{2A5D}}
\DeclareUnicodeCharacter{5165}{\PTchar{0}{2A92}{2A8C}{2A8C}}
\DeclareUnicodeCharacter{5167}{\PTchar{0}{2A96}{2A90}{2A90}}
\DeclareUnicodeCharacter{5168}{\PTchar{0}{F243}{F294}{F294}}
\DeclareUnicodeCharacter{5169}{\PTchar{0}{2A99}{2A94}{2A94}}
\DeclareUnicodeCharacter{516B}{\PTchar{0}{2AA0}{2A9B}{2A9B}}
\DeclareUnicodeCharacter{516C}{\PTchar{0}{2AA3}{2A9E}{2A9E}}
\DeclareUnicodeCharacter{516D}{\PTchar{0}{2AA5}{2AA0}{2AA0}}
\DeclareUnicodeCharacter{5171}{\PTchar{0}{2AAB}{2AA6}{2AA6}}
\DeclareUnicodeCharacter{5176}{\PTchar{0}{2AB1}{2AAD}{2AAD}}
\DeclareUnicodeCharacter{518D}{\PTchar{0}{2ACE}{2ACB}{2ACB}}
\DeclareUnicodeCharacter{51F8}{\PTchar{0}{2B74}{2B71}{2B71}}
\DeclareUnicodeCharacter{51FA}{\PTchar{0}{2B78}{2B74}{2B74}}
\DeclareUnicodeCharacter{51FD}{\PTchar{0}{2B7D}{2B79}{2B79}}
\DeclareUnicodeCharacter{5206}{\PTchar{0}{2B8D}{2B88}{2B88}}
\DeclareUnicodeCharacter{5207}{\PTchar{0}{2B8F}{2B8A}{2B8A}}
\DeclareUnicodeCharacter{5217}{\PTchar{0}{2BA2}{2B9B}{2B9B}}
\DeclareUnicodeCharacter{5224}{\PTchar{0}{2BB4}{2BAE}{2BAE}}
\DeclareUnicodeCharacter{5225}{\PTchar{0}{2BB5}{2BAF}{2BAF}}
\DeclareUnicodeCharacter{5229}{\PTchar{0}{2BBC}{2BB5}{2BB5}}
\DeclareUnicodeCharacter{522A}{\PTchar{0}{2BBD}{2BB6}{2BB6}}
\DeclareUnicodeCharacter{5230}{\PTchar{0}{2BC5}{2BBD}{2BBD}}
\DeclareUnicodeCharacter{5236}{\PTchar{0}{2BCE}{2BC6}{2BC6}}
\DeclareUnicodeCharacter{5237}{\PTchar{0}{2BCF}{2BC7}{2BC7}}
\DeclareUnicodeCharacter{523B}{\PTchar{0}{2BD6}{2BCE}{2BCE}}
\DeclareUnicodeCharacter{5247}{\PTchar{0}{2BE6}{2BDE}{2BDE}}
\DeclareUnicodeCharacter{524D}{\PTchar{0}{2BEE}{2BE6}{2BE6}}
\DeclareUnicodeCharacter{525B}{\PTchar{0}{2C03}{2BFA}{2BFA}}
\DeclareUnicodeCharacter{5269}{\PTchar{0}{2C1D}{2C12}{2C12}}
\DeclareUnicodeCharacter{5272}{\PTchar{0}{2C2F}{2C22}{2C22}}
\DeclareUnicodeCharacter{5275}{\PTchar{0}{2C35}{2C2A}{2C2A}}
\DeclareUnicodeCharacter{529B}{\PTchar{0}{2C78}{2C71}{2C71}}
\DeclareUnicodeCharacter{529F}{\PTchar{0}{2C7C}{2C75}{2C75}}
\DeclareUnicodeCharacter{52A0}{\PTchar{0}{2C7D}{2C76}{2C76}}
\DeclareUnicodeCharacter{52A9}{\PTchar{0}{2C88}{2C82}{2C82}}
\DeclareUnicodeCharacter{52D5}{\PTchar{0}{2CC8}{2CC2}{2CC2}}
\DeclareUnicodeCharacter{5305}{\PTchar{0}{F263}{2D0E}{2D0E}}
\DeclareUnicodeCharacter{5316}{\PTchar{0}{2D32}{2D2D}{2D2D}}
\DeclareUnicodeCharacter{5339}{\PTchar{0}{2D78}{2D70}{2D70}}
\DeclareUnicodeCharacter{5340}{\PTchar{0}{2D8C}{2D86}{2D86}}
\DeclareUnicodeCharacter{5341}{\PTchar{0}{2D8D}{2D87}{2D87}}
\DeclareUnicodeCharacter{5343}{\PTchar{0}{2D8F}{2D89}{2D89}}
\DeclareUnicodeCharacter{5347}{\PTchar{0}{2D93}{2D8D}{2D8D}}
\DeclareUnicodeCharacter{534A}{\PTchar{0}{2D96}{2D90}{2D90}}
\DeclareUnicodeCharacter{5370}{\PTchar{0}{2DCA}{2DC6}{2DC6}}
\DeclareUnicodeCharacter{5373}{\PTchar{0}{2DCE}{2DCA}{2DCA}}
\DeclareUnicodeCharacter{537B}{\PTchar{0}{2DDC}{2DD9}{2DD9}}
\DeclareUnicodeCharacter{539F}{\PTchar{0}{2E0C}{2E0A}{2E0A}}
\DeclareUnicodeCharacter{53BB}{\PTchar{0}{2E3D}{2E3C}{2E3C}}
\DeclareUnicodeCharacter{53C3}{\PTchar{0}{2E4A}{2E49}{2E49}}
\DeclareUnicodeCharacter{53C8}{\PTchar{0}{2E52}{2E52}{2E52}}
\DeclareUnicodeCharacter{53C9}{\PTchar{0}{2E53}{2E54}{2E54}}
\DeclareUnicodeCharacter{53CA}{\PTchar{0}{F273}{2E57}{2E57}}
\DeclareUnicodeCharacter{53CD}{\PTchar{0}{2E58}{2E5A}{2E5A}}
\DeclareUnicodeCharacter{53D6}{\PTchar{0}{2E64}{2E66}{2E66}}
\DeclareUnicodeCharacter{53D7}{\PTchar{0}{2E66}{2E68}{2E68}}
\DeclareUnicodeCharacter{53E3}{\PTchar{0}{2E7A}{2E7E}{2E7E}}
\DeclareUnicodeCharacter{53E6}{\PTchar{0}{2E7D}{2E81}{2E81}}
\DeclareUnicodeCharacter{53EA}{\PTchar{0}{2E81}{2E86}{2E86}}
\DeclareUnicodeCharacter{53EF}{\PTchar{0}{2E89}{2E8E}{2E8E}}
\DeclareUnicodeCharacter{53F2}{\PTchar{0}{2E8D}{2E92}{2E92}}
\DeclareUnicodeCharacter{53F3}{\PTchar{0}{2E8E}{2E93}{2E93}}
\DeclareUnicodeCharacter{5404}{\PTchar{0}{2EA3}{2EA8}{2EA8}}
\DeclareUnicodeCharacter{5408}{\PTchar{0}{2EA7}{2EAD}{2EAD}}
\DeclareUnicodeCharacter{540C}{\PTchar{0}{2EAB}{2EB1}{2EB1}}
\DeclareUnicodeCharacter{540D}{\PTchar{0}{2EAC}{2EB2}{2EB2}}
\DeclareUnicodeCharacter{5411}{\PTchar{0}{2EB1}{2EB8}{2EB8}}
\DeclareUnicodeCharacter{5426}{\PTchar{0}{2ED0}{2ED6}{2ED6}}
\DeclareUnicodeCharacter{542B}{\PTchar{0}{2EDC}{2EE2}{2EE2}}
\DeclareUnicodeCharacter{544A}{\PTchar{0}{2F0F}{2F14}{2F14}}
\DeclareUnicodeCharacter{5468}{\PTchar{0}{2F39}{2F3E}{2F3E}}
\DeclareUnicodeCharacter{547D}{\PTchar{0}{2F57}{2F5D}{2F5D}}
\DeclareUnicodeCharacter{548C}{\PTchar{0}{2F6A}{2F70}{2F70}}
\DeclareUnicodeCharacter{54EA}{\PTchar{0}{2FEE}{2FF5}{2FF5}}
\DeclareUnicodeCharacter{552F}{\PTchar{0}{3053}{305B}{305B}}
\DeclareUnicodeCharacter{554F}{\PTchar{0}{308C}{3096}{3096}}
\DeclareUnicodeCharacter{55AE}{\PTchar{0}{3129}{3132}{3132}}
\DeclareUnicodeCharacter{5668}{\PTchar{0}{3271}{327B}{327B}}
\DeclareUnicodeCharacter{56B4}{\PTchar{0}{32FA}{3305}{3305}}
\DeclareUnicodeCharacter{56DB}{\PTchar{0}{3342}{334C}{334C}}
\DeclareUnicodeCharacter{56DE}{\PTchar{0}{3346}{3351}{3351}}
\DeclareUnicodeCharacter{56E0}{\PTchar{0}{334A}{3355}{3355}}
\DeclareUnicodeCharacter{56FA}{\PTchar{0}{3373}{337E}{337E}}
\DeclareUnicodeCharacter{5708}{\PTchar{0}{338A}{3396}{3396}}
\DeclareUnicodeCharacter{570D}{\PTchar{0}{3396}{33A0}{33A0}}
\DeclareUnicodeCharacter{5713}{\PTchar{0}{339F}{33A8}{33A8}}
\DeclareUnicodeCharacter{5716}{\PTchar{0}{33A3}{33AC}{33AC}}
\DeclareUnicodeCharacter{5728}{\PTchar{0}{33BC}{33C7}{33C7}}
\DeclareUnicodeCharacter{5730}{\PTchar{0}{33C6}{33D1}{33D1}}
\DeclareUnicodeCharacter{5747}{\PTchar{0}{33E5}{33F1}{33F1}}
\DeclareUnicodeCharacter{578B}{\PTchar{0}{3447}{3454}{3454}}
\DeclareUnicodeCharacter{57DF}{\PTchar{0}{34BB}{34CA}{34CA}}
\DeclareUnicodeCharacter{57F7}{\PTchar{0}{34E7}{34F5}{34F5}}
\DeclareUnicodeCharacter{57FA}{\PTchar{0}{34EB}{34F9}{34F9}}
\DeclareUnicodeCharacter{5831}{\PTchar{0}{3549}{3555}{3555}}
\DeclareUnicodeCharacter{5834}{\PTchar{0}{354D}{3559}{3559}}
\DeclareUnicodeCharacter{584A}{\PTchar{0}{356A}{3576}{3576}}
\DeclareUnicodeCharacter{589E}{\PTchar{0}{35FD}{360D}{360D}}
\DeclareUnicodeCharacter{58D3}{\PTchar{0}{3658}{366A}{366A}}
\DeclareUnicodeCharacter{5916}{\PTchar{0}{36CF}{36DB}{36DB}}
\DeclareUnicodeCharacter{591A}{\PTchar{0}{36D3}{36E1}{36E1}}
\DeclareUnicodeCharacter{591C}{\PTchar{0}{36D7}{36E5}{36E5}}
\DeclareUnicodeCharacter{5920}{\PTchar{0}{36DC}{36ED}{36ED}}
\DeclareUnicodeCharacter{5927}{\PTchar{0}{36E6}{36FB}{36FB}}
\DeclareUnicodeCharacter{5929}{\PTchar{0}{36EA}{36FF}{36FF}}
\DeclareUnicodeCharacter{5931}{\PTchar{0}{36F5}{370A}{370A}}
\DeclareUnicodeCharacter{5947}{\PTchar{0}{3712}{3726}{3726}}
\DeclareUnicodeCharacter{5957}{\PTchar{0}{372F}{3744}{3744}}
\DeclareUnicodeCharacter{5979}{\PTchar{0}{3777}{3788}{3788}}
\DeclareUnicodeCharacter{597D}{\PTchar{0}{3781}{3792}{3792}}
\DeclareUnicodeCharacter{5982}{\PTchar{0}{378D}{379E}{379E}}
\DeclareUnicodeCharacter{59CB}{\PTchar{0}{3841}{3850}{3850}}
\DeclareUnicodeCharacter{5B50}{\PTchar{0}{3BEC}{3BF9}{3BF9}}
\DeclareUnicodeCharacter{5B57}{\PTchar{0}{3BF5}{3C05}{3C05}}
\DeclareUnicodeCharacter{5B58}{\PTchar{0}{3BF7}{3C07}{3C07}}
\DeclareUnicodeCharacter{5B64}{\PTchar{0}{3C08}{3C1E}{3C1E}}
\DeclareUnicodeCharacter{5B78}{\PTchar{0}{3C2B}{3C44}{3C44}}
\DeclareUnicodeCharacter{5B83}{\PTchar{0}{3C42}{3C5A}{3C5A}}
\DeclareUnicodeCharacter{5B89}{\PTchar{0}{3C50}{3C68}{3C68}}
\DeclareUnicodeCharacter{5B8C}{\PTchar{0}{3C56}{3C6E}{3C6E}}
\DeclareUnicodeCharacter{5B9A}{\PTchar{0}{3C73}{3C8B}{3C8B}}
\DeclareUnicodeCharacter{5BA3}{\PTchar{0}{3C82}{3C9B}{3C9B}}
\DeclareUnicodeCharacter{5BB6}{\PTchar{0}{3CAB}{3CC4}{3CC4}}
\DeclareUnicodeCharacter{5BB9}{\PTchar{0}{3CB2}{3CCB}{3CCB}}
\DeclareUnicodeCharacter{5BE6}{\PTchar{0}{3D0E}{3D28}{3D28}}
\DeclareUnicodeCharacter{5BE9}{\PTchar{0}{3D17}{3D31}{3D31}}
\DeclareUnicodeCharacter{5BEB}{\PTchar{0}{3D1B}{3D35}{3D35}}
\DeclareUnicodeCharacter{5BEC}{\PTchar{0}{3D1E}{3D38}{3D38}}
\DeclareUnicodeCharacter{5C01}{\PTchar{0}{3D44}{3D5F}{3D5F}}
\DeclareUnicodeCharacter{5C04}{\PTchar{0}{3D48}{3D65}{3D65}}
\DeclareUnicodeCharacter{5C07}{\PTchar{0}{3D4F}{3D6B}{3D6B}}
\DeclareUnicodeCharacter{5C0B}{\PTchar{0}{3D57}{F31C}{F31C}}
\DeclareUnicodeCharacter{5C0D}{\PTchar{0}{3D59}{3D74}{3D74}}
\DeclareUnicodeCharacter{5C0E}{\PTchar{0}{3D5C}{3D77}{3D77}}
\DeclareUnicodeCharacter{5C0F}{\PTchar{0}{3D5D}{3D78}{3D78}}
\DeclareUnicodeCharacter{5C11}{\PTchar{0}{3D62}{3D7D}{3D7D}}
\DeclareUnicodeCharacter{5C1A}{\PTchar{0}{3D6C}{3D89}{3D89}}
\DeclareUnicodeCharacter{5C24}{\PTchar{0}{3D7D}{3D97}{3D97}}
\DeclareUnicodeCharacter{5C31}{\PTchar{0}{3D94}{3DA9}{3DA9}}
\DeclareUnicodeCharacter{5C3A}{\PTchar{0}{3DA5}{3DB9}{3DB9}}
\DeclareUnicodeCharacter{5C3E}{\PTchar{0}{3DAA}{3DBE}{3DBE}}
\DeclareUnicodeCharacter{5C40}{\PTchar{0}{3DAC}{3DC0}{3DC0}}
\DeclareUnicodeCharacter{5C64}{\PTchar{0}{3DEA}{3DFB}{3DFB}}
\DeclareUnicodeCharacter{5C6C}{\PTchar{0}{3DFB}{3E0B}{3E0B}}
\DeclareUnicodeCharacter{5D4C}{\PTchar{0}{3FD2}{3FCB}{3FCB}}
\DeclareUnicodeCharacter{5DE5}{\PTchar{0}{411B}{4104}{4104}}
\DeclareUnicodeCharacter{5DE6}{\PTchar{0}{411C}{4105}{4105}}
\DeclareUnicodeCharacter{5DEE}{\PTchar{0}{4127}{4110}{4110}}
\DeclareUnicodeCharacter{5DF1}{\PTchar{0}{412C}{4115}{4115}}
\DeclareUnicodeCharacter{5DF2}{\PTchar{0}{412D}{4116}{4116}}
\DeclareUnicodeCharacter{5E03}{\PTchar{0}{4143}{412D}{412D}}
\DeclareUnicodeCharacter{5E2D}{\PTchar{0}{4181}{416B}{416B}}
\DeclareUnicodeCharacter{5E36}{\PTchar{0}{4190}{4178}{4178}}
\DeclareUnicodeCharacter{5E73}{\PTchar{0}{41EE}{41D6}{41D6}}
\DeclareUnicodeCharacter{5E74}{\PTchar{0}{41EF}{41D7}{41D7}}
\DeclareUnicodeCharacter{5E7E}{\PTchar{0}{4203}{41ED}{41ED}}
\DeclareUnicodeCharacter{5E8F}{\PTchar{0}{4222}{420C}{420C}}
\DeclareUnicodeCharacter{5EA6}{\PTchar{0}{4248}{4232}{4232}}
\DeclareUnicodeCharacter{5EA7}{\PTchar{0}{424A}{4234}{4234}}
\DeclareUnicodeCharacter{5EAB}{\PTchar{0}{4251}{423C}{423C}}
\DeclareUnicodeCharacter{5EF6}{\PTchar{0}{42F6}{42DF}{42DF}}
\DeclareUnicodeCharacter{5EFA}{\PTchar{0}{42FF}{42E7}{42E7}}
\DeclareUnicodeCharacter{5F0F}{\PTchar{0}{4324}{430B}{430B}}
\DeclareUnicodeCharacter{5F15}{\PTchar{0}{432F}{4316}{4316}}
\DeclareUnicodeCharacter{5F27}{\PTchar{0}{4356}{433C}{433C}}
\DeclareUnicodeCharacter{5F35}{\PTchar{0}{4373}{4357}{4357}}
\DeclareUnicodeCharacter{5F37}{\PTchar{0}{4377}{435B}{435B}}
\DeclareUnicodeCharacter{5F62}{\PTchar{0}{43CD}{43AC}{43AC}}
\DeclareUnicodeCharacter{5F71}{\PTchar{0}{43E7}{43C6}{43C6}}
\DeclareUnicodeCharacter{5F85}{\PTchar{0}{4409}{43E9}{43E9}}
\DeclareUnicodeCharacter{5F8B}{\PTchar{0}{4410}{43F1}{43F1}}
\DeclareUnicodeCharacter{5F8C}{\PTchar{0}{4413}{43F4}{43F4}}
\DeclareUnicodeCharacter{5F91}{\PTchar{0}{441A}{43FA}{43FA}}
\DeclareUnicodeCharacter{5F97}{\PTchar{0}{4422}{4402}{4402}}
\DeclareUnicodeCharacter{5F9E}{\PTchar{0}{442D}{440D}{440D}}
\DeclareUnicodeCharacter{5FA9}{\PTchar{0}{443E}{441E}{441E}}
\DeclareUnicodeCharacter{5FB5}{\PTchar{0}{4458}{4439}{4439}}
\DeclareUnicodeCharacter{5FC3}{\PTchar{0}{446F}{4450}{4450}}
\DeclareUnicodeCharacter{5FC5}{\PTchar{0}{4471}{4452}{4452}}
\DeclareUnicodeCharacter{5FEB}{\PTchar{0}{44AE}{448E}{448E}}
\DeclareUnicodeCharacter{600E}{\PTchar{0}{44E2}{44C3}{44C3}}
\DeclareUnicodeCharacter{6027}{\PTchar{0}{4509}{44EA}{44EA}}
\DeclareUnicodeCharacter{6046}{\PTchar{0}{4533}{4515}{4515}}
\DeclareUnicodeCharacter{6070}{\PTchar{0}{4579}{455E}{455E}}
\DeclareUnicodeCharacter{60F3}{\PTchar{0}{464B}{4636}{4636}}
\DeclareUnicodeCharacter{610F}{\PTchar{0}{4680}{466C}{466C}}
\DeclareUnicodeCharacter{614B}{\PTchar{0}{46EF}{46DE}{46DE}}
\DeclareUnicodeCharacter{616E}{\PTchar{0}{4734}{4722}{4722}}
\DeclareUnicodeCharacter{6191}{\PTchar{0}{477E}{476C}{476C}}
\DeclareUnicodeCharacter{61C9}{\PTchar{0}{47E4}{47D5}{47D5}}
\DeclareUnicodeCharacter{6210}{\PTchar{0}{4869}{4857}{4857}}
\DeclareUnicodeCharacter{6211}{\PTchar{0}{486A}{4858}{4858}}
\DeclareUnicodeCharacter{6216}{\PTchar{0}{4870}{485D}{485D}}
\DeclareUnicodeCharacter{6240}{\PTchar{0}{48B4}{48A6}{48A6}}
\DeclareUnicodeCharacter{624B}{\PTchar{0}{48D0}{48C6}{48C6}}
\DeclareUnicodeCharacter{624D}{\PTchar{0}{48D3}{48C9}{48C9}}
\DeclareUnicodeCharacter{627E}{\PTchar{0}{491B}{4913}{4913}}
\DeclareUnicodeCharacter{627F}{\PTchar{0}{491D}{4916}{4916}}
\DeclareUnicodeCharacter{628A}{\PTchar{0}{492E}{4927}{4927}}
\DeclareUnicodeCharacter{6298}{\PTchar{0}{4942}{493D}{493D}}
\DeclareUnicodeCharacter{62AC}{\PTchar{0}{4958}{4953}{4953}}
\DeclareUnicodeCharacter{62B5}{\PTchar{0}{4966}{4961}{4961}}
\DeclareUnicodeCharacter{62BD}{\PTchar{0}{496E}{4969}{4969}}
\DeclareUnicodeCharacter{62D2}{\PTchar{0}{F320}{F375}{F375}}
\DeclareUnicodeCharacter{62D3}{\PTchar{0}{4991}{498C}{498C}}
\DeclareUnicodeCharacter{62EC}{\PTchar{0}{49B3}{49AE}{49AE}}
\DeclareUnicodeCharacter{6301}{\PTchar{0}{49CF}{49D0}{49D0}}
\DeclareUnicodeCharacter{6307}{\PTchar{0}{49D7}{49D8}{49D8}}
\DeclareUnicodeCharacter{6309}{\PTchar{0}{49DD}{49DE}{49DE}}
\DeclareUnicodeCharacter{6388}{\PTchar{0}{4A9F}{4AA7}{4AA7}}
\DeclareUnicodeCharacter{6389}{\PTchar{0}{4AA0}{4AA8}{4AA8}}
\DeclareUnicodeCharacter{6392}{\PTchar{0}{4AAE}{4AB6}{4AB6}}
\DeclareUnicodeCharacter{63A1}{\PTchar{0}{4AC7}{4AD1}{4AD1}}
\DeclareUnicodeCharacter{63A5}{\PTchar{0}{4AD0}{4ADA}{4ADA}}
\DeclareUnicodeCharacter{63A7}{\PTchar{0}{4AD4}{4ADE}{4ADE}}
\DeclareUnicodeCharacter{63A8}{\PTchar{0}{4AD6}{4AE0}{4AE0}}
\DeclareUnicodeCharacter{63CF}{\PTchar{0}{4B12}{4B1F}{4B1F}}
\DeclareUnicodeCharacter{63D0}{\PTchar{0}{4B13}{4B20}{4B20}}
\DeclareUnicodeCharacter{63D2}{\PTchar{0}{4B16}{4B25}{4B25}}
\DeclareUnicodeCharacter{63DB}{\PTchar{0}{4B29}{4B37}{4B37}}
\DeclareUnicodeCharacter{640D}{\PTchar{0}{4B7C}{4B87}{4B87}}
\DeclareUnicodeCharacter{6458}{\PTchar{0}{4C06}{4C15}{4C15}}
\DeclareUnicodeCharacter{64B0}{\PTchar{0}{4CA5}{4CB5}{4CB5}}
\DeclareUnicodeCharacter{64C7}{\PTchar{0}{4CD1}{4CE2}{4CE2}}
\DeclareUnicodeCharacter{64CB}{\PTchar{0}{4CD6}{4CE7}{4CE7}}
\DeclareUnicodeCharacter{64CE}{\PTchar{0}{4CDB}{4CEC}{4CEC}}
\DeclareUnicodeCharacter{64DA}{\PTchar{0}{4CF7}{4D06}{4D06}}
\DeclareUnicodeCharacter{64F4}{\PTchar{0}{4D2F}{4D39}{4D39}}
\DeclareUnicodeCharacter{64F7}{\PTchar{0}{4D34}{4D3E}{4D3E}}
\DeclareUnicodeCharacter{652F}{\PTchar{0}{4DB1}{4DBA}{4DBA}}
\DeclareUnicodeCharacter{6536}{\PTchar{0}{4DBB}{4DC5}{4DC5}}
\DeclareUnicodeCharacter{6539}{\PTchar{0}{4DC0}{4DCA}{4DCA}}
\DeclareUnicodeCharacter{653E}{\PTchar{0}{4DC8}{4DD2}{4DD2}}
\DeclareUnicodeCharacter{6545}{\PTchar{0}{4DD0}{4DDA}{4DDA}}
\DeclareUnicodeCharacter{6548}{\PTchar{0}{4DD4}{4DDE}{4DDE}}
\DeclareUnicodeCharacter{6557}{\PTchar{0}{4DEA}{4DF4}{4DF4}}
\DeclareUnicodeCharacter{6574}{\PTchar{0}{4E11}{4E1E}{4E1E}}
\DeclareUnicodeCharacter{6578}{\PTchar{0}{4E1B}{4E28}{4E28}}
\DeclareUnicodeCharacter{6587}{\PTchar{0}{4E35}{4E44}{4E44}}
\DeclareUnicodeCharacter{6599}{\PTchar{0}{4E54}{4E63}{4E63}}
\DeclareUnicodeCharacter{65B0}{\PTchar{0}{4E75}{4E8E}{4E8E}}
\DeclareUnicodeCharacter{65B7}{\PTchar{0}{4E84}{4E9D}{4E9D}}
\DeclareUnicodeCharacter{65B9}{\PTchar{0}{4E88}{4EA1}{4EA1}}
\DeclareUnicodeCharacter{65BC}{\PTchar{0}{4E8C}{4EA5}{4EA5}}
\DeclareUnicodeCharacter{65CF}{\PTchar{0}{4EB5}{4ECE}{4ECE}}
\DeclareUnicodeCharacter{65D7}{\PTchar{0}{4EC4}{4EDD}{4EDD}}
\DeclareUnicodeCharacter{65E2}{\PTchar{0}{4EDD}{4EF6}{4EF6}}
\DeclareUnicodeCharacter{65E5}{\PTchar{0}{4EE3}{4EFC}{4EFC}}
\DeclareUnicodeCharacter{65E9}{\PTchar{0}{4EE8}{4F01}{4F01}}
\DeclareUnicodeCharacter{660E}{\PTchar{0}{4F20}{4F3A}{4F3A}}
\DeclareUnicodeCharacter{6613}{\PTchar{0}{4F2A}{4F44}{4F44}}
\DeclareUnicodeCharacter{661F}{\PTchar{0}{4F3A}{4F54}{4F54}}
\DeclareUnicodeCharacter{6620}{\PTchar{0}{4F3C}{4F56}{4F56}}
\DeclareUnicodeCharacter{662F}{\PTchar{0}{4F52}{4F6D}{4F6D}}
\DeclareUnicodeCharacter{6642}{\PTchar{0}{4F6C}{4F88}{4F88}}
\DeclareUnicodeCharacter{665A}{\PTchar{0}{4F8E}{4FAA}{4FAA}}
\DeclareUnicodeCharacter{666E}{\PTchar{0}{4FAB}{4FCB}{4FCB}}
\DeclareUnicodeCharacter{666F}{\PTchar{0}{4FAD}{4FCD}{4FCD}}
\DeclareUnicodeCharacter{66F4}{\PTchar{0}{5089}{50AC}{50AC}}
\DeclareUnicodeCharacter{66F8}{\PTchar{0}{5091}{50B4}{50B4}}
\DeclareUnicodeCharacter{66FF}{\PTchar{0}{509D}{50C1}{50C1}}
\DeclareUnicodeCharacter{6700}{\PTchar{0}{50A1}{F3AF}{F3AF}}
\DeclareUnicodeCharacter{6703}{\PTchar{0}{50A8}{50CD}{50CD}}
\DeclareUnicodeCharacter{6709}{\PTchar{0}{50B3}{50D8}{50D8}}
\DeclareUnicodeCharacter{671B}{\PTchar{0}{50D3}{50F8}{50F8}}
\DeclareUnicodeCharacter{671F}{\PTchar{0}{50DA}{50FF}{50FF}}
\DeclareUnicodeCharacter{672A}{\PTchar{0}{50F0}{5114}{5114}}
\DeclareUnicodeCharacter{672B}{\PTchar{0}{50F1}{5115}{5115}}
\DeclareUnicodeCharacter{672C}{\PTchar{0}{50F3}{5117}{5117}}
\DeclareUnicodeCharacter{6750}{\PTchar{0}{5123}{514D}{514D}}
\DeclareUnicodeCharacter{675F}{\PTchar{0}{5135}{5160}{5160}}
\DeclareUnicodeCharacter{677F}{\PTchar{0}{5163}{518E}{518E}}
\DeclareUnicodeCharacter{679A}{\PTchar{0}{518F}{51BB}{51BB}}
\DeclareUnicodeCharacter{679C}{\PTchar{0}{5191}{51BD}{51BD}}
\DeclareUnicodeCharacter{67B6}{\PTchar{0}{51B4}{51E1}{51E1}}
\DeclareUnicodeCharacter{67D0}{\PTchar{0}{51DC}{5208}{5208}}
\DeclareUnicodeCharacter{67E5}{\PTchar{0}{51FC}{5228}{5228}}
\DeclareUnicodeCharacter{6838}{\PTchar{0}{5279}{52AD}{52AD}}
\DeclareUnicodeCharacter{6839}{\PTchar{0}{527B}{52AF}{52AF}}
\DeclareUnicodeCharacter{683C}{\PTchar{0}{527E}{52B2}{52B2}}
\DeclareUnicodeCharacter{6846}{\PTchar{0}{528E}{52C2}{52C2}}
\DeclareUnicodeCharacter{6848}{\PTchar{0}{5293}{52C7}{52C7}}
\DeclareUnicodeCharacter{689D}{\PTchar{0}{5317}{534A}{534A}}
\DeclareUnicodeCharacter{68AF}{\PTchar{0}{533A}{5370}{5370}}
\DeclareUnicodeCharacter{68D2}{\PTchar{0}{5375}{53AC}{53AC}}
\DeclareUnicodeCharacter{6975}{\PTchar{0}{549E}{54D7}{54D7}}
\DeclareUnicodeCharacter{69CB}{\PTchar{0}{553E}{5576}{5576}}
\DeclareUnicodeCharacter{6A19}{\PTchar{0}{55CC}{5606}{5606}}
\DeclareUnicodeCharacter{6A21}{\PTchar{0}{55DE}{5618}{5618}}
\DeclareUnicodeCharacter{6A23}{\PTchar{0}{55E0}{561A}{561A}}
\DeclareUnicodeCharacter{6A39}{\PTchar{0}{5603}{563B}{563B}}
\DeclareUnicodeCharacter{6A5F}{\PTchar{0}{564B}{5682}{5682}}
\DeclareUnicodeCharacter{6A94}{\PTchar{0}{56A5}{56DB}{56DB}}
\DeclareUnicodeCharacter{6AA2}{\PTchar{0}{56C1}{56F8}{56F8}}
\DeclareUnicodeCharacter{6ABB}{\PTchar{0}{56ED}{5722}{5722}}
\DeclareUnicodeCharacter{6B04}{\PTchar{0}{E5A7}{57A9}{57A9}}
\DeclareUnicodeCharacter{6B0A}{\PTchar{0}{5784}{57B7}{57B7}}
\DeclareUnicodeCharacter{6B20}{\PTchar{0}{57AE}{57DE}{57DE}}
\DeclareUnicodeCharacter{6B21}{\PTchar{0}{57B1}{57E1}{57E1}}
\DeclareUnicodeCharacter{6B62}{\PTchar{0}{582C}{585B}{585B}}
\DeclareUnicodeCharacter{6B63}{\PTchar{0}{582D}{585C}{585C}}
\DeclareUnicodeCharacter{6B64}{\PTchar{0}{582F}{585E}{585E}}
\DeclareUnicodeCharacter{6B65}{\PTchar{0}{5831}{5860}{5860}}
\DeclareUnicodeCharacter{6B77}{\PTchar{0}{584F}{587D}{587D}}
\DeclareUnicodeCharacter{6B78}{\PTchar{0}{5850}{587E}{587E}}
\DeclareUnicodeCharacter{6BB5}{\PTchar{0}{58AB}{5900}{5900}}
\DeclareUnicodeCharacter{6BCD}{\PTchar{0}{58E0}{5934}{5934}}
\DeclareUnicodeCharacter{6BCF}{\PTchar{0}{58E4}{5937}{5937}}
\DeclareUnicodeCharacter{6BD4}{\PTchar{0}{58F1}{5944}{5944}}
\DeclareUnicodeCharacter{6C38}{\PTchar{0}{5993}{59E7}{59E7}}
\DeclareUnicodeCharacter{6C42}{\PTchar{0}{599E}{59F3}{59F3}}
\DeclareUnicodeCharacter{6C7A}{\PTchar{0}{59F3}{5A4B}{5A4B}}
\DeclareUnicodeCharacter{6C92}{\PTchar{0}{5A18}{5A6F}{5A6F}}
\DeclareUnicodeCharacter{6CBF}{\PTchar{0}{5A59}{5AB0}{5AB0}}
\DeclareUnicodeCharacter{6CD5}{\PTchar{0}{5A77}{5ACF}{5ACF}}
\DeclareUnicodeCharacter{6D3B}{\PTchar{0}{5B08}{5B68}{5B68}}
\DeclareUnicodeCharacter{6D41}{\PTchar{0}{5B12}{5B73}{5B73}}
\DeclareUnicodeCharacter{6D88}{\PTchar{0}{5B6F}{5BD6}{5BD6}}
\DeclareUnicodeCharacter{6DB5}{\PTchar{0}{5BB3}{5C1D}{5C1D}}
\DeclareUnicodeCharacter{6DF1}{\PTchar{0}{5C24}{5C92}{5C92}}
\DeclareUnicodeCharacter{6DF7}{\PTchar{0}{5C31}{5C9E}{5C9E}}
\DeclareUnicodeCharacter{6DFA}{\PTchar{0}{5C35}{5CA2}{5CA2}}
\DeclareUnicodeCharacter{6E05}{\PTchar{0}{5C46}{5CB4}{5CB4}}
\DeclareUnicodeCharacter{6E1B}{\PTchar{0}{5C61}{5CCE}{5CCE}}
\DeclareUnicodeCharacter{6E2C}{\PTchar{0}{5C80}{5CEE}{5CEE}}
\DeclareUnicodeCharacter{6E90}{\PTchar{0}{5D22}{5D8F}{5D8F}}
\DeclareUnicodeCharacter{6E96}{\PTchar{0}{5D2B}{5D97}{5D97}}
\DeclareUnicodeCharacter{6EFF}{\PTchar{0}{5DEF}{5E65}{5E65}}
\DeclareUnicodeCharacter{6F0F}{\PTchar{0}{5E0C}{5E81}{5E81}}
\DeclareUnicodeCharacter{6F14}{\PTchar{0}{5E17}{5E8C}{5E8C}}
\DeclareUnicodeCharacter{70BA}{\PTchar{0}{6125}{61A1}{61A1}}
\DeclareUnicodeCharacter{7121}{\PTchar{0}{61E5}{625D}{625D}}
\DeclareUnicodeCharacter{7136}{\PTchar{0}{620F}{6287}{6287}}
\DeclareUnicodeCharacter{7167}{\PTchar{0}{6276}{62E8}{62E8}}
\DeclareUnicodeCharacter{7246}{\PTchar{0}{644E}{64B3}{64B3}}
\DeclareUnicodeCharacter{7247}{\PTchar{0}{6450}{64B5}{64B5}}
\DeclareUnicodeCharacter{7248}{\PTchar{0}{6453}{64B8}{64B8}}
\DeclareUnicodeCharacter{7279}{\PTchar{0}{64AC}{6512}{6512}}
\DeclareUnicodeCharacter{72C0}{\PTchar{0}{6517}{657B}{657B}}
\DeclareUnicodeCharacter{731C}{\PTchar{0}{65A0}{6607}{6607}}
\DeclareUnicodeCharacter{7368}{\PTchar{0}{6628}{6690}{6690}}
\DeclareUnicodeCharacter{737B}{\PTchar{0}{664D}{66B6}{66B6}}
\DeclareUnicodeCharacter{7387}{\PTchar{0}{6665}{66CE}{66CE}}
\DeclareUnicodeCharacter{73FE}{\PTchar{0}{6705}{676F}{676F}}
\DeclareUnicodeCharacter{7403}{\PTchar{0}{670D}{6777}{6777}}
\DeclareUnicodeCharacter{7406}{\PTchar{0}{6712}{677C}{677C}}
\DeclareUnicodeCharacter{751F}{\PTchar{0}{6933}{699F}{699F}}
\DeclareUnicodeCharacter{7522}{\PTchar{0}{6937}{69A3}{69A3}}
\DeclareUnicodeCharacter{7528}{\PTchar{0}{693F}{69AB}{69AB}}
\DeclareUnicodeCharacter{7531}{\PTchar{0}{694E}{69BA}{69BA}}
\DeclareUnicodeCharacter{754C}{\PTchar{0}{6975}{69E1}{69E1}}
\DeclareUnicodeCharacter{7559}{\PTchar{0}{6987}{69F4}{69F4}}
\DeclareUnicodeCharacter{7565}{\PTchar{0}{699D}{6A0B}{6A0B}}
\DeclareUnicodeCharacter{756A}{\PTchar{0}{69A4}{6A13}{6A13}}
\DeclareUnicodeCharacter{756B}{\PTchar{0}{69A5}{6A14}{6A14}}
\DeclareUnicodeCharacter{7570}{\PTchar{0}{69AE}{6A1F}{6A1F}}
\DeclareUnicodeCharacter{7576}{\PTchar{0}{69B6}{6A27}{6A27}}
\DeclareUnicodeCharacter{758A}{\PTchar{0}{69D2}{6A44}{6A44}}
\DeclareUnicodeCharacter{767C}{\PTchar{0}{6BB3}{6C2A}{6C2A}}
\DeclareUnicodeCharacter{7684}{\PTchar{0}{6BBC}{6C33}{6C33}}
\DeclareUnicodeCharacter{7686}{\PTchar{0}{6BC0}{6C37}{6C37}}
\DeclareUnicodeCharacter{76E1}{\PTchar{0}{6C4A}{6CC1}{6CC1}}
\DeclareUnicodeCharacter{76EE}{\PTchar{0}{6C62}{6CD8}{6CD8}}
\DeclareUnicodeCharacter{76F4}{\PTchar{0}{6C6C}{6CE2}{6CE2}}
\DeclareUnicodeCharacter{76F8}{\PTchar{0}{6C72}{6CE8}{6CE8}}
\DeclareUnicodeCharacter{76FE}{\PTchar{0}{6C7E}{6CF4}{6CF4}}
\DeclareUnicodeCharacter{7701}{\PTchar{0}{6C83}{6CF9}{6CF9}}
\DeclareUnicodeCharacter{771F}{\PTchar{0}{6CAB}{6D21}{6D21}}
\DeclareUnicodeCharacter{77DB}{\PTchar{0}{6DDD}{6E5F}{6E5F}}
\DeclareUnicodeCharacter{77E5}{\PTchar{0}{6DF1}{6E73}{6E73}}
\DeclareUnicodeCharacter{77E9}{\PTchar{0}{F402}{F459}{F459}}
\DeclareUnicodeCharacter{77ED}{\PTchar{0}{6DFD}{6E7F}{6E7F}}
\DeclareUnicodeCharacter{7814}{\PTchar{0}{6E3C}{6EBF}{6EBF}}
\DeclareUnicodeCharacter{78B0}{\PTchar{0}{6F19}{6F9B}{6F9B}}
\DeclareUnicodeCharacter{78BA}{\PTchar{0}{6F2B}{6FAD}{6FAD}}
\DeclareUnicodeCharacter{78BC}{\PTchar{0}{6F2E}{6FB0}{6FB0}}
\DeclareUnicodeCharacter{793A}{\PTchar{0}{700F}{7091}{7091}}
\DeclareUnicodeCharacter{79C1}{\PTchar{0}{7118}{7197}{7197}}
\DeclareUnicodeCharacter{79D2}{\PTchar{0}{7131}{71AF}{71AF}}
\DeclareUnicodeCharacter{79FB}{\PTchar{0}{7171}{71EF}{71EF}}
\DeclareUnicodeCharacter{7A0B}{\PTchar{0}{F414}{F46C}{F46C}}
\DeclareUnicodeCharacter{7A2E}{\PTchar{0}{71CB}{724A}{724A}}
\DeclareUnicodeCharacter{7A31}{\PTchar{0}{71D3}{7252}{7252}}
\DeclareUnicodeCharacter{7A3F}{\PTchar{0}{71EF}{726E}{726E}}
\DeclareUnicodeCharacter{7A76}{\PTchar{0}{7256}{72D4}{72D4}}
\DeclareUnicodeCharacter{7A7A}{\PTchar{0}{7260}{72DE}{72DE}}
\DeclareUnicodeCharacter{7A84}{\PTchar{0}{727B}{72F9}{72F9}}
\DeclareUnicodeCharacter{7A97}{\PTchar{0}{72AE}{732C}{732C}}
\DeclareUnicodeCharacter{7AAE}{\PTchar{0}{72DE}{735C}{735C}}
\DeclareUnicodeCharacter{7ACB}{\PTchar{0}{7331}{73AF}{73AF}}
\DeclareUnicodeCharacter{7ADF}{\PTchar{0}{7356}{73D4}{73D4}}
\DeclareUnicodeCharacter{7AEF}{\PTchar{0}{737A}{73F8}{73F8}}
\DeclareUnicodeCharacter{7B26}{\PTchar{0}{73E0}{745F}{745F}}
\DeclareUnicodeCharacter{7B2C}{\PTchar{0}{73EF}{746E}{746E}}
\DeclareUnicodeCharacter{7B46}{\PTchar{0}{741E}{749C}{749C}}
\DeclareUnicodeCharacter{7B49}{\PTchar{0}{7424}{74A2}{74A2}}
\DeclareUnicodeCharacter{7B97}{\PTchar{0}{74C6}{7541}{7541}}
\DeclareUnicodeCharacter{7BA1}{\PTchar{0}{74DD}{755A}{755A}}
\DeclareUnicodeCharacter{7BB1}{\PTchar{0}{74F7}{7575}{7575}}
\DeclareUnicodeCharacter{7BC0}{\PTchar{0}{7515}{7592}{7592}}
\DeclareUnicodeCharacter{7BC4}{\PTchar{0}{751B}{7598}{7598}}
\DeclareUnicodeCharacter{7C21}{\PTchar{0}{75EC}{7669}{7669}}
\DeclareUnicodeCharacter{7C64}{\PTchar{0}{767F}{7700}{7700}}
\DeclareUnicodeCharacter{7CBE}{\PTchar{0}{773E}{77C0}{77C0}}
\DeclareUnicodeCharacter{7CFB}{\PTchar{0}{77CC}{784E}{784E}}
\DeclareUnicodeCharacter{7D00}{\PTchar{0}{77D3}{7855}{7855}}
\DeclareUnicodeCharacter{7D04}{\PTchar{0}{77DB}{785D}{785D}}
\DeclareUnicodeCharacter{7D0D}{\PTchar{0}{77F0}{7871}{7871}}
\DeclareUnicodeCharacter{7D19}{\PTchar{0}{780A}{788B}{788B}}
\DeclareUnicodeCharacter{7D20}{\PTchar{0}{781B}{789C}{789C}}
\DeclareUnicodeCharacter{7D22}{\PTchar{0}{781F}{78A0}{78A0}}
\DeclareUnicodeCharacter{7D30}{\PTchar{0}{7837}{78B8}{78B8}}
\DeclareUnicodeCharacter{7D42}{\PTchar{0}{7859}{78DA}{78DA}}
\DeclareUnicodeCharacter{7D44}{\PTchar{0}{785D}{78DE}{78DE}}
\DeclareUnicodeCharacter{7D50}{\PTchar{0}{7875}{78F6}{78F6}}
\DeclareUnicodeCharacter{7D55}{\PTchar{0}{787E}{78FF}{78FF}}
\DeclareUnicodeCharacter{7D66}{\PTchar{0}{78A1}{7922}{7922}}
\DeclareUnicodeCharacter{7D71}{\PTchar{0}{78B5}{7936}{7936}}
\DeclareUnicodeCharacter{7D93}{\PTchar{0}{78F9}{797A}{797A}}
\DeclareUnicodeCharacter{7DB2}{\PTchar{0}{793F}{79C1}{79C1}}
\DeclareUnicodeCharacter{7DB4}{\PTchar{0}{7943}{79C5}{79C5}}
\DeclareUnicodeCharacter{7DCA}{\PTchar{0}{7973}{79F5}{79F5}}
\DeclareUnicodeCharacter{7DDA}{\PTchar{0}{7995}{7A18}{7A18}}
\DeclareUnicodeCharacter{7DE8}{\PTchar{0}{79B3}{7A36}{7A36}}
\DeclareUnicodeCharacter{7E2E}{\PTchar{0}{7A48}{7ACB}{7ACB}}
\DeclareUnicodeCharacter{7E3D}{\PTchar{0}{7A6A}{7AED}{7AED}}
\DeclareUnicodeCharacter{7E54}{\PTchar{0}{7A9A}{7B1E}{7B1E}}
\DeclareUnicodeCharacter{7F3A}{\PTchar{0}{7BE7}{7C6D}{7C6D}}
\DeclareUnicodeCharacter{7F6E}{\PTchar{0}{7C47}{7CCC}{7CCC}}
\DeclareUnicodeCharacter{7F72}{\PTchar{0}{7C4E}{7CD3}{7CD3}}
\DeclareUnicodeCharacter{7FA9}{\PTchar{0}{7CAF}{7D36}{7D36}}
\DeclareUnicodeCharacter{7FFB}{\PTchar{0}{7D6C}{7DFF}{7DFF}}
\DeclareUnicodeCharacter{8003}{\PTchar{0}{7D7E}{7E13}{7E13}}
\DeclareUnicodeCharacter{8005}{\PTchar{0}{7D81}{7E16}{7E16}}
\DeclareUnicodeCharacter{800C}{\PTchar{0}{7D8C}{7E21}{7E21}}
\DeclareUnicodeCharacter{8017}{\PTchar{0}{F46D}{7E36}{7E36}}
\DeclareUnicodeCharacter{806F}{\PTchar{0}{7E53}{7EE4}{7EE4}}
\DeclareUnicodeCharacter{8072}{\PTchar{0}{7E5D}{7EEE}{7EEE}}
\DeclareUnicodeCharacter{80CC}{\PTchar{0}{7F11}{7F9D}{7F9D}}
\DeclareUnicodeCharacter{80FD}{\PTchar{0}{7F7B}{8008}{8008}}
\DeclareUnicodeCharacter{81EA}{\PTchar{0}{817F}{8205}{8205}}
\DeclareUnicodeCharacter{81F3}{\PTchar{0}{818F}{8218}{8218}}
\DeclareUnicodeCharacter{81F4}{\PTchar{0}{8192}{821B}{821B}}
\DeclareUnicodeCharacter{8207}{\PTchar{0}{81B5}{8243}{8243}}
\DeclareUnicodeCharacter{8209}{\PTchar{0}{81B9}{8248}{8248}}
\DeclareUnicodeCharacter{820A}{\PTchar{0}{81BC}{824B}{824B}}
\DeclareUnicodeCharacter{822C}{\PTchar{0}{8206}{8299}{8299}}
\DeclareUnicodeCharacter{8272}{\PTchar{0}{82B3}{8348}{8348}}
\DeclareUnicodeCharacter{82E5}{\PTchar{0}{83A1}{8435}{8435}}
\DeclareUnicodeCharacter{843D}{\PTchar{0}{867B}{86FE}{86FE}}
\DeclareUnicodeCharacter{84CB}{\PTchar{0}{87D1}{884F}{884F}}
\DeclareUnicodeCharacter{8655}{\PTchar{0}{8B9C}{8C0A}{8C0A}}
\DeclareUnicodeCharacter{865F}{\PTchar{0}{8BB0}{8C1D}{8C1D}}
\DeclareUnicodeCharacter{884C}{\PTchar{0}{8F04}{8F66}{8F66}}
\DeclareUnicodeCharacter{8853}{\PTchar{0}{8F0F}{8F71}{8F71}}
\DeclareUnicodeCharacter{8868}{\PTchar{0}{8F2E}{8F91}{8F91}}
\DeclareUnicodeCharacter{88AB}{\PTchar{0}{8FB2}{9008}{9008}}
\DeclareUnicodeCharacter{88DC}{\PTchar{0}{9019}{9069}{9069}}
\DeclareUnicodeCharacter{88E1}{\PTchar{0}{9025}{9075}{9075}}
\DeclareUnicodeCharacter{88FD}{\PTchar{0}{9065}{90AF}{90AF}}
\DeclareUnicodeCharacter{8907}{\PTchar{0}{9076}{90C0}{90C0}}
\DeclareUnicodeCharacter{8981}{\PTchar{0}{919F}{91D2}{91D2}}
\DeclareUnicodeCharacter{8986}{\PTchar{0}{91A8}{91DA}{91DA}}
\DeclareUnicodeCharacter{898B}{\PTchar{0}{91B2}{91E4}{91E4}}
\DeclareUnicodeCharacter{898F}{\PTchar{0}{91B6}{91E8}{91E8}}
\DeclareUnicodeCharacter{8996}{\PTchar{0}{91C2}{91F2}{91F2}}
\DeclareUnicodeCharacter{89D2}{\PTchar{0}{921B}{9248}{9248}}
\DeclareUnicodeCharacter{89E3}{\PTchar{0}{9242}{926E}{926E}}
\DeclareUnicodeCharacter{89F8}{\PTchar{0}{926D}{9295}{9295}}
\DeclareUnicodeCharacter{8A00}{\PTchar{0}{9280}{92A8}{92A8}}
\DeclareUnicodeCharacter{8A02}{\PTchar{0}{9284}{92AC}{92AC}}
\DeclareUnicodeCharacter{8A08}{\PTchar{0}{928F}{92B7}{92B7}}
\DeclareUnicodeCharacter{8A0E}{\PTchar{0}{929A}{92C1}{92C1}}
\DeclareUnicodeCharacter{8A18}{\PTchar{0}{92B1}{92D8}{92D8}}
\DeclareUnicodeCharacter{8A2D}{\PTchar{0}{92DE}{9304}{9304}}
\DeclareUnicodeCharacter{8A31}{\PTchar{0}{92E5}{930A}{930A}}
\DeclareUnicodeCharacter{8A34}{\PTchar{0}{92EB}{9310}{9310}}
\DeclareUnicodeCharacter{8A55}{\PTchar{0}{9334}{9351}{9351}}
\DeclareUnicodeCharacter{8A5E}{\PTchar{0}{9346}{9362}{9362}}
\DeclareUnicodeCharacter{8A66}{\PTchar{0}{9356}{9372}{9372}}
\DeclareUnicodeCharacter{8A71}{\PTchar{0}{936E}{9388}{9388}}
\DeclareUnicodeCharacter{8A72}{\PTchar{0}{9370}{938A}{938A}}
\DeclareUnicodeCharacter{8A73}{\PTchar{0}{9372}{938C}{938C}}
\DeclareUnicodeCharacter{8A8C}{\PTchar{0}{93A4}{93BF}{93BF}}
\DeclareUnicodeCharacter{8A8D}{\PTchar{0}{93A7}{93C2}{93C2}}
\DeclareUnicodeCharacter{8AA4}{\PTchar{0}{93D7}{93F2}{93F2}}
\DeclareUnicodeCharacter{8AAA}{\PTchar{0}{93E6}{9401}{9401}}
\DeclareUnicodeCharacter{8AB0}{\PTchar{0}{93F4}{940E}{940E}}
\DeclareUnicodeCharacter{8ABF}{\PTchar{0}{9412}{9429}{9429}}
\DeclareUnicodeCharacter{8ACB}{\PTchar{0}{942E}{9443}{9443}}
\DeclareUnicodeCharacter{8AD6}{\PTchar{0}{9448}{945D}{945D}}
\DeclareUnicodeCharacter{8B02}{\PTchar{0}{94B1}{94BE}{94BE}}
\DeclareUnicodeCharacter{8B49}{\PTchar{0}{955E}{955C}{955C}}
\DeclareUnicodeCharacter{8B58}{\PTchar{0}{9585}{9582}{9582}}
\DeclareUnicodeCharacter{8B5C}{\PTchar{0}{958D}{958A}{958A}}
\DeclareUnicodeCharacter{8B6F}{\PTchar{0}{95BA}{95B0}{95B0}}
\DeclareUnicodeCharacter{8B70}{\PTchar{0}{95BC}{95B2}{95B2}}
\DeclareUnicodeCharacter{8B77}{\PTchar{0}{95CA}{95C0}{95C0}}
\DeclareUnicodeCharacter{8B80}{\PTchar{0}{95E2}{95D6}{95D6}}
\DeclareUnicodeCharacter{8B8A}{\PTchar{0}{95FA}{95ED}{95ED}}
\DeclareUnicodeCharacter{8B93}{\PTchar{0}{960F}{9601}{9601}}
\DeclareUnicodeCharacter{8C61}{\PTchar{0}{9713}{9706}{9706}}
\DeclareUnicodeCharacter{8CA0}{\PTchar{0}{977A}{9777}{9777}}
\DeclareUnicodeCharacter{8CA2}{\PTchar{0}{977C}{9779}{9779}}
\DeclareUnicodeCharacter{8CAC}{\PTchar{0}{978E}{978A}{978A}}
\DeclareUnicodeCharacter{8CBB}{\PTchar{0}{97A1}{979E}{979E}}
\DeclareUnicodeCharacter{8CC7}{\PTchar{0}{97B6}{97B4}{97B4}}
\DeclareUnicodeCharacter{8CEA}{\PTchar{0}{97EC}{97ED}{97ED}}
\DeclareUnicodeCharacter{8CF4}{\PTchar{0}{97FA}{97FB}{97FB}}
\DeclareUnicodeCharacter{8D70}{\PTchar{0}{98A5}{98A6}{98A6}}
\DeclareUnicodeCharacter{8D77}{\PTchar{0}{F512}{F56B}{F56B}}
\DeclareUnicodeCharacter{8D85}{\PTchar{0}{98C3}{98C3}{98C3}}
\DeclareUnicodeCharacter{8D8A}{\PTchar{0}{98CA}{98C9}{98C9}}
\DeclareUnicodeCharacter{8DB3}{\PTchar{0}{991D}{9909}{9909}}
\DeclareUnicodeCharacter{8DD1}{\PTchar{0}{994A}{9936}{9936}}
\DeclareUnicodeCharacter{8DDD}{\PTchar{0}{F515}{F56E}{F56E}}
\DeclareUnicodeCharacter{8DE8}{\PTchar{0}{9969}{9956}{9956}}
\DeclareUnicodeCharacter{8DEF}{\PTchar{0}{9972}{995F}{995F}}
\DeclareUnicodeCharacter{8DF3}{\PTchar{0}{9977}{9965}{9965}}
\DeclareUnicodeCharacter{8E8D}{\PTchar{0}{9A86}{9A73}{9A73}}
\DeclareUnicodeCharacter{8EAB}{\PTchar{0}{9AC3}{9AB0}{9AB0}}
\DeclareUnicodeCharacter{8EF8}{\PTchar{0}{9B43}{9B28}{9B28}}
\DeclareUnicodeCharacter{8F03}{\PTchar{0}{9B4F}{9B34}{9B34}}
\DeclareUnicodeCharacter{8F09}{\PTchar{0}{9B57}{9B3C}{9B3C}}
\DeclareUnicodeCharacter{8F14}{\PTchar{0}{9B67}{9B4B}{9B4B}}
\DeclareUnicodeCharacter{8F2A}{\PTchar{0}{9B94}{9B79}{9B79}}
\DeclareUnicodeCharacter{8F2F}{\PTchar{0}{9B9E}{9B83}{9B83}}
\DeclareUnicodeCharacter{8F38}{\PTchar{0}{9BB0}{9B98}{9B98}}
\DeclareUnicodeCharacter{8F49}{\PTchar{0}{9BD1}{9BBA}{9BBA}}
\DeclareUnicodeCharacter{8FD1}{\PTchar{0}{9CBD}{9CA5}{9CA5}}
\DeclareUnicodeCharacter{8FD4}{\PTchar{0}{9CC7}{9CAF}{9CAF}}
\DeclareUnicodeCharacter{8FEB}{\PTchar{0}{9CFB}{9CE2}{9CE2}}
\DeclareUnicodeCharacter{8FF0}{\PTchar{0}{9D09}{9CEF}{9CEF}}
\DeclareUnicodeCharacter{8FF4}{\PTchar{0}{9D11}{9CF7}{9CF7}}
\DeclareUnicodeCharacter{9000}{\PTchar{0}{9D37}{9D1B}{9D1B}}
\DeclareUnicodeCharacter{9001}{\PTchar{0}{9D3A}{9D1E}{9D1E}}
\DeclareUnicodeCharacter{9003}{\PTchar{0}{9D40}{9D24}{9D24}}
\DeclareUnicodeCharacter{9006}{\PTchar{0}{9D49}{9D2D}{9D2D}}
\DeclareUnicodeCharacter{9010}{\PTchar{0}{9D61}{9D45}{9D45}}
\DeclareUnicodeCharacter{9014}{\PTchar{0}{9D6B}{9D4F}{9D4F}}
\DeclareUnicodeCharacter{9019}{\PTchar{0}{9D7A}{9D5E}{9D5E}}
\DeclareUnicodeCharacter{901A}{\PTchar{0}{9D7D}{9D61}{9D61}}
\DeclareUnicodeCharacter{901F}{\PTchar{0}{9D8C}{9D6F}{9D6F}}
\DeclareUnicodeCharacter{9020}{\PTchar{0}{9D90}{9D73}{9D73}}
\DeclareUnicodeCharacter{9023}{\PTchar{0}{9D9C}{9D7F}{9D7F}}
\DeclareUnicodeCharacter{9031}{\PTchar{0}{9DBC}{9D9D}{9D9D}}
\DeclareUnicodeCharacter{9032}{\PTchar{0}{9DC0}{9DA1}{9DA1}}
\DeclareUnicodeCharacter{903C}{\PTchar{0}{9DD9}{9DBA}{9DBA}}
\DeclareUnicodeCharacter{9047}{\PTchar{0}{9DF7}{9DD6}{9DD6}}
\DeclareUnicodeCharacter{904B}{\PTchar{0}{9E01}{9DE0}{9DE0}}
\DeclareUnicodeCharacter{904D}{\PTchar{0}{9E07}{9DE6}{9DE6}}
\DeclareUnicodeCharacter{904E}{\PTchar{0}{9E0B}{9DEA}{9DEA}}
\DeclareUnicodeCharacter{9053}{\PTchar{0}{9E1B}{9DFB}{9DFB}}
\DeclareUnicodeCharacter{9054}{\PTchar{0}{9E1E}{9DFE}{9DFE}}
\DeclareUnicodeCharacter{905E}{\PTchar{0}{9E3B}{9E1A}{9E1A}}
\DeclareUnicodeCharacter{9060}{\PTchar{0}{9E3F}{9E1E}{9E1E}}
\DeclareUnicodeCharacter{9069}{\PTchar{0}{9E59}{9E38}{9E38}}
\DeclareUnicodeCharacter{906E}{\PTchar{0}{9E66}{9E45}{9E45}}
\DeclareUnicodeCharacter{9078}{\PTchar{0}{9E83}{9E61}{9E61}}
\DeclareUnicodeCharacter{9084}{\PTchar{0}{9EA9}{9E85}{9E85}}
\DeclareUnicodeCharacter{908A}{\PTchar{0}{9EB9}{9E95}{9E95}}
\DeclareUnicodeCharacter{90A3}{\PTchar{0}{9EE4}{9EC1}{9EC1}}
\DeclareUnicodeCharacter{90E8}{\PTchar{0}{9F49}{9F28}{9F28}}
\DeclareUnicodeCharacter{90FD}{\PTchar{0}{9F6B}{9F49}{9F49}}
\DeclareUnicodeCharacter{9130}{\PTchar{0}{9FCC}{9FAA}{9FAA}}
\DeclareUnicodeCharacter{914D}{\PTchar{0}{A00C}{9FE6}{9FE6}}
\DeclareUnicodeCharacter{91CB}{\PTchar{0}{A12E}{A104}{A104}}
\DeclareUnicodeCharacter{91CD}{\PTchar{0}{A130}{A106}{A106}}
\DeclareUnicodeCharacter{91CF}{\PTchar{0}{A132}{A108}{A108}}
\DeclareUnicodeCharacter{91DD}{\PTchar{0}{A141}{A121}{A121}}
\DeclareUnicodeCharacter{9304}{\PTchar{0}{A307}{A356}{A356}}
\DeclareUnicodeCharacter{9328}{\PTchar{0}{A346}{A39D}{A39D}}
\DeclareUnicodeCharacter{932F}{\PTchar{0}{A350}{A3AD}{A3AD}}
\DeclareUnicodeCharacter{9375}{\PTchar{0}{A3C8}{A437}{A437}}
\DeclareUnicodeCharacter{93C8}{\PTchar{0}{A462}{A4DD}{A4DD}}
\DeclareUnicodeCharacter{93E1}{\PTchar{0}{A498}{A516}{A516}}
\DeclareUnicodeCharacter{9418}{\PTchar{0}{A500}{A589}{A589}}
\DeclareUnicodeCharacter{9577}{\PTchar{0}{A6BC}{A74F}{A74F}}
\DeclareUnicodeCharacter{9580}{\PTchar{0}{A6C8}{A75B}{A75B}}
\DeclareUnicodeCharacter{9589}{\PTchar{0}{A6D2}{A765}{A765}}
\DeclareUnicodeCharacter{958B}{\PTchar{0}{A6D4}{A767}{A767}}
\DeclareUnicodeCharacter{9593}{\PTchar{0}{A6E1}{A774}{A774}}
\DeclareUnicodeCharacter{95B1}{\PTchar{0}{A712}{A7A5}{A7A5}}
\DeclareUnicodeCharacter{95DC}{\PTchar{0}{A75D}{A7EF}{A7EF}}
\DeclareUnicodeCharacter{963B}{\PTchar{0}{A7D0}{A862}{A862}}
\DeclareUnicodeCharacter{9644}{\PTchar{0}{A7DB}{A86D}{A86D}}
\DeclareUnicodeCharacter{964D}{\PTchar{0}{A7E7}{A87A}{A87A}}
\DeclareUnicodeCharacter{9650}{\PTchar{0}{A7EC}{A87F}{A87F}}
\DeclareUnicodeCharacter{9664}{\PTchar{0}{A809}{A89D}{A89D}}
\DeclareUnicodeCharacter{9673}{\PTchar{0}{A823}{A8B7}{A8B7}}
\DeclareUnicodeCharacter{968E}{\PTchar{0}{A857}{A8EC}{A8EC}}
\DeclareUnicodeCharacter{969B}{\PTchar{0}{A86D}{A902}{A902}}
\DeclareUnicodeCharacter{96A8}{\PTchar{0}{A884}{A91A}{A91A}}
\DeclareUnicodeCharacter{96C6}{\PTchar{0}{A8C3}{A959}{A959}}
\DeclareUnicodeCharacter{96D9}{\PTchar{0}{A8EB}{A981}{A981}}
\DeclareUnicodeCharacter{96E2}{\PTchar{0}{A901}{A997}{A997}}
\DeclareUnicodeCharacter{96F6}{\PTchar{0}{A929}{A9BC}{A9BC}}
\DeclareUnicodeCharacter{9700}{\PTchar{0}{A941}{A9CF}{A9CF}}
\DeclareUnicodeCharacter{975E}{\PTchar{0}{AA26}{AA9E}{AA9E}}
\DeclareUnicodeCharacter{9760}{\PTchar{0}{AA2C}{AAA4}{AAA4}}
\DeclareUnicodeCharacter{9762}{\PTchar{0}{AA33}{AAAB}{AAAB}}
\DeclareUnicodeCharacter{97FF}{\PTchar{0}{AB4C}{ABB7}{ABB7}}
\DeclareUnicodeCharacter{9801}{\PTchar{0}{AB50}{ABBB}{ABBB}}
\DeclareUnicodeCharacter{9802}{\PTchar{0}{AB51}{ABBC}{ABBC}}
\DeclareUnicodeCharacter{9805}{\PTchar{0}{AB56}{ABC1}{ABC1}}
\DeclareUnicodeCharacter{9806}{\PTchar{0}{AB57}{ABC2}{ABC2}}
\DeclareUnicodeCharacter{9808}{\PTchar{0}{AB59}{ABC4}{ABC4}}
\DeclareUnicodeCharacter{9810}{\PTchar{0}{AB63}{ABCF}{ABCF}}
\DeclareUnicodeCharacter{9846}{\PTchar{0}{ABBC}{AC24}{AC24}}
\DeclareUnicodeCharacter{984C}{\PTchar{0}{ABC5}{AC2D}{AC2D}}
\DeclareUnicodeCharacter{984D}{\PTchar{0}{ABC7}{AC2F}{AC2F}}
\DeclareUnicodeCharacter{985E}{\PTchar{0}{ABE2}{AC4A}{AC4A}}
\DeclareUnicodeCharacter{9867}{\PTchar{0}{ABF4}{AC5A}{AC5A}}
\DeclareUnicodeCharacter{986F}{\PTchar{0}{AC01}{AC66}{AC66}}
\DeclareUnicodeCharacter{9918}{\PTchar{0}{AD3F}{ADA0}{ADA0}}
\DeclareUnicodeCharacter{9996}{\PTchar{0}{AE42}{AE99}{AE99}}
\DeclareUnicodeCharacter{99C1}{\PTchar{0}{AE90}{AEE6}{AEE6}}
\DeclareUnicodeCharacter{9A57}{\PTchar{0}{AF95}{AFE8}{AFE8}}
\DeclareUnicodeCharacter{9A5F}{\PTchar{0}{AFA6}{AFF7}{AFF7}}
\DeclareUnicodeCharacter{9AD4}{\PTchar{0}{B07C}{B0C9}{B0C9}}
\DeclareUnicodeCharacter{9AD8}{\PTchar{0}{B089}{B0D6}{B0D6}}
\DeclareUnicodeCharacter{9B54}{\PTchar{0}{B1A0}{B1E9}{B1E9}}
\DeclareUnicodeCharacter{9EBC}{\PTchar{0}{B72E}{B777}{B777}}
\DeclareUnicodeCharacter{9EDE}{\PTchar{0}{B77A}{B7C5}{B7C5}}
\DeclareUnicodeCharacter{9F4A}{\PTchar{0}{B868}{B8B6}{B8B6}}
\DeclareUnicodeCharacter{FF08}{\PTchar{2}{E666}{E6AE}{E6AE}}
\DeclareUnicodeCharacter{FF09}{\PTchar{1}{E667}{E6AF}{E6AF}}
\DeclareUnicodeCharacter{FF0B}{\PTchar{0}{E669}{E6B1}{E6B1}}
\DeclareUnicodeCharacter{FF0C}{\PTchar{1}{F64F}{F6AC}{F6AC}\allowbreak{}}
\DeclareUnicodeCharacter{FF0F}{\PTchar{0}{E66D}{E6B5}{E6B5}}
\DeclareUnicodeCharacter{FF1A}{\PTchar{1}{E678}{E6C0}{E6C0}}
\DeclareUnicodeCharacter{FF1D}{\PTchar{0}{E67B}{E6C3}{E6C3}}
\DeclareUnicodeCharacter{FF1F}{\PTchar{1}{E67D}{E6C5}{E6C5}}
\DeclareUnicodeCharacter{FF5C}{\PTchar{0}{E6BA}{E702}{E702}}

\definecolor{ink}{HTML}{172F43}
\definecolor{soft}{HTML}{4D6574}
\definecolor{jade}{HTML}{006C64}
\definecolor{mist}{HTML}{EAF5F2}
\definecolor{fog}{HTML}{F2F6F8}
\definecolor{line}{HTML}{C6D9DD}
\definecolor{copper}{HTML}{984513}
\begin{document}
\pdfoutline goto name{pg1} count 0 {\pdfescapestring{\pdfunescapehex{FEFF4F60554F621167096C926709FF0C6211554F54EA4E00523B}}}
\pdfoutline goto name{pg2} count 0 {\pdfescapestring{\pdfunescapehex{FEFF4F5C800576848A71}}}
\pdfoutline goto name{pg3} count 0 {\pdfescapestring{\pdfunescapehex{FEFF003100205148628A300C54EA4E00523B300D5BEB621053EF4EE568385C0D7684554F984C}}}
\pdfoutline goto name{pg4} count 0 {\pdfescapestring{\pdfunescapehex{FEFF003200204EC09EBC624D7B974E005F35300C6C926709300D76848B4966F8}}}
\pdfoutline goto name{pg5} count 0 {\pdfescapestring{\pdfunescapehex{FEFF003300209B54885365B9584A59824F55907851FA6642523B}}}
\pdfoutline goto name{pg6} count 2 {\pdfescapestring{\pdfunescapehex{FEFF0034002052699918554F984C76847CBE78BA5F625F0F}}}
\pdfoutline goto name{pg7} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0034002E00320020540C4E005F3588684E0A7684522A884C96505236}}}
\pdfoutline goto name{pg8} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0034002E0034002063A589F89EDE300159475076602782075171540C5B50984C}}}
\pdfoutline goto name{pg9} count 2 {\pdfescapestring{\pdfunescapehex{FEFF00350020540C4E005708768451697AEFFF0C8AB04F8663A5624BFF1F}}}
\pdfoutline goto name{pg10} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0035002E0032002075594E0B6574657899186578FF0C6392966467005F8C4E005C0D}}}
\pdfoutline goto name{pg11} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0035002E003300207531539F88688B8051FA4E006B2171214EBA63A5624B76846642523B}}}
\pdfoutline goto name{pg12} count 1 {\pdfescapestring{\pdfunescapehex{FEFF0036002053CD4F8B7246820763A752365BE69A57}}}
\pdfoutline goto name{pg13} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0036002E00340020591A4E00884C6642FF0C8CA08B4966F878BA5BE65B585728}}}
\pdfoutline goto name{pg14} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0037002052066D415BE69A57820773687ACB5FA98DD1}}}
\pdfoutline goto name{pg15} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0038002078147A7665B96CD53001754C7DDA8207672A89E3554F984C}}}
\pdfoutline goto name{pg16} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00390020820765E267095DE54F5C768495DC4FC2FF0800520065006C006100740065006400200077006F0072006BFF09}}}
\pdfoutline goto name{pg17} count 8 {\pdfescapestring{\pdfunescapehex{FEFF96449304002000413000516C5F0F57168B5C}}}
\pdfoutline goto name{pg17} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00300031201300300037002052245B9A5668820798108A2D524D6BB5}}}
\pdfoutline goto name{pg18} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00300038201300310034002064F45145898F524753CA65E9671F63A556DE}}}
\pdfoutline goto name{pg19} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00310035201300320031002052067D4482078F035C0F4EBA6578}}}
\pdfoutline goto name{pg20} count 0 {\pdfescapestring{\pdfunescapehex{FEFF0032003220130032003800209AD85EA64E0B964D53CA56FA5B9A4EBA6578}}}
\pdfoutline goto name{pg21} count 0 {\pdfescapestring{\pdfunescapehex{FEFF003200392013003300350020689D4EF682075171540C5C3A5EA6}}}
\pdfoutline goto name{pg22} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00330036201300340032002066FF63DB300163A55408820752066D41}}}
\pdfoutline goto name{pg23} count 0 {\pdfescapestring{\pdfunescapehex{FEFF003400332013003400390020900051FA93C8548C7AEF9EDE907853D6}}}
\pdfoutline goto name{pg24} count 0 {\pdfescapestring{\pdfunescapehex{FEFF00350030201300350036002088DC514569CB902053CA908A754C689D4EF6}}}
\pdfoutline goto name{pg25} count 3 {\pdfescapestring{\pdfunescapehex{FEFF9644930400200042002053EF5B9A4F4D76845F625F0F96738FF0}}}
\pdfoutline goto name{pg26} count 0 {\pdfescapestring{\pdfunescapehex{FEFF9644930400200042002051697AEF820767005C0F6027}}}
\pdfoutline goto name{pg27} count 0 {\pdfescapestring{\pdfunescapehex{FEFF964493040020004200208B028A5E30018B8A657882074F866E90}}}
\pdfoutline goto name{pg28} count 0 {\pdfescapestring{\pdfunescapehex{FEFF964493040020004200208DE86A217D4468385C0D8207534A57088B4966F8}}}
\pdfoutline goto name{pg29} count 2 {\pdfescapestring{\pdfunescapehex{FEFF9644930400200043002073687ACB9A57653682077D718A0853E35F91}}}
\pdfoutline goto name{pg30} count 0 {\pdfescapestring{\pdfunescapehex{FEFF964493040020004300204EE3865F82076A9468485C0D7167}}}
\pdfoutline goto name{pg31} count 0 {\pdfescapestring{\pdfunescapehex{FEFF9644930400200043002078147A7652065DE5}}}
\pdfoutline goto name{pg32} count 1 {\pdfescapestring{\pdfunescapehex{FEFF53C380036587737B3000005B0031201300310031005D}}}
\pdfoutline goto name{pg33} count 0 {\pdfescapestring{\pdfunescapehex{FEFF53C380036587737B3000005B00310032201300320031005D}}}

\newcommand{\PTactual}[2]{\pdfliteral direct{/Span << /ActualText <FEFF#1> >> BDC}#2\pdfliteral direct{EMC}}
\let\PTorigne\ne
\renewcommand{\ne}{\mathrel{\PTactual{2260}{\PTorigne}}}
\let\PTorignotin\notin
\renewcommand{\notin}{\mathrel{\PTactual{2209}{\PTorignotin}}}
\let\PTorigmapsto\mapsto
\renewcommand{\mapsto}{\mathrel{\PTactual{21A6}{\PTorigmapsto}}}
\let\PTorigsetminus\setminus
\renewcommand{\setminus}{\mathbin{\PTactual{2216}{\PTorigsetminus}}}
\let\PTorigmid\mid
\renewcommand{\mid}{\mathrel{\PTactual{2223}{\PTorigmid}}}
\let\PTorigLongleftrightarrow\Longleftrightarrow
\renewcommand{\Longleftrightarrow}{\mathrel{\PTactual{27FA}{\PTorigLongleftrightarrow}}}
\let\PToriglongrightarrow\longrightarrow
\renewcommand{\longrightarrow}{\mathrel{\PTactual{27F6}{\PToriglongrightarrow}}}
\rightskip=0pt plus 2.12em\relax\color{ink}\tolerance=2500\emergencystretch=2em
\setlength{\fboxsep}{8pt}
\pdfdest name{pg1} xyz
\def\topic{構造式判定器}
\fontsize{10.55}{16.85}\selectfont\setlength{\parskip}{5.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace*{6pt}{\sffamily\bfseries\fontsize{29.0}{38.3}\selectfont\color{ink}你問我有沒有，我問哪一刻\par}
{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{ink}孤獨跑者問題的構造式判定器與整數證書\par}
{\sffamily\fontsize{10}{15}\selectfont\color{jade}Chin Sook Ling (Tuzi)\par}\vspace{2pt}{\color{jade}\hrule height 1.25pt}\vspace{4pt}
{\sffamily\fontsize{9.6}{13}\selectfont\color{soft}Independent researcher, Shah Alam, Selangor, Malaysia\par}
{\sffamily\fontsize{9.6}{13}\selectfont\color{soft}ORCID \PTlink{https://orcid.org/0009-0000-0062-2705}{0009-0000-0062-2705}　｜　預印本 v1.0（2027-01-01）\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.2}{17.4}\selectfont\color{jade}摘要\par}
給定一位參考跑者和其餘跑者的非零整數相對速度，怎樣交出一個人人都能核對的安全時刻？魔術方塊（Magic Cube）按輸入選取候選，以整數驗收。Lean 參考核心回傳一個合格的有理時刻或 \mbox{\ttfamily\color{jade} none}。定理 \mbox{\ttfamily\color{jade} decision} 保證回傳 \mbox{\ttfamily\color{jade} none} 時無有理解。Python 終端 R5 在無解時另交半圈退出鏈，由 $x\mapsto1-x$ 補齊全圈。Lean 已核驗這種鏈足以排除有理解（\mbox{\ttfamily\color{jade} half\_NO}）。第 2 節以紙面推導說明 R5 必停機，且無解時必產出鏈。\par
端點窮舉亦可判定。本文的貢獻在可核證書的格式與分流，並從同一圈的兩端導出接手速度的整數限制。能否在所有合法輸入上排除負證書，仍是開放問題。\par
依計畫紀錄，唯一人類參與者 Tuzi 提問、定紀律並決定發布。數學推導、反駁與複核由 AI 席位完成，形式化部分由 Lean 核驗。本稿未經外部同行評審。\par
{\sffamily\bfseries\color{ink} 關鍵詞}　孤獨跑者猜想（Lonely Runner Conjecture）　·　有理時刻　·　整數證書　·　Lean 4\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.2}{17.4}\selectfont\color{jade}三十秒驗一個時刻\par}
四人從同一點起跑。以其中一人為參考，另三人的相對速度為 $1,11,12$ 圈／單位時間。魔方交出 $t=19/48$。將每個速度乘 19，除以 48 取餘數，再取離 0 或 48 較近的距離。\par
{\sffamily\bfseries\color{ink} 表 1　同一個分母，三次整數驗算}\par
\par\begingroup\sffamily\fontsize{9.70}{14.00}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.2400\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2900\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2800\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1900\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.24pt}\color{white}\bfseries 相對速度 $v$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries $19v\bmod 48$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 折疊餘數 $z$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries $4z-48$\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} 1\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}19\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}19\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}28\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.24pt}\bfseries\color{jade} 11\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}17\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}17\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}20\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} 12\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}36\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}12\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}0\rule[-6.96pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

三個差額都非負。速度 12 的跑者剛好相距四分之一圈。如果把「至少」改成「超過」，就會丟掉這張有效證書。\par
\par\noindent\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\sffamily\fontsize{10.8}{17.6}\selectfont\color{jade}{\sffamily\bfseries\color{ink} Lean 已核}　參考核心逐表判定，另核驗半圈鏈的無解方向。\par\vspace{3pt}{\sffamily\bfseries\color{ink} 有限測試（TEST）}　可執行分流的逐筆輸出與原輸入一起核對，適用範圍見第 7 節。\par\vspace{3pt}{\sffamily\bfseries\color{ink} 尚未建立（OPEN）}　合法域永無 NO、整套路由與 Lean 的等價、固定人數的位成本界。}}\par

\clearpage

\pdfdest name{pg2} xyz
\def\topic{作者的話　／　Tuzi}
\fontsize{12.65}{23.80}\selectfont\setlength{\parskip}{10.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{12.0}{15.8}\selectfont\color{jade}作者的話\par}
\vspace*{6pt}{\sffamily\bfseries\fontsize{22.0}{29.0}\selectfont\color{ink}你問我有沒有，我問哪一刻\par}
{\sffamily\fontsize{10.5}{14}\selectfont\color{jade}Tuzi｜PT-019 · Magic Cube｜聲明\par}\vspace{4pt}
行星不會等人類算完，才開始運行。\par
假如一位天文學家告訴我，千年後的某一天，從地球望去，幾顆行星會在夜空中排成近乎一線，我會問他：「那一天還沒到，你怎麼知道？」\par
「我算出來的。」\par
那麼，當你告訴我，無論其他跑者的速度如何，我總有一刻會孤獨，我也想問：「大家都還沒起跑，你能不能現在就告訴我，究竟是哪一刻？」\par
這就是我設計魔術方塊（Magic Cube）的起點。誰規定一道題只能有一條公式？讓每一組速度按照自己的特徵分流。哪一條公式先交出經得起逐人驗算的時刻，就用哪一條。所有公式都失手，我先查自己的方法有沒有漏算。我接受一個經得起證明的「沒有」，也絕不把「我沒算到」當成「永遠不會發生」。\par
現在，請把問題倒過來問。\par
{\sffamily\bfseries\color{ink} 如果你任選總人數 N 和 N$-$1 個合法的相對速度，我都能在起跑前交給你一個確切時刻，讓你逐一驗出那一刻所有同伴同時離我至少 1/N 圈，而且 Lean 已經證明這套方法對每一筆合法輸入都會完成，並且一定交得出這樣的時刻，那麼，關於「這一刻必然存在」，我還欠你哪一步證明？}\par
\par\noindent\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\sffamily\fontsize{10.8}{17.6}\selectfont\color{jade}{\sffamily\bfseries\color{ink} 證明狀態　｜　TF-N 與「永不出 NO」仍為 OPEN}\par\vspace{3pt}Lean 已核驗有理參考核心的終止與逐表判定。有解時必能交出時刻。「對每筆合法輸入一定交得出時刻」仍待證明。Python 分流與 Lean 核心的全域等價也仍待證明。}}\par

\clearpage

\pdfdest name{pg3} xyz
\def\topic{取時與驗收　／　Decision}
\fontsize{11.30}{18.80}\selectfont\setlength{\parskip}{7.40pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}1　先把「哪一刻」寫成可以核對的問題\par}
考慮周長為 1 的圓。跑者從同一點同時出發，速度恆定。選定一位參考跑者，從其他人的速度減去他的速度。下文固定這一位。更換參考跑者時重新計算，時間可以不同。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}1.1　輸入、取等與正證書\par}
令 $N\ge2$，$\Omega_N=(\mathbb Z\setminus\lbrace 0\rbrace )^{N-1}$。以 $\Vert x\Vert =\min_{j\in\mathbb Z}|x-j|$ 表示圓距。對 $V\in\Omega_N$，一個安全時刻須滿足\par
\begin{equation*}
0<t<1,\qquad \min_{1\le i<N}\Vert v_it\Vert \ge 1/N .
\end{equation*}
速度可負，絕對值可重複，驗收時保留原順序和原人數。對整數 $0<a<D$，取最小非負餘數 $r_i=av_i\bmod D\in\lbrace 0,\ldots,D-1\rbrace $，定義\par
\begin{equation*}
z_i=\min(r_i,D-r_i),\qquad \Delta_i=N z_i-D .
\end{equation*}
正證書（YES）交出 $a,D$ 和各行的 $v_i,r_i,z_i,\Delta_i$。核對者從原輸入重算，要求每個 $\Delta_i\ge0$。這條判準下文簡稱 D3。傳輸格式使用既約分數，判準本身不需互素。所有行必須使用同一對 $a,D$。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}1.2　從實數到有限個端點\par}
令 $w=|v_i|$。在一個週期內，這一行的安全集是 $w$ 個閉段的聯集，每段為\par
\begin{equation*}
\left[\frac{Nk+1}{Nw},\frac{N(k+1)-1}{Nw}\right],\qquad 0\le k<w .
\end{equation*}
若實數 $t$ 通過每行，逐行取包含它的閉段。這些閉段的左端最大值不大於右端最小值，所以左端最大值本身就是共同安全的有理時刻。左右端相等也成立。反方向由 D3 立即得到。實數到閉段這一步在本文作紙面推導，Lean 的相應輸入為 \mbox{\ttfamily\color{jade} Fits}，見附錄 B。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}1.3　正規化與原表\par}
取 $g=\gcd_i|v_i|$，令 $U$ 為 $|v_i|/g$ 去重後的遞增表。$U$ 的解 $s$ 以 $s/g$ 送回原表。反方向取 $s=gt\bmod1$，它在原表安全時不會是 0。兩邊都使用原來的 $1/N$。這是時間的變數替換，原表上的逐行驗算仍然必要。\par
例如 $N=5$ 的 $(2,4,6,8)$ 除以 2 後成為 $(1,2,3,4)$。取 $s=1/5$，送回 $t=1/10$ 得差額 $(0,10,10,0)$。直接在原表取 $1/5$ 也有效，兩條規則因讀取尺度不同而交出不同時刻。\par

\clearpage

\pdfdest name{pg4} xyz
\def\topic{取時與驗收　／　Decision}
\fontsize{10.85}{17.60}\selectfont\setlength{\parskip}{6.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}2　什麼才算一張「沒有」的證書\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}2.1　嚴格退出鏈（Exit chain）\par}
在 $U$ 上，速度 $w$ 的第 $k$ 個不安全區間是\par
\begin{equation*}
I(w,k)=\left(\frac{Nk-1}{Nw},\frac{Nk+1}{Nw}\right).
\end{equation*}
終端 R5 令 $x_0=0$。只要 $x_j\le1/2$，就找所有嚴格包含 $x_j$ 的區間。若找不到，交回 $x_j/g$。否則取其中右端最遠者，將它的 $(w_j,k_j)$ 記入鏈，並令 $x_{j+1}=(Nk_j+1)/(Nw_j)$。若 $x_{j+1}>1/2$，輸出負證書（NO）。\par
核對者只需確認每個速度屬於 $U$，圈號為整數，且從 $x_0=0$ 起每步滿足\par
\begin{equation*}
N|w_j x_j-k_j|<1,\qquad x_{j+1}=\frac{Nk_j+1}{Nw_j},\qquad x_{\rm last}>1/2 .
\end{equation*}
核對器不要求取最遠端。數學上只需上式，傳輸格式另規定首次越過半圈時結束。每步覆蓋 $[x_j,x_{j+1})$，下一棒必須包含前一棒的右端。最後須嚴格越過半圈，才可由 $x\mapsto1-x$ 的對稱性補齊另一半。只走到 $1/2$ 就停可能漏掉唯一安全點。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}2.2　相鄰兩棒的整數判準 P7\par}
第一棒必有 $k=0$。設相鄰兩棒為 $(w,k),(w',k')$，令 $m=k'w-kw'$。將舊右端代入新開區間得\par
\begin{equation*}
|w'-Nm|<w\quad\Longleftrightarrow\quad w'-w<Nm<w+w' .
\end{equation*}
終棒滿足 $2(Nk+1)>Nw$。這三項可單用整數核對。若兩段只在邊界相接，上式至少有一側取等，故不能算作嚴格接手。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}2.3　終止與完備\par}
每跳嚴格向右。起點在半圈以內的每次跳躍均使用 $0\le k<w$ 的端點，故最多跳 $\sum_{w\in U}w$ 次，另可有一次無人覆蓋的檢查。若全程無安全點，必跨過半圈。反之，嚴格覆蓋鏈使任何安全點都不可能存在。這就給出「無解」與「R5 產出半圈鏈」的逐表等價。\par
{\sffamily\bfseries\color{ink} 形式化範圍。} 上述等價是紙面推導。{\ttfamily\color{jade} V02.Half.half\_NO} 已核驗半圈鏈排除有理解的方向。無解時程式必產出該鏈的方向尚未形式化。{\ttfamily\color{jade} Relay60.full\_iff\_no\_safe} 所證的雙向等價採用另一種全圈鏈（附錄 B）。對全部合法表排除負證書仍是一般存在性問題。\par
{\sffamily\bfseries\color{ink} 一個取等檢查。} 當 $N=2$，$U=(1)$，第一跳正好抵達 $1/2$。下一步找不到嚴格包含它的區間，故應交出 $1/2$。若改用「到達或越過半圈」作為 NO 的條件，最小的合法輸入便會被誤判。\par

\clearpage

\pdfdest name{pg5} xyz
\def\topic{取時與驗收　／　Decision}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}3　魔術方塊如何選出時刻\par}
令每格依序提交零個或多個候選。\mbox{\ttfamily\color{jade} FirstValid} 使用原輸入的 D3，遇到第一個合格候選便停止。保留終端公式的設計\par
\begin{equation*}
\mathrm{TF}_N(V)=\operatorname{FirstValid}_N(F_1(V),\ldots,F_K(V)).
\end{equation*}
以下記目前可返回 YES 或 NO 的實作為 $\mathrm{MC}_{1.1}$。公式若要成為保證輸出時刻的全函數，還需第 8 節的未解命題。首中是規則次序上的第一個，未要求時刻最早。\par
{\sffamily\bfseries\color{ink} 表 2　預設順序與單格實例。} 前四格在 $U$ 上算 $z$，折回半圈後除以 $g$。$w,M,M_2$ 為原表絕對速度的最小、最大、次大值。附錄 A 給出完整實例。\par
\par\begingroup\sffamily\fontsize{9.05}{13.00}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.0670\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.3260\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1350\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.3130\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1590\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{13.58pt}\color{white}\bfseries 格\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\color{white}\bfseries 觸發條件與候選\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\color{white}\bfseries 範圍\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\color{white}\bfseries Lean 名稱或驗收層\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\color{white}\bfseries D3 例\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} R1\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$2\le q\le N$ 無倍數行，$z=1/q$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}該域必交\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}下文論證及單例 \mbox{\ttfamily\color{jade} Replay.cert287}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$1/10$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{13.58pt}\bfseries\color{jade} R2\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$b_0=\min U>N$，$2Nb_0\in U$，$z=(2N+1)/(4Nb_0)$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}候選\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} Replay.cert651}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$1/329280$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} R3\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$N\ge3$，$q\notin U$，取 $c=a/q$，試 $c+(N-q)/(Nqs)$ 等\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}候選\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} Replay.cert638}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$33/160$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{13.58pt}\bfseries\color{jade} R4\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$p=2,3$，$2p\le N$，非空交段左端 $\ell$，取 $(\ell+j)/p$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}選定格\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} Replay.cert664}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$19/48$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} C1\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$b$ 為最小 $q$ 倍數行，折回 $a/q-1/(Nb)$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}窄表必交\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}{\ttfamily\color{jade} MC11.\allowbreak{}narrowAtFirstContact}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$19/40$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{13.58pt}\bfseries\color{jade} C2\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}模 $2N$ 旗標二選一，$1/N$ 或 $1/(2N)$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}兩點精確\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}{\ttfamily\color{jade} TwoClocks.\allowbreak{}bothMiss}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$1/10$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} C3\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$D=2\max_i 2^{\nu_2(v_i)}$，試奇數 $a$ 的 $a/D$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}全奇必交\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}{\ttfamily\color{jade} Parity.hit\_OEO\_B}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$3/8$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{13.58pt}\bfseries\color{jade} C4\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}配對與子證書通過，$s/2,(s+1)/2$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}條件式\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} Dyad.transfer}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$9/32$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} C5\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$M\le(N-1)w$，取 $1/(Nw)$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}該域必交\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} MC11.narrow}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$1/16$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{13.58pt}\bfseries\color{jade} C6\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$N\ge3$，$M\ge(N-1)M_2$，保留 $s$ 或移至 $(Nk\pm1)/(NM)$\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}須有子解\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}\mbox{\ttfamily\color{jade} MC11.freeTop} 保距\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$7/116$\rule[-6.82pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{13.58pt}\bfseries\color{jade} R5\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}前段無輸出，按第 2 節跳至最遠右端\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}半圈判定\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}{\ttfamily\color{jade} V02.Half.half\_NO}\rule[-6.82pt]{0pt}{0pt} & \rule{0pt}{13.58pt}$9/128$\rule[-6.82pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

{\sffamily\bfseries\color{ink} 範圍圖例。}「必交」指觸發域內有數學保證，「候選」「選定格」仍須 D3。「兩點精確」只判兩點，「條件式」「須有子解」都保留前提。\mbox{\ttfamily\color{jade} Replay} 與 C3 的名稱僅核該例。R5 所列僅證半圈鏈可排除有理解。路由的首中歸屬一律是有限測試（TEST）。\par
{\sffamily\bfseries\color{ink} R1。} 若 $q$ 不整除任何正規化行，每行在分母 $q$ 的折疊餘數至少為 1，故 $N\cdot1\ge q$。R3 見 \mbox{\ttfamily\color{jade} cube/route.py} 的 \mbox{\ttfamily\color{jade} private(n,U)} 及附錄 A 第 04 項。C1 取 $a=q=1$ 包含 C5。G1 只在替代順序中使用。用盡某格額度只會下傳，執行中斷不產生 NO。\par
{\sffamily\bfseries\color{ink} 首頁的時刻從哪裡來？} 對 $(1,11,12)$，R4 選 $p=2$。速度 12 除以 2 得 6，選 $r=4$。在 $1/4$ 附近，6 的安全段左端為 $5/24$。取 $j=1$ 時先得 $(5/24+1)/2=29/48$，再由鏡射得到 $19/48$。\par

\clearpage

\pdfdest name{pg6} xyz
\def\topic{最小反例　／　Necessary conditions}
\fontsize{10.75}{17.25}\selectfont\setlength{\parskip}{5.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}4　剩餘問題的精確形式\par}
假設有某張合法表沒有安全時刻。先把 $N$ 取到最小，再於該人數取絕對速度和 $S$ 最小者，寫成遞增正表 $W$。以 IH 表示較少人數均有解。若某行重複，刪掉一份，用 IH 得到更強的門檻，放回重複行仍通過。若公因數大於 1，第 1 節可嚴降 $S$。故可用互異、本原的 $W$。以下 $w$ 最小，$M,M_2,M_3$ 依次最大。\par
{\sffamily\bfseries\color{ink} 表 3　失手後可推到哪一步。} 第三欄給出推理的起點。其中 P7 自身等價於全程無解。P10 單列為待核主張，本文所有推論均不使用它。\par
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.0830\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.4720\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.4450\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries 編號\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 留下的條件或待核式\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 推理依據\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P1\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每個 $2\le q\le N$ 都整除某行\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}R1 全失手或無解\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} P2\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$M>(N-1)w$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}C5 的逆否\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P3\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$N\ge3$ 時 $M<(N-1)M_2$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}IH 與最快行接回\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} P4\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$\gcd W=1$，正且互異\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}兩層最小性\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P5\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$N\ge8$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}已知結果 [1–8]，本包未複核\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} P6\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$M\le [N(N-1)/2]^{N-2}$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}IH、P4 與 {\ttfamily\color{jade} V02.primitive\_cap}\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P7\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}存在第 2 節的嚴格整數鏈\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}端點全程有人接手\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} P8\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}任刪一行後餘表公因數仍為 1\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}IH、P4、$N\ge4$，見 §4.2\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P9\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}缺項數與速度超額符合式 (A)\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\mbox{\ttfamily\color{jade} AB45.B1}，$N\ge2$、$N-1$ 行皆正、互異（\mbox{\ttfamily\color{jade} Nodup}）及無解（\mbox{\ttfamily\color{jade} PC}）\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} P10\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$S<N!(N-1)!/2^{N-1}$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Chain A，待核幾何數論前提\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} P11\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每個強子解的最近邊界都不受保護\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}最小反例假設，見 §4.2\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}4.1　兩個不同的界\par}
P3 取 $N\ge3$。刪 $M$，取子解 $y$。若 $\Vert My\Vert <1/N$，移到最近的邊界，位移最多 $1/(NM)$。若 $M\ge(N-1)M_2$，其餘各行的損失最多 $M_2/(NM)\le 1/(N-1)-1/N$。若原已安全便直接接回，移到等號也安全，兩者均矛盾。P6 只將固定人數的假想最小反例在約分後限制於有限高度。由 P4，本原表約分後不變。尚缺對所有人數有效的論證。\par
令 $H=\lbrace 1,\ldots,N\rbrace \setminus W$，$L=\lbrace v\in W:v>N\rbrace $，$E=S-N(N-1)/2$。P9 為\par
\begin{equation*}
|H|=|L|+1,\quad E>N,\quad 2E>N|H|,\quad \sum_{v\in L} v+N\le3E .\tag{A}
\end{equation*}
第一式只用正性、行數與互異性。由 $\sum_{v\in L}v+N=E+\sum_{h\in H}h$ 及 $\sum_{h\in H}h\le N|H|<2E$，可由第三式推出末式。\par

\clearpage

\pdfdest name{pg7} xyz
\def\topic{最小反例　／　Necessary conditions}
\fontsize{11.00}{18.20}\selectfont\setlength{\parskip}{6.50pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace{4pt}{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{jade}4.2　同一張表上的刪行限制\par}
{\sffamily\bfseries\color{ink} 鏈用盡所有速度（紙面）。} 若 P7 的任何完整鏈漏了 $b$，刪去 $b$ 後該鏈仍覆蓋全程。IH 供給的 $1/(N-1)$ 子解卻也通過 $1/N$，矛盾。這個論證允許同一速度在不同圈號重複出現。\par
{\sffamily\bfseries\color{ink} P8 的平移（紙面）。} 由 P5 有 $N\ge8$，本步只需 $N\ge4$。刪 $b$ 後設餘表公因數為 $d>1$。取強子解 $y$，則 $y+j/d$ 保持餘表的所有相位。由 P4，$\gcd(b,d)=1$，被刪行在 $0\le j<d$ 恰遍歷一個等距格。必有一格離半圈不超過 $1/(2d)$，故折距至少 $1/4\ge1/N$，矛盾。\par
{\sffamily\bfseries\color{ink} P11 的反證。} 假設 $W$ 是第 4 節所取的最小反例，故全表無解。任取一行 $b$、一個刪後達到 $1/(N-1)$ 的子解 $y$，以及任一使 $(\Vert cy\Vert -1/N)/c$ 最小的保留行 $c$，令\par
\begin{equation*}
g=\gcd(b,c),\quad B=b/g,\quad C=c/g,\quad
\delta_N(B)=\min_{z\in\mathbb Z}|B-Nz| .
\end{equation*}
反設 $\delta_N(B)\ge C$。把 $y$ 移至使 $ct=j\pm1/N$ 的最近邊界。位移正是上述最小值，所以任一保留行 $v$ 的損失至多為 $\Vert vy\Vert -1/N$。對每個整數 $k$，有\par
\begin{equation*}
NC\,|bt-k|=|B(Nj\pm1)-NCk|\ge\delta_N(B)\ge C .
\end{equation*}
因此 $b$ 也安全。將 $t$ 按週期折回便得到母表時刻，與無解假設矛盾。故在上述量詞下必有 $\delta_N(B)<C$。若 $B\ge C$，還有 $B+C>N$，否則 $C\le B\le N-C$ 將迫使 $\delta_N(B)\ge C$。邊界算術見 {\ttfamily\color{jade} A00K49S.guard\_boundary}，最近邊界的選取屬紙面推導。\par
例如 $N=8,B=5,C=1$ 時 $\delta_8(5)=3$。這組數會觸發接回，不能單憑三個整數斷定最小反例的前提成立。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}4.3　兩個容易過度推論的格\par}
{\sffamily\bfseries\color{ink} 雙時鐘 C2。} 令 $Z,H_0,E_0$ 依次表示模 $2N$ 有行餘 $0,N,\pm1$。$1/N$ 失手等價於 $Z\lor H_0$，$1/(2N)$ 失手等價於 $Z\lor E_0$。故兩點都失手恰為\par
\begin{equation*}
(Z\lor H_0)\land(Z\lor E_0)=Z\lor(H_0\land E_0).
\end{equation*}
P1 已給第一個括號，故在 P1 下，兩點失手的必要條件可簡寫為 $Z\lor E_0$。例如 $N=4$ 的 $(1,2,3)$ 有 $E_0$，但 $1/4$ 安全。\par
{\sffamily\bfseries\color{ink} R2 至 R4。} 每一格只排除實際檢查過的候選。未觸發的格、限額中止的子程序均不產生「相應整個區間無解」的結論。\par

\clearpage

\pdfdest name{pg8} xyz
\def\topic{最小反例　／　Necessary conditions}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace{4pt}{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{jade}4.4　接觸點、奇偶性與共同子題\par}
{\sffamily\bfseries\color{ink} C1 的額外計數（紙面）。} 假設對某個 $2\le q\le N$，$M$ 為唯一的 $q$ 倍數行。對每個單位分子 $a$ 試 $a/q-1/(NM)$。最快行恰取等。對其餘行 $v$，$av\bmod q$ 非零。向左減去的相位小於 $1/N$，故只有餘數 1 可能失敗，且必須 $qv>(N-q)M$。每個這樣的 $v$ 只對應一個 $a$，所以至少要有 $\varphi(q)$ 個與 $q$ 互素的保留行。\par
再取 $D_0\subseteq\lbrace 2,\dots,N\rbrace $，要求每個 $d\in D_0$ 都不整除 $M$ 且與 $q$ 不互素，兩兩最小公倍數至少為 $M$。由 P1，每個 $d$ 各佔一個不同的非互素保留行。因此\par
\begin{equation*}
\varphi(q)+|D_0|\le N-2.
\end{equation*}
這裡只在唯一倍數為最大行、且滿足上述最小公倍數條件時使用此式。\par
{\sffamily\bfseries\color{ink} C3 的完整分母層（紙面）。} 由 P5 取 $N\ge4$。P4 要求至少一行為奇。若全奇則半圈安全。若僅一行奇，刪去它後的子解及其半圈平移保留所有偶行，奇行的兩個折距和為 $1/2$，至少一次達 $1/4$。故至少兩奇、一偶。\par
令 $D=2\max_{v\in W}2^{\nu_2(v)}$，逐行計算。在奇數分子上，每行等效於模 $d=D/\gcd(D,v)$ 的奇數置換。當 $d\le N$ 時無人失敗。當 $d>N$ 時，小於 $d/N$ 的正奇數有 $j$ 個，失敗比例 $4j/d<4/N$。這裡用到 $j<d/N$，每行均按其失敗比例加入聯集上界，重疊只會高估。若全層失手，則 $d>N$ 的活躍行數必大於 $\lfloor N/4\rfloor$。\par
{\sffamily\bfseries\color{ink} C4 的共同子題。} 取含所有偶行一半的非空正整數表 $C$，令 $n_C=|C|+1<N$。對相異奇行 $u\ne v$，設 $K=2(u+v)-N\gcd(u,v)$。三種保護條件為\par
\begin{equation*}
\begin{aligned}
{\rm I}&\quad K\le0,\\
{\rm II}&\quad u+v\in C,\quad n_C K\le N\min(u,v),\\
{\rm III}&\quad u,v,u+v,|u-v|\in C.
\end{aligned}
\end{equation*}
若 $u=v$，因 $N\ge4$，條件 I 自動成立。故只需檢查相異對。若每對至少符合一種，IH 與 \mbox{\ttfamily\color{jade} Dyad.transfer} 使任一子解 $s$ 在 $s/2,(s+1)/2$ 中至少一個可用。故對每張這樣的 $C$，必有一對三項全逃。實作 C3 至多試 512 個奇分子。C4 只試選定子表，限 64 奇行、深度 8，後備子分母至 32。C6 同樣限遞迴深度 8，子表終端至多檢查 4,096 次。上述全稱逆否依賴數學條件，不能僅由這些有限次試算推出。\par

\clearpage

\pdfdest name{pg9} xyz
\def\topic{兩端限制　／　Endpoint constraints}
\fontsize{10.85}{17.60}\selectfont\setlength{\parskip}{6.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}5　同一圈的兩端，誰來接手？\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}5.1　兩端限制\par}
設 $N\ge4$，各行先取正速度 $|v_i|$，按大小排列。刪去一個最大值 $M$，餘表記為 $U_M$。設其 $N-2$ 行在同一時刻 $y$ 的折距皆至少為 $1/(N-1)$。若全表無解，必有\par
\begin{equation*}
\boxed{\bigl(\exists\,u,v\in U_M,\ u\ne v,\ u+v>2N-4\bigr)\quad\text{或}\quad
 M<\left\lfloor (N-1)^2/2\right\rfloor .}
\end{equation*}
第一項要求兩個互異值之和。對最小反例，IH 供給 $y$。對一般輸入，可直接給出子證書。\par
{\sffamily\bfseries\color{ink} 推導。} 若最快行在 $y$ 已安全，全表便有解。故 $y$ 落在最快行確定的一圈 $I(M,k)$ 內。在實直線上按週期延拓，記左右端為 $T_\pm=(Nk\pm1)/(NM)$。最快行在兩端折距均為 $1/N$。若全表無解，右端必由某行 $u$ 的圈 $a$ 嚴格覆蓋，左端必由某行 $v$ 的圈 $b$ 嚴格覆蓋。兩個覆蓋區間都不含 $y$，故\par
\begin{equation*}
a-uy\ge1/(N-1),\qquad vy-b\ge1/(N-1).
\end{equation*}
乘以 $v,u$ 後相加，消去同一個 $y$。置 $J=va-ub$，則\par
\begin{equation*}
u+v\le(N-1)J .\tag{1}
\end{equation*}
兩端都必須嚴格在新區間內，故下列兩個整數嚴格為正\par
\begin{equation*}
R=M+(Nk+1)u-NMa,\qquad L'=M+NMb-(Nk-1)v.
\end{equation*}
同一個 $k$ 使交叉項消去，得到\par
\begin{equation*}
2uv=M(NJ-u-v)+vR+uL' .\tag{2}
\end{equation*}
於是 $M(NJ-u-v)<2uv$ 且 $NJ-u-v\ge J>0$。若 $u=v$，則 $J=u(a-b)\ge u$，左側至少 $M(N-2)u\ge2u^2$，矛盾。因此左右接手者速度不同，且 $M(u+v)<2(N-1)uv$。\par
若餘表中沒有兩個互異值之和超過 $2N-4$，則 $s=u+v\le2N-4$。當 $J=1$，式 (1) 給 $s\le N-1$，故 $M\le M(N-s)<2uv\le\lfloor(N-1)^2/2\rfloor$。當 $J\ge2$，有 $NJ-s\ge4$，故 $4M<2uv\le2(N-2)^2$，亦足。這就得到所述二擇一。附錄 B 列出有理時間版本的 Lean 聲明。\par

\clearpage

\pdfdest name{pg10} xyz
\def\topic{兩端限制　／　Endpoint constraints}
\fontsize{10.75}{17.25}\selectfont\setlength{\parskip}{5.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace{4pt}{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{jade}5.2　留下整數餘數，排除最後一對\par}
式 (2) 的 $R,L'$ 只能取特定的正整數。令 $g=\gcd(u,v)$，$h=\gcd(M,u)$，$f=\gcd(M,v)$。定義\par
\begin{equation*}
J_0=g\left\lceil\frac{u+v}{(N-1)g}\right\rceil,\quad
s_z=1+((M+z-1)\bmod (N\gcd(M,z))).
\end{equation*}
因 $g\mid J$，由式 (1) 可寫 $J=J_0+gi$。又 $R=M+u+N(ku-Ma)$，故 $R=s_u+Nhc$。同理 $L'=s_v+Nfd$。三個參數均為非負整數。若普通餘數為零，這裡取一整個模數，因為碰到邊界算安全。代入得\par
\begin{equation*}
\begin{aligned}
C&=2uv-M(NJ_0-u-v)-vs_u-us_v\\
 &=(NMg)i+(Nvh)c+(Nuf)d,\qquad i,c,d\in\mathbb Z_{\ge0}.
\end{aligned}\tag{3}
\end{equation*}
負值直接排除。介於 0 與三個係數最小值之間的正值亦排除。$C=0$ 要保留。互換 $u,v$ 只會交換後兩項的係數，故下表枚舉刪去 $M$ 後的無序異值對。\par
\begin{equation*}
\begin{aligned}
X&=(1,2,3,4,5,7,24),\\
V_8&=(2,6,7,9,12,16,20),\\
V_9&=(2,12,15,16,17,18,19,28).
\end{aligned}
\end{equation*}
{\sffamily\bfseries\color{ink} 表 4　每一道必要條件之後仍留下的速度對}\par
\par\begingroup\sffamily\fontsize{9.70}{14.00}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1420\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1510\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1800\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1760\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1710\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1800\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.24pt}\color{white}\bfseries 表\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 原對數\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 調和界\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries $J_0$ 界\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries $C\ge0$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 式 (3)\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} $X$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}15\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}5\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}0\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}0\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}0\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.24pt}\bfseries\color{jade} $V_8$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}15\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}15\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}7\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}1\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}0\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} $V_9$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}21\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}20\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}12\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}10\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}4\rule[-6.96pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

調和界為 $M(u+v)<2(N-1)uv$。下一欄為 $M(NJ_0-u-v)<2uv$。在 $V_8$ 上最後剩 $(9,16)$，$J_0=4$，$s_9=5$，$s_{16}=4$。式 (3) 要求\par
\begin{equation*}
32=160i+128c+288d.
\end{equation*}
右側的最小正值為 128，故不可能。$V_9$ 留下 $(12,16),(12,19),(16,19),(17,18)$。此時未能排除這些配對，也無從斷言存在完整的鏈。\par
{\sffamily\bfseries\color{ink} 逐對核對（TEST）。} {\ttfamily\color{jade} results/table4-pairs.csv} 列出 51 對的兩個餘量、公因數、式 (3) 係數、首個排除原因或可行的 $(i,c,d)$。\par

\clearpage

\pdfdest name{pg11} xyz
\def\topic{兩端限制　／　Endpoint constraints}
\fontsize{10.75}{17.25}\selectfont\setlength{\parskip}{5.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace{4pt}{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{jade}5.3　由原表讀出一次無人接手的時刻\par}
給定 $q\ge2$，以 $A_q=\lbrace a\in\mathbb Z\mid 1\le a<q,\ \gcd(a,q)=1\rbrace $ 為標號集。在錨點 $x=a/q$，取 $j$ 為 $vx$ 的最近整數，置 $r=av-qj$。速度 $v$ 在場恰為 $N|r|<q$。在場時設 $D=q-Nr$，它退出的時刻為\par
\begin{equation*}
T=x+\frac{D}{Nqv}.
\end{equation*}
若有在場者，選其中最晚退出的一個。若另一區間 $I(u,\ell)$ 嚴格包含 $T$，它的左端不能早於 $x$，否則它早已在場且退得更晚。寫 $h=q\ell-au$，這兩個要求化為\par
\begin{equation*}
Nh\ge q,\qquad |Du-Nvh|<qv .\tag{4}
\end{equation*}
前式取等時，接手者恰好未在錨點內。後式取等時，接手者無法封住 $T$。兩處不等號有意不同。\par
計算每個 $E_v$ 時，$T$ 一律用該行自己的退出端。對在場的 $v$，把有某個 $u,\ell$ 通過式 (4) 的標號記入 $E_v$，令 $e_v=|E_v|$。全程無解要求 $\bigcup_v E_v=A_q$，所以 $\sum e_v\ge\varphi(q)$。若缺標號，錨點無人在場就直接交 $x$，否則交最晚的退出點，折回週期內再按 D3 驗算。\par
特別地，若 $N<q\le2N$ 且無行為 $q$ 的倍數，在場必有 $av\equiv\pm1\bmod q$，所以 $e_v\le2$。以 $z,b$ 分別計 $e_v=0,2$ 的行。此時恰有 $N-1$ 行，得\par
\begin{equation*}
\sum e_v=N-1+b-z,\qquad b-z\ge\varphi(q)-N+1 .\tag{5}
\end{equation*}
{\sffamily\bfseries\color{ink} 表 5　總數與聯集的差別}\par
\par\begingroup\sffamily\fontsize{9.70}{14.00}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1700\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.0860\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2800\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1500\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1400\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1740\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.24pt}\color{white}\bfseries 表\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries $q$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 依行列出 $e_v$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 總數／需求\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries 缺標號\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}\color{white}\bfseries D3 時刻\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} $X$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}13\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}2,2,2,2,2,1,0\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}11／12\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}2\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}$9/56$\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.24pt}\bfseries\color{jade} $V_8$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}9\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}1,0,1,2,0,0,0\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}4／6\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}2,7\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}$17/72$\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.24pt}\bfseries\color{jade} $V_9$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}11\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}2,1,1,1,1,1,1,1\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}9／10\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}1,7\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}$5/54$\rule[-6.96pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.24pt}\bfseries\color{jade} $(1,11,12)$\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}5\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}2,1,1\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}4／4\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}3\rule[-6.96pt]{0pt}{0pt} & \rule{0pt}{14.24pt}$19/48$\rule[-6.96pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

末行總數足夠，標號 3 仍缺。$V_8$ 含 9 的倍數，故 $q=9$ 只用聯集檢查，不套式 (5)。「缺標號」欄列出全部缺項，D3 時刻只取第一個缺標號。{\ttfamily\color{jade} results/table5-labels.csv} 逐行列出標號與接手者，含第 6 節控制例。所有缺口與 D3 詳見 {\ttfamily\color{jade} results/tables45.json}（TEST）。\par

\clearpage

\pdfdest name{pg12} xyz
\def\topic{方法邊界　／　Controls}
\fontsize{10.85}{17.60}\selectfont\setlength{\parskip}{6.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}6　反例牆與控制實驗\par}
§6.1–6.3 僅演示量詞差異，所列輸入均有解，並非猜想的候選反例。八、九及十二人已有相關結果 [15–18]。下例可直接用 D3 驗算。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}6.1　小分母用完之後\par}
$X$ 在分母 2 到 16 的所有分數上失手。在 $2/13$ 只有速度 7 在場，其右端是 $9/56$。此處七行差額依次為 $(16,88,160,104,32,0,8)$。由小分母出發仍可到達較大分母的出口。$V_8$ 在 $4/11$、R3 的 $33/160$ 和單跑 R5 的 $9/128$ 也都通過。不同讀法可以返回不同時刻。$X$ 與 $V_8$ 均符合 P1 至 P6 及 P8，因而這七項的合取本身並不矛盾。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}6.2　一對真的接手者仍不足\par}
在 $V_9$ 上取 $y=31/96$。除 28 外各行折距至少 $1/8$。最快行第 9 圈的左端 $20/63$ 由 16 接，右端 $41/126$ 由 12 接。式 (2) 確有 $J=4,R=4,L'=8$。但換成 $3/20$，八行同時安全。\par
再令 $B=\operatorname{lcm}(1,\ldots,18)=12252240$，\par
\begin{equation*}
W=(1,2B,12B,16B,17B,18B,19B,28B).
\end{equation*}
對 $2\le q\le18$ 和 $1\le a<q$，大行在錨點全落在整數上。$2B$ 退至 $x+1/(18B)$ 時，$18B$ 又落在整數上。若速度 1 在場且最晚退出，其右端為 $1/9$ 或 $1+1/9$，大行也在場。這包括重複分數共 153 個標號。另有 $y=1/2+31/(96B)$ 同時複製上例兩端接手。然而 $t=1/2+1/(5B)$ 通過，因每個大行的係數都不被 5 整除。刪 1 後公因數至少為 $B$，所以此表另被 P8 排除。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}6.3　每對都有子表，未必有一張共同子表\par}
十二人例 third$^{\prime\prime}$ 的十一行見復跑包 {\ttfamily\color{jade} local/Check55.lean} 第 24 行起。令 $B=8\operatorname{lcm}(1,\ldots,36)=1155228423148800$。它符合 P1 至 P6 及 P8，九條奇行共 36 個異值對。\par
這裡「嚴降子表」指正整數列 $C$，含兩條偶行各自的一半，人數 $n_C=\operatorname{length}(C)+1<12$。其餘值可任選、可重複。將兩個半值列成 $E$，每對異值奇行 $u,v$ 各自可用 $E$ 接上 $(u,v,u+v,|u-v|)$ 得七人子題。然而沒有一張嚴降子表能讓每對都通過 §4.4 的三種保護之一。這個量詞差別由 {\ttfamily\color{jade} Review55.individually} 與 {\ttfamily\color{jade} Review55.no\_common\_split} 核驗。原表在 $1/(8B)$ 通過，見 {\ttfamily\color{jade} Review55.third\_wins}。\par

\clearpage

\pdfdest name{pg13} xyz
\def\topic{方法邊界　／　Controls}
\fontsize{11.60}{19.20}\selectfont\setlength{\parskip}{7.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
\vspace{4pt}{\sffamily\bfseries\fontsize{17.6}{23.2}\selectfont\color{jade}6.4　多一行時，負證書確實存在\par}
把門檻固定為 $1/4$，故意取四行 $(1,3,4,7)$。這只用於核對負證書。合法四人輸入只能有三行。下列圈號對從左到右給出一條完整鏈\par
\begin{equation*}
(1,0),\quad (4,1),\quad (3,1),\quad (7,3),\quad (4,2).
\end{equation*}
\par\noindent\includegraphics[width=\linewidth]{chain.pdf}\par
{\sffamily\bfseries\color{ink} 圖 1　錨點與右端的嚴格交接。} 淺色區為待覆蓋的半圈。空心端點代表該行取等，實心點代表本段接到的時刻。從 0 起，讀到的右端依序為\par
\begin{equation*}
0\ \longrightarrow\ \frac14\ \longrightarrow\ \frac5{16}\ \longrightarrow\
\frac5{12}\ \longrightarrow\ \frac{13}{28}\ \longrightarrow\
\frac9{16}>\frac12.
\end{equation*}
例如 $5/12$ 嚴格落在 $(11/28,13/28)$ 中，故速度 7 能接。速度 4 在兩個不同圈號各用一次。這條鏈用盡所有行，說明單憑「每一行必須出現」無法推出矛盾。\par
{\sffamily\bfseries\color{ink} 兩個數學步驟如何失效}\par
取 $q=5$，各行 $e_v=1$，標號全覆蓋。式 (5) 的下界應因多一行而由 1 降成 0，恰好允許 $b=z=0$。\par
再刪去 7，仍有三行，無法套用三人兩行的 IH。實際上在門檻 $1/3$ 下，速度 1 和 3 迫使 $y\in[4/9,5/9]$，其上 $\Vert 4y\Vert \le2/9$。故第 5.1 節的共同強子解在此並不存在。\par
這個例子用來檢查證書的兩個方向。控制模式可以核對 NO。以正式輸入域 $\Omega_4$ 提交同一張表則須拒收。二者在資料集和推論中都分開。\par

\clearpage

\pdfdest name{pg14} xyz
\def\topic{可複核性　／　Evidence}
\fontsize{10.85}{17.60}\selectfont\setlength{\parskip}{6.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}7　分流實驗與獨立復跑\par}
來源為魔方 1.1-rc1 隨附的固定回歸集，含原始順序及重複輸入。相同有序整數列只留首次即得 666 組。這個去重沒有消除倍數、重排或換號。676 筆之中，664 筆在 $N\le7$，另有八人 7 筆、九人 1 筆，以及 24、32、48、64 人各 1 筆。樣本偏向小人數，不能用來估計未知輸入的成功率。\par
{\sffamily\bfseries\color{ink} 表 6　預設順序的第一個命中與各格單獨運行的差別}\par
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1200\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1850\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1510\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1550\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1560\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2330\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries 格\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 單跑命中\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 流入\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 首中\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 下傳\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 去重後首中\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} R1\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}478\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}676\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}478\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}198\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}474\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} R2\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}11\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}198\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}11\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}187\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}10\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} R3\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}632\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}187\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}165\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}22\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}164\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} R4\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}483\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}22\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}8\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}14\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}7\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} C1\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}658\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}14\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}14\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}11\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} C2\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}400\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} C3\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}457\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} C4\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}136\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} C5\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}322\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} C6\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}36\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} R5\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}676\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}0\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

每列「流入＝首中＋下傳」。各列的單跑命中有交集，不可相加。原順序只試 R1 至 R4 再交 R5，末段有 14 筆。插入 C1 後，這 14 筆由 C1 先接住，其中 3 筆的時刻改變。例 $(1,8,9,10)$ 在 $N=5$ 由 $11/40$ 改成 $19/40$。兩個時刻均合格。把 C2 提前到 R2 後，會從當時餘下的 187 筆接走 65 筆。表 6 的歸屬因此必須與版本及次序一起讀。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}一條復跑命令\par}
表 6 可對照 {\ttfamily\color{jade} results/first.csv} 和 {\ttfamily\color{jade} results/routes.jsonl}。依頁末 SHA-256 取得 {\ttfamily\color{jade} PT019-Replay-v10.zip}，解壓後在含 \mbox{\ttfamily\color{jade} replay.py} 的根目錄執行。需要 Python 3.12 與 Lean 4.16.0（含 Std），無須連網。Python 重跑四種順序。\mbox{\ttfamily\color{jade} All676.lean} 只核對預設模式的 676 張正證書。獨立驗收見附錄 C。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}python3\ -I\ -B\ replay.py\strut\end{minipage}}\par
{\ttfamily\color{jade} a3f06772abdc02e71bf8cf1e47e9acb098007754dc50f661da3dadb49b7c5c8a}\par

\clearpage

\pdfdest name{pg15} xyz
\def\topic{可複核性　／　Evidence}
\fontsize{10.85}{17.60}\selectfont\setlength{\parskip}{6.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}8　研究方法、界線與未解問題\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}8.1　分工和證據\par}
依計畫紀錄，唯一人類參與者 Tuzi 提出問題、訂定紀律並決定發布。數學推導、反駁與複核由 AI 席位完成，形式化部分由 Lean 核驗。沒有人類數學家參與推導或審閱。本稿未經外部同行評審。\par
Lean 源碼由 AI 席位撰寫。附錄 C.7 列出各席貢獻與自報模型。研究流程圖 B 見補充材料。從題意到定義仍須逐項對照，尤其是總人數、非零相對速度、共同時刻與取等。形式系統只核驗實際寫下的命題。\par
本文區分三種證據。{\sffamily\bfseries\color{ink} Lean 已編譯}只涵蓋列明前提的形式陳述。{\sffamily\bfseries\color{ink} 紙面推導}列出推論，席位審讀與未形式化部分須另核。{\sffamily\bfseries\color{ink} 有限測試（TEST）}只描述所給資料，包含反例及控制。SHA-256 用於核對檔案內容，無法替代數學論證。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}8.2　兩個實作之間\par}
Lean 參考程式把任意有限前段清單與完整端點清單串接。\mbox{\ttfamily\color{jade} decision} 給出一個合格見證，或排除所有 D3 見證。\mbox{\ttfamily\color{jade} complete} 帶有存在前提。\mbox{\ttfamily\color{jade} endpoint} 把相容的閉段條件轉成可接受的端點。逐點窮舉所有端點同樣能做到這些。Python 實作依輸入生成候選並跳過區間，負證書另附嚴格鏈。兩套程式在全部輸入上的對應仍待形式化，有限實例一致也不保證返回同一時刻。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}8.3　終止與位成本（Bit complexity）\par}
參考端點清單恰有 $\sum_i|v_i|$ 項。R5 在正規化後至多跳 $\sum U$ 次。這兩個界都依賴數值大小。速度用二進位編碼時，枚舉清單可隨輸入位長指數增長。R5 的這個上界不能建立固定 $N$ 時總位成本為輸入位長的多項式（D12a），也沒有給出跳躍實作必須耗費指數時間的下界。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}8.4　尚欠的命題\par}
\begin{equation*}
\forall N\ge2,\ \forall V\in\Omega_N,\quad
\exists a,D\in\mathbb Z,\quad 0<a<D,\quad \min_i\Delta_i\ge0 .
\end{equation*}
若此命題成立，\mbox{\ttfamily\color{jade} complete} 立即保證參考程式交出時刻。反方向由每次返回值的可靠性得到。這是條件推論。第 4 至 6 節仍需說明如何利用行數與同一表內的整數限制，使每條候選退出鏈必在某個真實端點中斷。$V_9$ 的例子表明，一對真接手只解釋局部。本文尚未排除合法域的 NO 鏈，沒有完成任意人數的孤獨跑者猜想。判定器可在這一步完成前獨立使用。\par
{\sffamily\bfseries\color{ink} 反例與復跑回報。} 請附版本、原始速度列、輸出證書和首次不符的步驟，提交至\par
{\ttfamily\fontsize{10}{14}\selectfont\color{jade}\PTlink{https://github.com/ChinSookLing/pt019-public/issues}{https://github.com/ChinSookLing/pt019-public/issues}\par}

\clearpage

\pdfdest name{pg16} xyz
\def\topic{可複核性　／　Evidence}
\fontsize{11.05}{18.30}\selectfont\setlength{\parskip}{6.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}9　與既有工作的關係（Related work）\par}
本計畫的文獻整理採選擇性回顧。書目於寫稿階段聯網核對，證明期間全程關網。文末 [1–21] 依預印本編輯紀錄列出。書目核對不包含重跑各文獻的計算。本文的 $N$ 是總人數，指定參考者後有 $N-1$ 個相對速度。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}9.1　已知人數與本稿採用的基線\par}
Wills [1] 的丟番圖逼近問題和 Cusick [3,4] 的視線遮擋表述提供了早期背景。四人見 Betke 與 Wills [2]、Cusick [4]，五人見 Cusick 與 Pomerance [5]，六人見 Bohman、Holzman 與 Kleitman [6] 及 Renault [7]，七人見 Barajas 與 Serra [8]。表 3 的 P5 採用至七人的已知結果，本包未複核這些定理。對有號或重複行先取絕對值再去重。較少行對應的門檻更強，故可回到原人數。\par
八、九人見 Rosenfeld [15,16]，九、十人見 Trakulthongchai [17]，十一至十三人見 Sungkawichai 與 Trakulthongchai [18]。Allikvere [19] 的預印本報告十四、十五人的結果，本計畫未獨立重跑其最終計算。Silver [21] 的 Lean 主定理涵蓋至十八人，其中 $N\ge11$ 的部分以外部證書為假設。本文 P5 只引用至七人的基線。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}9.2　有限檢查、取時與取等\par}
Tao [10] 及 Malikiosis、Santos 與 Schymura [14] 研究有限檢查範圍。P6 同樣限制最小反例的高度，未作最優界主張。Bohman 與 Peng [13] 研究互素映射。Goddyn 與 Wong [9]、Kravitz [11] 討論緊例和極值。這些問題凸顯保留等號的必要。Rifford [12] 討論何時達到孤獨。本文要交出可核的共同分數，規則次序的首中未必最早。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}9.3　形式化的比較範圍\par}
Bonfioli [20] 報告八、九人的形式化。\mbox{\ttfamily\color{jade} LRC89} 是 Silver [21] 對 $N\le10$ 的無條件 Lean 內核證明模組名。較大人數須另查外部證書，不能把兩者合計為無條件的 Lean 內核結果。本文不主張刷新人數紀錄或首次形式化。我們提供正、負兩種證書及其核對流程，並把從同一圈兩端得到的限制與實際能排除的配對逐一對照。\par

\clearpage

\pdfdest name{pg17} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　01–07　判定器與預設前段\par}
\par\noindent\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\sffamily\fontsize{10.8}{17.6}\selectfont\color{jade}{\sffamily\bfseries\color{ink} 不得只憑本圖譜把一列當作可執行規則。} 歷史標籤描述當時的指定域。復核欄的 Lean 僅指所列局部命題，D3 僅為逐例計算（TEST）。「僅索引」不列復驗實例。}}\par
Y 為魔方格，EQ 為同式或嵌入，N 為未收。公式命中指單跑取得所列時刻。僅結果驗收只核 D3。反例證書另核指定方法失手。詳見附錄 C.2。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 01 · Y　MC-R1}\newline{}小分母 1/q（R1）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = 1/(q·g)，q 由 N 降到 2 取第一個不整除任一標準化行 U=|v|/g 的 q\newline{}適用　存在 2$\le$q$\le$N 不整除任何 U 行\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}紙面 R1\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(2,\allowbreak{}4,\allowbreak{}6,\allowbreak{}8) t=1/10 $\Delta$=(0,\allowbreak{}10,\allowbreak{}10,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 02 · Y　MC-G1}\newline{}原速度小分母 1/q（G1，gates 模式）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = 1/q，q 從 2 升到 N 取第一個不整除任何原速度的 q\newline{}適用　同 R1 但在原速度上\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}紙面 G1\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(2,\allowbreak{}4,\allowbreak{}6,\allowbreak{}8) t=1/5 $\Delta$=(5,\allowbreak{}0,\allowbreak{}0,\allowbreak{}5)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 03 · Y　MC-R2}\newline{}大速度候選（R2）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = (2N+1)/(4N·$b_0$)/g，$b_0$=min U\newline{}適用　$b_0$>N 且 2N$b_0$$\in$U\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 單例\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=7 V=(176400,\allowbreak{}2469600,\allowbreak{}5116021,\allowbreak{}10055641,\allowbreak{}14995261,\allowbreak{}19934881) t=1/329280 $\Delta$=(740880,\allowbreak{}823200,\allowbreak{}737933,\allowbreak{}734993,\allowbreak{}732053,\allowbreak{}729113)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 04 · Y　MC-R3}\newline{}缺席速度私有閉段（R3）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}s 為 [N$-$q+1,\allowbreak{}N] 中和 q 互素的最小數。c=a/q，as$\equiv$$-$1 mod q。右端 c+(N$-$q)/(Nqs)，其餘見下。\newline{}適用　q$\notin$U（缺席）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 單例\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=8 V=(2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}9,\allowbreak{}12,\allowbreak{}16,\allowbreak{}20) t=33/160 $\Delta$=(368,\allowbreak{}144,\allowbreak{}408,\allowbreak{}24,\allowbreak{}448,\allowbreak{}224,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 05 · Y　MC-R4}\newline{}分組格點 slots（R4）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}p$\in$\{2,\allowbreak{}3\}。A 取 p 倍數行除 p，r 取 2..N 中不整除 A 任一行的最大值。在含 1/r 的基準格取交段左端 (l+j)/p。\newline{}適用　2p$\le$N 且存在有效基準格\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 單例\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(1,\allowbreak{}11,\allowbreak{}12) t=19/48 $\Delta$=(28,\allowbreak{}20,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 06 · Y　MC-R5}\newline{}終端逐跳最遠退出（R5）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}由 0 逐跳至最遠右端 (Nk+1)/(Nv)。無覆蓋交 x/g，越過半圈交 NO 鏈。\newline{}適用　任何合法輸入\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}decider\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 半圈\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=8 V=(2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}9,\allowbreak{}12,\allowbreak{}16,\allowbreak{}20) t=9/128 $\Delta$=(16,\allowbreak{}304,\allowbreak{}376,\allowbreak{}248,\allowbreak{}32,\allowbreak{}0,\allowbreak{}288)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 07 · Y　MC-C1}\newline{}定位移 contact a/q $-$ 1/(Nb)（C1）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}q=1..N，b=最小的 q 倍數絕對速度，a 互質遞增，t0=a/q$-$1/(Nb)，取 min(t0,\allowbreak{}1$-$t0)\newline{}適用　存在 q$\le$N 的倍數行\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}窄表 total，分流 TEST\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 窄表\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(1,\allowbreak{}8,\allowbreak{}9,\allowbreak{}10) t=19/40 $\Delta$=(55,\allowbreak{}0,\allowbreak{}15,\allowbreak{}10)\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

R3 由 $N$ 遞減至 1 選缺席的 $q$，$q=1$ 時 $a=0$。若 $2q>N$，左候選為 $c$。否則先試 $c+1/(2Nq)$ 為左候選，再試 $c-1/(2Nq)$。再試右端。若左候選處的最遠退出點存在且不越右端，最後試該點。\par

\clearpage

\pdfdest name{pg18} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　08–14　擴充規則及早期接回\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 08 · Y　MC-C2}\newline{}雙時鐘 TwoClocks 1/N 或 1/(2N)（C2）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}無 Z、H 時選 1/N。否則無 Z、E 時選 1/(2N)。旗標見 §4.3。\newline{}適用　讀原有號速度 mod 2N\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 兩點\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(2,\allowbreak{}3,\allowbreak{}5,\allowbreak{}8) t=1/10 $\Delta$=(0,\allowbreak{}5,\allowbreak{}15,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 09 · Y　MC-C3}\newline{}奇偶格點 a/D（C3,\allowbreak{} Parity）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}D=2·max 2-adic 部分，試奇數 a$\le$D/2，t=a/D（上限 512 次）\newline{}適用　混合表，全奇表\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 單例\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(1,\allowbreak{}4,\allowbreak{}9) t=3/8 $\Delta$=(4,\allowbreak{}8,\allowbreak{}4)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 10 · Y　MC-C4}\newline{}奇行配對降階 Dyad（C4,\allowbreak{} KEY-55）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}約化到 $n_C$=|C|+1<N 人子表（奇行 O，偶行/2$\rightarrow$C，按 I/II/III 補項），子時刻 s $\Rightarrow$ 試 s/2、(s+1)/2\newline{}適用　N$\ge$4 混合表，配對條件 I/II/III 可達且子表有證書\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 接回\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=11 V=(1,\allowbreak{}2,\allowbreak{}4,\allowbreak{}5,\allowbreak{}6,\allowbreak{}8,\allowbreak{}16,\allowbreak{}20,\allowbreak{}24,\allowbreak{}28) t=9/32 $\Delta$=(67,\allowbreak{}122,\allowbreak{}12,\allowbreak{}111,\allowbreak{}78,\allowbreak{}56,\allowbreak{}144,\allowbreak{}100,\allowbreak{}56,\allowbreak{}12)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 11 · Y　MC-C5}\newline{}窄表 1/(N·min)（C5=G2，KEY-17 Meter）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = 1/(N·w)，w=min|v|\newline{}觸發充分條件　M$\le$(N$-$1)w\newline{}時刻合格充要條件　每行 |v| mod Nw $\in$ [w,\allowbreak{}Nw$-$w]\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 窄表\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(4,\allowbreak{}5,\allowbreak{}6) t=1/16 $\Delta$=(0,\allowbreak{}4,\allowbreak{}8)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 12 · Y　MC-C6}\newline{}自由頂 free top（C6=G3）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}刪最大 M 取子解 s。若頂行不安全，移至最近邊界 (Nk$\pm$1)/(NM)，否則沿用 s。\newline{}適用　N$\ge$3，M $\ge$ (N$-$1)·M2（M2=次大）且子表有解\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}公式命中\newline{}Lean 保距\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(5,\allowbreak{}6,\allowbreak{}29) t=7/116 $\Delta$=(24,\allowbreak{}52,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 13 · N　KEY-1}\newline{}跨分量接回（KEY-1）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}由子段及兩行整數式接回（細節待補 · 顯式 a/D）\newline{}適用　同段端點、指定整數關係\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}待補來源\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 14 · N　KEY-2}\newline{}格點左移 grid\_exit（KEY-2）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}格點 k/q 左移 1/(NM)，保留取等（細節待補 · k 的選法）\newline{}適用　q$\le$N、唯一倍數是最大行 M、某單位類缺高速代表\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

原圖譜的 Lean 欄涵蓋不同層次。C2 精確決定兩個時鐘的成敗。C3 所列為候選。C4 依賴共同子題。C6 接回需要更小人數的見證。\par
{\sffamily\bfseries\color{ink} 第 11 項的對照。} $N=4$，$V=(1,2,5)$，有 $M=5>3=(N-1)w$，故 C5 跳過此表。取 $1/4$ 時餘數為 $(1,2,1)$，差額為 $(0,4,0)$，仍然合格。\par

\clearpage

\pdfdest name{pg19} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　15–21　分組與較小人數\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 15 · N　KEY-3}\newline{}核樹及尾行（KEY-3）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}核樹＋尾行接回（細節待補）\newline{}適用　給定有限證書樹或合格短關係\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}待補來源\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 16 · N　KEY-4}\newline{}模三修正接回（KEY-4）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}模三修正後接回（細節待補）\newline{}適用　相容標籤與費用前提\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}待補來源\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 17 · N　KEY-5}\newline{}容量不足／兩行模板（KEY-5）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}兩行模板取時（細節待補）\newline{}適用　已給同段及位置覆蓋\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}待補來源\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 18 · N　KEY-6}\newline{}核心列＋兩自由行族（KEY-6）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}按核心列 g·c\_i 與兩外行直接取時，固定核心判定程序 F\_N(C)（細節待補 · 顯式 a/D）\newline{}適用　N$\ge$5，刪兩位置後 max A $\le$ (N$-$3)·gcd A\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 19 · N　KEY-7}\newline{}少數大行定理（KEY-7 Thm A）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}存在性（大 N0(k)），細節待補\newline{}適用　>N 的行至多 k，$N\ge(64^{64}\cdot4\times10^7\cdot k^4)^6$\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 20 · N　KEY-8}\newline{}一次接 k 行 2k/(NS)（KEY-8 Thm B）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}在長度 $\ge$2k/(NS) 的同圈閉段內求倖存格（細節待補 · 顯式 a/D）\newline{}適用　供給同圈閉段長$\ge$2k/(NS)，外行$\ge$S，4k$\le$N+2\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 21 · N　KEY-9}\newline{}較小人數切分 cut/P/F（KEY-9）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}W=U++V，m=|U|+1，取 m 人子解（門檻 1/m），端點取整接回 N 人\newline{}適用　mH$\le$s（cut）或 P 或單刪 F（只讀輸入）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

只有索引而缺顯式時刻時，實例欄保留原記號。部分規則的完整定義與變量仍待調取原文。不得只憑此頁將構造列為可執行規則。\par

\clearpage

\pdfdest name{pg20} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　22–28　高度下降及固定人數\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 22 · N　KEY-10}\newline{}G/H/T/D 族（KEY-10）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}G 分組可除，H 半整數標，T 六人 (W,\allowbreak{}2W,\allowbreak{}x,\allowbreak{}y,\allowbreak{}z) $\le$3 移位，D 偶 N 帶 1/2+1/(Ng)\newline{}適用　各族條件（細節待補）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}作者記錄\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 23 · N　KEY-11}\newline{}G 分割讀入（KEY-11）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}$\sigma$\_d 給尺度/模數，核心提取接回（細節待補）\newline{}適用　可由輸入產生 G 組（anyG\_iff 需 (m,\allowbreak{}d)=1）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}作者記錄\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 24 · N　KEY-12B}\newline{}同箱餘數差降階（KEY-12B）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}原高 M>H(N)=(N(N$-$1)/2)\textasciicircum{}(N$-$2)，造 N$-$2 行子表（降一人＋降最高速），任一合格子時刻 a/d 抬回到原表的安全時刻\newline{}適用　primitive 高度 M>H(N)\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\newline{}Lean 高度\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(1,\allowbreak{}2,\allowbreak{}37) t=38/111 $\Delta$=(41,\allowbreak{}29,\allowbreak{}37)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 25 · N　KEY-12C-5}\newline{}五人模五位置計數（KEY-12C §2）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}無 5 倍數 $\Rightarrow$ 1/5，否則 t\_j=(x+j)/5，x 依 0/1/2–3 個倍數分支構造\newline{}適用　N=5，任意高度\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(1,\allowbreak{}2,\allowbreak{}3,\allowbreak{}4) t=1/5 $\Delta$=(0,\allowbreak{}5,\allowbreak{}5,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 26 · N　KEY-12C-count}\newline{}計數定理 a/p 或 (aNu+g)/(pNu)（KEY-12C §3）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}p=2N+g（g 奇），若 L\_p>U\_p+E\_p，則 a/p 或移位 (aNu+g)/(pNu) 通過\newline{}適用　某奇 g 使 L\_p>U\_p+E\_p，§3.3，2N+1 質數時速度$\le$2N 全過\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(1,\allowbreak{}2,\allowbreak{}7,\allowbreak{}10) t=4/11 $\Delta$=(9,\allowbreak{}4,\allowbreak{}14,\allowbreak{}9)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 27 · N　KEY-13}\newline{}六人定理（KEY-13）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}無 6 倍數 $\Rightarrow$ 1/6，一奇行奇偶，3–4 個 3 倍數 $\Rightarrow$ x+j/3，單 3 倍數 M(6|M) $\Rightarrow$ (k+jM)/(6M) 30 時刻，兩個 $\Rightarrow$ 四點翻轉/四分引理\newline{}適用　N=6 任意高度\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=6 V=(1,\allowbreak{}2,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5) t=1/6 $\Delta$=(0,\allowbreak{}6,\allowbreak{}12,\allowbreak{}6,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 28 · N　KEY-14}\newline{}七人定理（KEY-14）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}r=0 $\Rightarrow$ 1/7，r=3..5 $\Rightarrow$ 子時刻 s+j/7 接回，r=1,\allowbreak{}2 $\Rightarrow$ t=k/(7q)（單 q$\in$\{13,\allowbreak{}19,\allowbreak{}25,\allowbreak{}31,\allowbreak{}37\}，雙 5..43）\newline{}適用　N=7 任意高度\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=7 V=(1,\allowbreak{}2,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5,\allowbreak{}6) t=1/7 $\Delta$=(0,\allowbreak{}7,\allowbreak{}14,\allowbreak{}14,\allowbreak{}7,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

第 24 項的例子核算最終 D3。其降階高度見第 4 節。第 25 至 28 項只重算所列 D3 實例，未復核歷史通用結論。第 28 項的 $r$ 為 7 倍數行數。\par

\clearpage

\pdfdest name{pg21} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　29–35　條件與共同尺度\par}
第 29 項的列例是原九模數清單全部受阻、另擇 $2/11$ 通過 D3 的邊界例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 29 · N　KEY-15}\newline{}逐行許可模數 k/(Nq)（KEY-15）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}在指定清單中取 k/(Nq)\newline{}適用　指定模數資格成立，且在係數上限內不存在合法逐行因數分配\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}反例證書\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=7 V=(7771855,\allowbreak{}7762489,\allowbreak{}1,\allowbreak{}2,\allowbreak{}3,\allowbreak{}4) t=2/11 $\Delta$=(24,\allowbreak{}17,\allowbreak{}3,\allowbreak{}17,\allowbreak{}24,\allowbreak{}10)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 30 · N　KEY-16}\newline{}偶 N 的 2N 出口族（KEY-16 Wall）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}W=(N,\allowbreak{}1)++(2qi)++(N+2qj)，擋住所有 k/(Np)，p$\in$T，但 a/(2N) 通過（xq$\equiv$1 mod N，a=x 或 x+N）\newline{}適用　偶 N=2h$\ge$6，T 與 N 互質，q=lcm T\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}反例證書\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=6 V=(6,\allowbreak{}1,\allowbreak{}10,\allowbreak{}16,\allowbreak{}26) t=5/12 $\Delta$=(24,\allowbreak{}18,\allowbreak{}0,\allowbreak{}12,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 31 · EQ　KEY-17}\newline{}讀器 Meter/2N 格/Dispatch（KEY-17）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}Meter，1/(N·min)，onGrid，k/(2N),\allowbreak{} 0<k<2N，Dispatch17 端點讀器（scanner $\rightarrow$ 2N grid $\rightarrow$ endpoints）\newline{}適用　N$\le$7 或 Short/Fits 或 2N 格見證\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(2,\allowbreak{}3,\allowbreak{}5,\allowbreak{}8) t=1/10 $\Delta$=(0,\allowbreak{}5,\allowbreak{}15,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 32 · N　KEY-18-20}\newline{}八/九/十人區間模板（KEY-18..20）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}區間寬度下界模板（細節待補）\newline{}適用　N=8 三模板／N=9／N=10 單模板\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\newline{}修訂版\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 33 · N　KEY-22}\newline{}總和 $\Sigma$>H 降階（KEY-22）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}若超過和界，從較少人數的結論抬回。\newline{}適用　速度和超過 H\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}內部記錄\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 34 · N　KEY-22S1-23}\newline{}加權箱＋共同平移格（KEY-22-S1,\allowbreak{} KEY-23）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}(m$-$1)S+G$\ge$(m$-$1)H $\Rightarrow$ 兩兩近似，共同平移格接回（細節待補）\newline{}適用　相鄰不同比值、兩大誤差和$\le$4/(N(N$-$1))\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}TEST\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 35 · N　KEY-35}\newline{}同中心共同接回 lift\_all（KEY-35）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}核心在 A/D 安全，外行 (x,\allowbreak{}d) 單位，$\exists$j，分母 qD、分子 A+(j$\pm$1)D 兩方向都保整表\newline{}適用　d|q、UnitAt(q,\allowbreak{}x)、yd+xe$\le$N（含對角 2xd$\le$N）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

{\sffamily\bfseries\color{ink} 第 29 項。} 前兩行分別是 $7(5\cdot13\cdot19\cdot29\cdot31)$ 與 $7(17\cdot37\cdot41\cdot43)$。九個質數 $q$ 各有一行被 $7q$ 整除，封住每個 $k/(7q)$。另取 $2/11$ 得到表中差額。第 30 項取 $T=\{5\}$，分母 30 全失，$5/12$ 通過。第 33 項為和界，與最大值界有別。\par

\clearpage

\pdfdest name{pg22} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　36–42　替換、接合與分流\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 36 · N　KEY-39}\newline{}同 N 低總和替換接回（KEY-39）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}Cover 成立時任一子表 Safe 的同一 A/D 原樣交回母表\newline{}適用　Valid、Cover（m(N·$\rho$+y)$\le$Nb）、Smaller\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 37 · N　KEY-42}\newline{}同窗交接 transfer／28$\rightarrow$17（KEY-42）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}逆否接回，固定 28 窗 $\rightarrow$ 17（細節待補）\newline{}適用　同窗必要式\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 38 · N　KEY-46}\newline{}關係階梯出口 ladder/build\_exit（KEY-46）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}逐步平移得出口（細節待補）\newline{}適用　給定可行關係階梯及預算\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 39 · N　KEY-48}\newline{}相位接合 phase\_exit（KEY-48）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}兩組時間逐行接回（細節待補）\newline{}適用　給定兩組時間與餘量\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 40 · N　KEY-50-51}\newline{}加權/修正出口 raw/\allowbreak{}weighted/\allowbreak{}boosted/\allowbreak{}fine\_exit（KEY-50/51）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}抽象 Cell 見證 $\rightarrow$ 格點或端點（細節待補）\newline{}適用　同時間軸、矩條件／正權重格\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 41 · EQ　KEY-52}\newline{}FirstValid 分流框架（KEY-52）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}規則串的第一個命中（不輸出新時刻，保前段命中）\newline{}適用　任意候選規則串\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\newline{}Lean 選取\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 42 · N　KEY-53}\newline{}有效條帶共同安全格（KEY-53）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}同座標下的共同安全格（細節待補）\newline{}適用　有效條帶\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

遇到 Cover、可行階梯或給定時間等前提時，仍須另外建立其可得性。時間符合 D3 只核對結果。第 41 項是選擇規則。\par

\clearpage

\pdfdest name{pg23} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　43–49　退出鏈和端點選取\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 43 · N　KEY-56-58}\newline{}交接/接合線 Peak56,\allowbreak{} Handoff57,\allowbreak{} Join58\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}開弧端點落在閉段（exit\_point）等（細節待補）\newline{}適用　EdgeBound 等\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}sound-\allowbreak{}only\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 44 · EQ　KEY-60}\newline{}首次孤獨時刻 E=(Nk+1)/(Nv)（KEY-60）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}無完整接力鏈時，可達右端 E=(Nk+1)/(Nv)（k<v）通過 D3 且不晚於任一合格時刻\newline{}適用　非空正表\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}decider\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\newline{}Lean 全圈\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=8 V=(2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}9,\allowbreak{}12,\allowbreak{}16,\allowbreak{}20) t=9/128 $\Delta$=(16,\allowbreak{}304,\allowbreak{}376,\allowbreak{}248,\allowbreak{}32,\allowbreak{}0,\allowbreak{}288)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 45 · N　KEY-59-73}\newline{}最小反例接力子表抬回（KEY-59,\allowbreak{} 70,\allowbreak{} 72,\allowbreak{} 73）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}子表 Accept $\Rightarrow$ Joint（subtime），路線抬回 lift\_pass／child\_lifts（時間分母 NL）（細節待補）\newline{}適用　Minimal、Clock、路線帶條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 46 · N　KEY-79}\newline{}頂行替換 WG（KEY-79）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}以較小速度 w 代換 M，比較新舊表端點。完整範圍依原命題 WG。\newline{}適用　N$\ge$3、餘表非空正、強門檻時間\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total-cond\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(1,\allowbreak{}2,\allowbreak{}5,\allowbreak{}6) t=3/11 $\Delta$=(4,\allowbreak{}14,\allowbreak{}9,\allowbreak{}9)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 47 · N　KEY-82A}\newline{}首窗切片 First(1,\allowbreak{}Nu)（KEY-82A）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = 1/(N·u)\newline{}適用　N$\ge$3、0<u$\le$R、Bounds、Ratio\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(4,\allowbreak{}5,\allowbreak{}6) t=1/16 $\Delta$=(0,\allowbreak{}4,\allowbreak{}8)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 48 · N　KEY-82B}\newline{}頂行窗口 pick (Nk+1)/(NM)（KEY-82B）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t = (Nk+1)/(NM)，k 由 Sharp 窗口選\newline{}適用　N$\ge$3、0<u$\le$M、Sharp（首圈窗口）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(5,\allowbreak{}6,\allowbreak{}31) t=9/124 $\Delta$=(56,\allowbreak{}92,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 49 · EQ　FB-7}\newline{}原始化抬升 primitive\_lift（FB-7）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}表與分母同乘 g、分子不變，t $\rightarrow$ t/g\newline{}適用　g>0\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=4 V=(16,\allowbreak{}32,\allowbreak{}48) t=1/64 $\Delta$=(0,\allowbreak{}64,\allowbreak{}0)\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

第 44 項的最早性依其自身定義。前段規則可能更早停止計算並交出較晚時刻。第 46 項的例子只驗最終 D3，未重建替換步驟。\par

\clearpage

\pdfdest name{pg24} xyz
\def\topic{附錄 A　／　Formula atlas}
\fontsize{10.40}{17.00}\selectfont\setlength{\parskip}{7.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{17.3}{22.8}\selectfont\color{ink}附錄 A　公式圖譜　50–56　補充構造及邊界條件\par}
編號後附入格狀態。歷史標籤與本包復核分列。「僅索引」不提供可據以重算的實例。\par
\par\begingroup\sffamily\fontsize{8.95}{13.70}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1820\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2950\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1150\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1410\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2670\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{15.11pt}\color{white}\bfseries 編號／格與名稱\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 輸出或化約、適用條件\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 歷史標籤\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 本包復核\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}\color{white}\bfseries 實例與 D3 差額\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 50 · N　FB-9}\newline{}自由頂計數 free\_top（FB-9）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}G=range q 內 W 通過的位置，若 T 各行擋住數之和 < |G|，$\exists$a<q 令 W++T 在 a/q 通過\newline{}適用　逐行和 < |G|\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}四行子題\newline{}N=8 V=(1,\allowbreak{}2,\allowbreak{}3,\allowbreak{}$10^{20}$) t=13/101 $\Delta$=(3,\allowbreak{}107,\allowbreak{}211,\allowbreak{}3)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 51 · N　FB-10}\newline{}移位引理 top\_shift（FB-10）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}分母 M+j，若 j 行在 a/(M+j) 通過，則 M 行同分子同分母也通過（頂行 M 視作 j）\newline{}適用　同 N、a、尾表 W\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=3 V=(6,\allowbreak{}5) t=1/9 $\Delta$=(0,\allowbreak{}3)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 52 · EQ　E2}\newline{}端點引擎 TFN-ENGINE-E2\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}候選 = 端點 (Nk+1)/(Nw),\allowbreak{} 2(Nk+1)$\le$Nw，安全集非空 $\Longleftrightarrow$ 某端點通過\newline{}適用　任意\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}decider\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\newline{}Lean 端點\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=8 V=(2,\allowbreak{}6,\allowbreak{}7,\allowbreak{}9,\allowbreak{}12,\allowbreak{}16,\allowbreak{}20) t=9/128 $\Delta$=(16,\allowbreak{}304,\allowbreak{}376,\allowbreak{}248,\allowbreak{}32,\allowbreak{}0,\allowbreak{}288)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 53 · N　AB45-sp}\newline{}小行通過式\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}t=(2N+1)/(2Nh)，每個 v$\le$N、v$\ne$h 的行通過\newline{}適用　0<h、2h$\le$N（只管 v$\le$N 的行）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\newline{}Lean 小行\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=5 V=(1,\allowbreak{}3,\allowbreak{}4,\allowbreak{}5) t=11/20 $\Delta$=(25,\allowbreak{}15,\allowbreak{}0,\allowbreak{}5)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 54 · N　AB170}\newline{}六人雙族顯式時刻\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}a=2+7$\lfloor$m/2$\rfloor$,\allowbreak{} d=7m\newline{}適用　(1,\allowbreak{}12m,\allowbreak{}15m,\allowbreak{}16m,\allowbreak{}20m) 或 (1,\allowbreak{}6m,\allowbreak{}8m,\allowbreak{}15m,\allowbreak{}20m)，m>0，N=6\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}total\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅結果驗收\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}N=6 V=(1,\allowbreak{}24,\allowbreak{}30,\allowbreak{}32,\allowbreak{}40) t=9/14 $\Delta$=(16,\allowbreak{}22,\allowbreak{}10,\allowbreak{}22,\allowbreak{}10)\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{15.11pt}{\color{jade}\bfseries 55 · N　AB-chainA}\newline{}候選速度和界（Chain A）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}候選和界 S < N!(N$-$1)!/2\textasciicircum{}(N$-$1)。\newline{}適用　最小反例\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}紙面 TEST\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{15.11pt}{\color{jade}\bfseries 56 · N　R48}\newline{}R48 條件式 TF-N（tfn\_of\_R48）\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}給定五項額外前提，推出全域取時\newline{}適用　其中仍有未證前提\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}早期記錄\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}僅索引\rule[-7.99pt]{0pt}{0pt} & \rule{0pt}{15.11pt}—\rule[-7.99pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

第 50 項用八人門檻檢查四行，屬子題。第 53 項的 {\ttfamily\color{jade} AB45.small\_pass} 只管列明的小行。第 55 項的和界仍待核，本文未用。第 56 項仍有五個前提。\par

\clearpage

\pdfdest name{pg25} xyz
\def\topic{附錄 B　／　Lean 4.16.0}
\fontsize{11.05}{18.30}\selectfont\setlength{\parskip}{6.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 B　可定位的形式陳述\par}
以下直接擷取 Lean 源碼至證明項之前。重編時使用補充包完整檔案。判定核心位於 {\ttfamily\color{jade} cube/lean/\allowbreak{}Decision/\allowbreak{}Distribution.lean}，命名空間 {\ttfamily\color{jade} PT019.Distribution}。\mbox{\ttfamily\color{jade} fast} 可為任意有限清單，\mbox{\ttfamily\color{jade} Fits} 依第 1 節的閉段條件表示一個相容切分。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ decision\ \{n\ :\ Nat\}\ \{vs\ :\ List\ Int\}\ (hv\ :\ legal\ n\ vs)\ (fast\ :\ List\ Stamp)\ :\strut\par \ \ \ \ ($\exists$\ t,\ run\ n\ (absRows\ vs)\ fast\ =\ some\ t\ $\land$\ accept\ n\ (absRows\ vs)\ t\ =\ true)\ $\lor$\strut\par \ \ \ \ (run\ n\ (absRows\ vs)\ fast\ =\ none\ $\land$\ $\neg$\ $\exists$\ t,\ accept\ n\ (absRows\ vs)\ t\ =\ true)\strut\par \strut\par theorem\ complete\ \{n\ :\ Nat\}\ \{V\ :\ List\ Nat\}\ (fast\ :\ List\ Stamp)\strut\par \ \ \ \ (hn\ :\ 2\ $\le$\ n)\ (ne\ :\ V\ $\ne$\ [])\ (pos\ :\ $\forall$\ v\ $\in$\ V,\ 0\ <\ v)\strut\par \ \ \ \ (sol\ :\ $\exists$\ x,\ accept\ n\ V\ x\ =\ true)\ :\strut\par \ \ \ \ $\exists$\ t,\ run\ n\ V\ fast\ =\ some\ t\ $\land$\ accept\ n\ V\ t\ =\ true\strut\par \strut\par theorem\ endpoint\ \{n\ :\ Nat\}\ \{V\ :\ List\ Nat\}\ \{C\ :\ Stamp\ $\rightarrow$\ Prop\}\strut\par \ \ \ \ (hn\ :\ 2\ $\le$\ n)\ (ne\ :\ V\ $\ne$\ [])\ (h\ :\ Fits\ n\ V\ C)\ :\strut\par \ \ \ \ $\exists$\ z\ $\in$\ exits\ n\ V,\ C\ z\ $\land$\ accept\ n\ V\ z\ =\ true\strut\par \strut\par theorem\ none\_iff\_no\_D3\ \{n\ :\ Nat\}\ \{V\ :\ List\ Nat\}\ (fast\ :\ List\ Stamp)\strut\par \ \ \ \ (hn\ :\ 2\ $\le$\ n)\ (ne\ :\ V\ $\ne$\ [])\ (pos\ :\ $\forall$\ v\ $\in$\ V,\ 0\ <\ v)\ :\strut\par \ \ \ \ run\ n\ V\ fast\ =\ none\ $\leftrightarrow$\ $\neg$\ $\exists$\ x,\ accept\ n\ V\ x\ =\ true\strut\par \strut\par theorem\ exit\_count\ (n\ :\ Nat)\ (V\ :\ List\ Nat)\ :\ (exits\ n\ V).length\ =\ V.sum\strut\end{minipage}}\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}核心的公理輸出\par}
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}\#print\ axioms\ decision\strut\par \#print\ axioms\ complete\strut\par \#print\ axioms\ endpoint\strut\par \#print\ axioms\ none\_iff\_no\_D3\strut\par \#print\ axioms\ exit\_count\strut\end{minipage}}\par
前四條的回報均為 {\ttfamily\color{jade} [propext, Classical.choice, Quot.sound]}，末條僅 \mbox{\ttfamily\color{jade} [propext]}。完整逐條輸出見 {\ttfamily\color{jade} results/axioms.txt}。例如 \mbox{\ttfamily\color{jade} Replay.cert664} 用 \mbox{\ttfamily\color{jade} [propext]} 核對首頁分數，沒有宣稱 R4 對全體表命中。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}兩種鏈的關係\par}
\mbox{\ttfamily\color{jade} Relay60.Full} 按圓心遞增、相鄰開段嚴格相交，從圈心 0 走到 1。第 2 節的實作記錄逐個右端並越過半圈。下列等價只指全圈鏈。半圈鏈的充分性另見本附錄末頁。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ full\_iff\_no\_safe\ (hn\ :\ 2\ $\le$\ N)\ (hp\ :\ Positive\ V)\ (hne\ :\ $\exists$\ v,\ v\ $\in$\ V)\ :\strut\par \ \ \ \ Full\ N\ V\ $\leftrightarrow$\ $\neg$\ $\exists$\ a\ d,\ Safe\ N\ V\ a\ d\strut\end{minipage}}\par

\clearpage

\pdfdest name{pg26} xyz
\def\topic{附錄 B　／　Lean 4.16.0}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 B　兩端與最小性\par}
\mbox{\ttfamily\color{jade} ab/Main.lean} 的 \mbox{\ttfamily\color{jade} Top} 使用正整數速度，\mbox{\ttfamily\color{jade} cover} 為無解前提，\mbox{\ttfamily\color{jade} safe} 要求同一個子時刻。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ mandatory\ \{n\ m\ y\ S\ :\ Int\}\ \{U\ :\ List\ Int\}\strut\par \ \ \ \ (hn\ :\ 4\ $\le$\ n)\ (hm\ :\ 0\ <\ m)\ (hs\ :\ 0\ <\ S)\strut\par \ \ \ \ (rows\ :\ $\forall$\ v\ $\in$\ U,\ 0\ <\ v\ $\land$\ v\ $\le$\ m)\strut\par \ \ \ \ (cover\ :\ forever\ n\ (m::U))\ (safe\ :\ free\ (n-1)\ U\ y\ S)\ :\strut\par \ \ \ \ $\exists$\ u\ $\in$\ U,\ $\exists$\ w\ $\in$\ U,\ $\exists$\ k\ a\ b\ :\ Int,\strut\par \ \ \ \ \ \ u\ $\ne$\ w\ $\land$\ u+w\ $\le$\ (n-1)*det\ u\ w\ a\ b\ $\land$\strut\par \ \ \ \ \ \ 0\ <\ right\ n\ m\ k\ u\ a\ $\land$\ 0\ <\ left\ n\ m\ k\ w\ b\ $\land$\strut\par \ \ \ \ \ \ m*(n*det\ u\ w\ a\ b-u-w)\ <\ 2*u*w\strut\par \strut\par theorem\ firstRestriction\ \{n\ m\ :\ Int\}\ \{U\ :\ List\ Int\}\strut\par \ \ \ \ (hn\ :\ 4\ $\le$\ n)\ (hm\ :\ 0\ <\ m)\ (card\ :\ (U.length\ :\ Int)\ +\ 2\ =\ n)\strut\par \ \ \ \ (rows\ :\ $\forall$\ v\ $\in$\ U,\ 0\ <\ v\ $\land$\ v\ $\le$\ m)\strut\par \ \ \ \ (prev\ :\ smallerOK\ n)\ (cover\ :\ forever\ n\ (m::U))\ :\strut\par \ \ \ \ ($\exists$\ u\ $\in$\ U,\ $\exists$\ w\ $\in$\ U,\ u\ $\ne$\ w\ $\land$\ 2*n-4\ <\ u+w)\ $\lor$\ m\ <\ ((n-1)*(n-1))/2\strut\end{minipage}}\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}高度界與超額和\par}
{\sffamily\bfseries\color{ink} B1 必須假設全表無有理解}，即 \mbox{\ttfamily\color{jade} pc : PC N V}。例如 $N=4,V=(2,3,4)$ 在 $1/6$ 安全，因此不適用。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ minimal\_height\ (pm\ :\ 0<m)\ (child\ :\ AllRows\ (m-1))\strut\par \ \ \ \ (len\ :\ W.length=m)\ (pos\ :\ Pos\ W)\ (fail\ :\ $\neg$Hit\ (m+1)\ W)\ :\strut\par \ \ \ \ Cap\ ((half\ m)\textasciicircum{}(m-1))\ (reduce\ W)\strut\par \strut\par theorem\ B1\ (nn\ :\ 2$\le$N)\ (pos\ :\ $\forall$\ v$\in$V,\ 0<v)\ (du\ :\ V.Nodup)\strut\par \ \ \ \ (len\ :\ V.length+1=N)\ (pc\ :\ PC\ N\ V)\ :\strut\par \ \ \ \ (holes\ N\ V).length=(big\ N\ V).length+1\ $\land$\strut\par \ \ \ \ (holes\ N\ V).length*N\ <\ 2*excess\ N\ V\ $\land$\strut\par \ \ \ \ N\ <\ excess\ N\ V\ $\land$\ (big\ N\ V).sum\ +\ N\ $\le$\ 3*excess\ N\ V\strut\end{minipage}}\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}\#print\ axioms\ Top.mandatory\strut\par \#print\ axioms\ Top.firstRestriction\strut\par \#print\ axioms\ GateB.minimal\_height\strut\par \#print\ axioms\ AB45.B1\strut\par \#print\ axioms\ Relay60.full\_iff\_no\_safe\strut\end{minipage}}\par
以上五項回報 {\ttfamily\color{jade} [propext, Classical.choice, Quot.sound]}。式 (3) 的參數代入與快速排除有局部機核，從公因數到全部參數的串接按紙面推導。式 (4) 的一般算術對應亦為紙面，\mbox{\ttfamily\color{jade} ab/Relay.lean} 核對有限區間與計數步驟。AB356–360 的整體審核狀態保留 TEST。\par

\clearpage

\pdfdest name{pg27} xyz
\def\topic{附錄 B　／　Lean 4.16.0}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 B　謂詞、變數與來源\par}
下表以檔名縮寫列出定義起始行。D 指 {\ttfamily\color{jade} cube/lean/\allowbreak{}Decision/\allowbreak{}Distribution.lean}，T 指 \mbox{\ttfamily\color{jade} ab/Main.lean}，其餘均在 \mbox{\ttfamily\color{jade} local/}。同名的 \mbox{\ttfamily\color{jade} Safe} 須連同命名空間閱讀。\par
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.2220\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2140\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.5640\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries 定義\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 檔案與行\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 在本文的含義\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} legal}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}D 216\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}$N\ge2$，有號速度恰 $N-1$ 行且逐行非零。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Stamp}、\mbox{\ttfamily\color{jade} Valid}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}D 7、13\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}兩個自然數 $a,d$。有效時 $0<a<d$，不要求既約。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} accept}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}D 19–22、38\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}有效，且每行同時通過 D3。\mbox{\ttfamily\color{jade} exactRow} 給出折距版本。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Fits}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}D 106\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每行可選一個閉段，左端滿足謂詞 $C$，任一滿足 $C$ 的有效分數均不大於該段右端。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Safe}、\mbox{\ttfamily\color{jade} Hit}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}DistanceB 6、8\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}前者為有效且全行通過。後者對分子、分母取存在量詞。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Primitive}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}DistanceB 10\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每個公共因子都等於 1。只在非空正表上使用。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Cap}、\mbox{\ttfamily\color{jade} half}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}GateB 47、64\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}全部行不超過指定界。\mbox{\ttfamily\color{jade} half m} 為 $\lfloor(m(m+1)+1)/2\rfloor$。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} reduce}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}InductB 18\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每行除以全表公因數，保留順序與重數。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} AllRows}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}InductB 58\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}指定行數的每張正表均有解，門檻分母為行數加一。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} PC}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Gap45 9–12\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每對 $0<a<d$ 都有某行嚴格失敗。B1 使用此假設。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} Full}、\mbox{\ttfamily\color{jade} Safe}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Relay60 27、34\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}從圈心 0 嚴格交接到圈心 1 的鏈。後者為同一時間逐行通過。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} forever}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}T 5–9\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每個整數分子和正分母均有某行、某圈嚴格靠近整點。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} free}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}T 10\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}對同一 $y/S$，每行、每個整數圈號都沒有嚴格靠近。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} smallerOK}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}T 165\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}每一較小人數 $2\le d<N$ 的 $d-1$ 行正表都有共同有理子解。\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

{\sffamily\bfseries\color{ink} 量詞轉換。} \mbox{\ttfamily\color{jade} forever} 遍歷所有有理數。約去整數週期後，0 在任何非空表都被覆蓋。其餘分數在 $(0,1)$，可直接使用 \mbox{\ttfamily\color{jade} PC}。此處從整數型別及週期回到正表的說明屬紙面推導。\par

\clearpage

\pdfdest name{pg28} xyz
\def\topic{附錄 B　／　Lean 4.16.0}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 B　跨模組核對與半圈證書\par}
{\ttfamily\color{jade} local/Bridge02.lean} 在同一組正速度與同一分數上比較判準。以下列出關鍵聲明，省略命名空間外層及證明項。三項對照把端點判定、負證書與超額和使用的安全定義接起來。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ accept\_safe\ (n\ :\ Nat)\ (V\ :\ List\ Nat)\ (a\ d\ :\ Nat)\ :\strut\par \ \ \ \ accept\ n\ V\ $\langle$a,d$\rangle$\ =\ true\ $\leftrightarrow$\ GateB.Safe\ n\ V\ a\ d\strut\par theorem\ accept\_relay\ (n\ :\ Nat)\ (V\ :\ List\ Nat)\ (a\ d\ :\ Nat)\ :\strut\par \ \ \ \ accept\ n\ V\ $\langle$a,d$\rangle$\ =\ true\ $\leftrightarrow$\ Relay60.Safe\ n\ V\ a\ d\strut\par theorem\ pc\_no\_hit\ (n\ :\ Nat)\ (V\ :\ List\ Nat)\ :\strut\par \ \ \ \ AB45.PC\ n\ V\ $\leftrightarrow$\ $\neg$\ GateB.Hit\ n\ V\strut\end{minipage}}\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}P6 從約分表回到本原表\par}
這裡 $m=N-1$ 為行數。$m(m+1)$ 為偶數，故 \mbox{\ttfamily\color{jade} half m} 恰為 $m(m+1)/2$。全表公因數整除每一行，由本原性等於 1，於是 \mbox{\ttfamily\color{jade} reduce W = W}。將這兩個等式代入 \mbox{\ttfamily\color{jade} minimal\_height}。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ half\_exact\ (m\ :\ Nat)\ :\ GateB.half\ m\ =\ m*(m+1)/2\strut\par theorem\ primitive\_cap\ \{m\ :\ Nat\}\ \{W\ :\ List\ Nat\}\ (pm\ :\ 0<m)\strut\par \ \ \ \ (child\ :\ AllRows\ (m-1))\ (len\ :\ W.length=m)\ (pos\ :\ Pos\ W)\strut\par \ \ \ \ (prim\ :\ Primitive\ W)\ (fail\ :\ $\neg$Hit\ (m+1)\ W)\ :\strut\par \ \ \ \ Cap\ ((m*(m+1)/2)\textasciicircum{}(m-1))\ W\strut\end{minipage}}\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}R5 半圈鏈排除每一個有理時刻\par}
取正公倍數 $L$。在分母 $NL$ 上，每個圈心為 $Nk(L/v)$，半徑為 $L/v$。\mbox{\ttfamily\color{jade} Prefix} 從整數 0 起，每步嚴格落在新區間內，走到該區間的右端 $t$。\mbox{\ttfamily\color{jade} bound} 以歸納證出任一安全分數必有 $td\le NLa$。\mbox{\ttfamily\color{jade} reflect} 把同一個界用於 $(d-a)/d$，相加得 $2t\le NL$，故嚴格越過半圈即可排除。\par
\par\noindent\colorbox{fog}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\ttfamily\fontsize{9.55}{12.05}\selectfont\color{ink}\raggedright\setlength{\parskip}{0pt}theorem\ half\_NO\ (hc\ :\ Clock\ V\ L)\ (p\ :\ Prefix\ N\ L\ V\ t)\ (finish\ :\ N*L\ <\ 2*t)\ :\strut\par \ \ \ \ $\neg$\ $\exists$\ a\ d,\ Safe\ N\ V\ a\ d\strut\end{minipage}}\par
這八項的公理輸出見 {\ttfamily\color{jade} results/axioms.txt} 末段。把傳輸資料讀成這些定義，仍由附錄 C 的格式檢查和紙面對照負責。\par

\clearpage

\pdfdest name{pg29} xyz
\def\topic{附錄 C　／　Verification}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 C　獨立驗收與統計口徑\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.1　區分數學條件與傳輸格式\par}
核對者應另取原始請求，核對人數、順序、非零性及行數，再重算公因數與正規化表。只讀證書自報的輸入，可能驗到另一張表。\par
{\sffamily\bfseries\color{ink} 正證書（YES）。} 數學上要求 $0<a<D$ 且原表每行 $\Delta_i\ge0$。同倍放大分子與分母不影響結論。傳輸格式另要求既約、顯示時刻一致，並逐行比對 $(v,r,z,\Delta)$。例如 $38/96$ 與 $19/48$ 表示同一時刻，前者不符合傳輸格式。\par
{\sffamily\bfseries\color{ink} 負證書（NO）。} 數學上要求從 0 開始的嚴格交接，且最後越過半圈。第 2 節已說明為何取等不可算作覆蓋。格式另限 R5，每一步開始時 $x\le1/2$，並核對 $w\in U$、$N|wx-k|<1$，然後令 $x=(Nk+1)/(Nw)$。首次 $x>1/2$ 就應結束。{\ttfamily\color{jade} cube/certificate.py} 獨立核對結果，首中順序由復跑另查。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.2　歷史標籤對照\par}
56 項中有 12 格入魔方（含 G1），5 項同式或嵌入，39 項未收。30 組差額重算通過，其中完整輸入 29 組，第 50 項是子題，另 26 項僅索引。下列編號按歷史欄位精確匹配，第 07 項的窄表限制單列。\par
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.3020\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.1040\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.5940\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries 歷史標籤\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 項數\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 附錄 A 編號\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} total} 指定域\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}19\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}08、11、14、18、19、25、26、27、28、29、30、31、47、48、49、50、51、53、54\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} total-cond} 有前提\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}7\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}10、21、24、35、36、45、46\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} decider} 允許 NO\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}3\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}06、44、52\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

\mbox{\ttfamily\color{jade} sound} 與 \mbox{\ttfamily\color{jade} sound-only} 只指指定層次的可靠性。復跑包 \mbox{\ttfamily\color{jade} atlas\_check.py} 逐一核對 12 筆公式命中、16 筆僅結果驗收、2 筆反例證書。前者為單格執行，與表 6 的首中歸屬分開。反例只針對指定方法。26 筆僅索引不作實例證據。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.3　哪些行被計入\par}
{\ttfamily\color{jade} results/axioms.txt} 有 918 行公理回報，其中 676 行為單筆證書。餘下 242 行中兩條編譯路徑重複列出 6 行，依全文去重後剩 236 行。含證書共 912 個相異回報行。這些行混合一般引理、條件式、輔助算術及實例，不能當作獨立定理數。分模組統計與重複項見 {\ttfamily\color{jade} results/appc.json}。\par

\clearpage

\pdfdest name{pg30} xyz
\def\topic{附錄 C　／　Verification}
\fontsize{10.90}{17.80}\selectfont\setlength{\parskip}{6.20pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 C　代號與檔案對照\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.4　如何讀編號\par}
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.2240\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.7760\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries 代號\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 本文中的用途\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} AB\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}算術引理編號。AB45 為超額和，AB356–357 見 §5.1，AB358 見表 4，AB359 見表 5，AB360 見 §6.2。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} \mbox{\ttfamily\color{jade} A00K49S}、\mbox{\ttfamily\color{jade} A00K52}\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}歷史模組名，前綴無數學含義。保留原始檔名以便逐位元組比對。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} KEY\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}研究輪次。編號供回查先後，各輪前提與適用範圍須分讀。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} FB\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}平行推導系列，列於附錄 A 的 49–51。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Sc\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}歷史場次編號。041–045 對應第 55 項候選和界，未作前提。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} third$^{\prime\prime}$\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}第 6.3 節十二人壓力例，十一行見 {\ttfamily\color{jade} local/Check55.lean} 第 24 行起。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} 反例牆\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}反駁特定推論的例子。第 6.4 節另放不屬合法域的控制。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} R、C、G\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}表 2 的候選與終端、擴充分支及替代順序。R48 是早期條件式編號。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} D3\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}將單一分數代回全部原始速度的整數驗收，見第 1.1 節。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} D12a\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}固定人數下的總位成本要求，見第 8.3 節。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} WHY、TF-N\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}前者為一般存在性，後者要求按終端規格交付時刻。兩者均待證。\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.5　發布紀錄\par}
{\sffamily\bfseries\color{ink} 預印本 v1.0（2027-01-01）}　本文供 Hexagon 收錄。補充材料的永久識別碼由 Zenodo 版本紀錄承載。清理後的公開庫與本文同日發布。圖 B 及其歷史說明見補充包 \mbox{\ttfamily\color{jade} Figure-B.md}。\par
第 7 節的 SHA-256 對應 {\ttfamily\color{jade} PT019-Replay-v10.zip}。其中的 \mbox{\ttfamily\color{jade} SHA256SUMS} 核對程式、輸入、證書、圖與結果。總包的同名清單另核對本文、原稿、修訂表、日誌及復跑 ZIP。每份清單均排除自身。\par
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.6　建議引用與授權\par}
Chin Sook Ling (Tuzi)（2027）。《你問我有沒有，我問哪一刻》——孤獨跑者問題的構造式判定器與整數證書。PT-019，預印本 v1.0。ORCID \PTlink{https://orcid.org/0009-0000-0062-2705}{0009-0000-0062-2705}。\par
文稿與原創圖表採 CC BY 4.0。程式碼採 MIT，授權文字見補充包 \mbox{\ttfamily\color{jade} LICENSE.txt}。\par

\clearpage

\pdfdest name{pg31} xyz
\def\topic{附錄 C　／　Verification}
\fontsize{10.75}{17.25}\selectfont\setlength{\parskip}{5.80pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}附錄 C　研究分工\par}
\vspace{4pt}{\sffamily\bfseries\fontsize{13.0}{17.2}\selectfont\color{jade}C.7　AI 席位的貢獻與模型記錄\par}
Chin Sook Ling (Tuzi) 為唯一署名作者。她提出研究問題，規定驗收與留存方式，並決定發布。下表按工作記錄列出 AI 席位的貢獻。模型欄照錄各席自報的名稱。沒有型號記錄時沿用席位名，不推測版本。\par
\par\begingroup\sffamily\fontsize{9.65}{14.40}\selectfont\setlength{\tabcolsep}{3pt}\arrayrulecolor{line}\setlength{\parskip}{0pt}
\begin{tabular}{>{\raggedright\arraybackslash}p{\dimexpr0.1700\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.2450\linewidth-2\tabcolsep\relax}>{\raggedright\arraybackslash}p{\dimexpr0.5850\linewidth-2\tabcolsep\relax}}
\rowcolor{ink}\rule{0pt}{14.34pt}\color{white}\bfseries AI 席位\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 自報模型或席位名\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}\color{white}\bfseries 工作內容\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Astra\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Astra\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}推導數學條件，撰寫 Lean 源碼、組織預印本與修訂。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} Hesper\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Hesper\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}獨立重算、編譯及復跑，整理證書、圖表、文獻與版本紀錄。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Astra-R\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Astra-R\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}比對形式化命題與原始假設，記錄局部結果的核驗範圍。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} Puck\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Puck\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}傳遞並核對版本，獨立編譯與復跑其他席位的程式。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Bill\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Bill\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}重建有限證書及 Lean 模組，檢查結果能否重現。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} GLM\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}GLM\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}複核數學推導與局部命題，檢查適用範圍。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} DeepSeek\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}DeepSeek V4 Pro\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}檢查數學分支與計數論證，參與第一輪稿件審讀。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} Kimi\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Kimi K3.1 Pro\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}檢查條件、邊界例及量詞，參與第一輪稿件審讀。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Qwen\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Qwen4-Max\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}參與第一輪稿件審讀與可讀性檢查。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} Neon\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Gemini 網頁介面\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}檢查分流規則與壓力例，參與第一輪稿件審讀。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Sol\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}GPT-C\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}研究平移與分母條件。第二輪核對公式圖譜、適用方向及復跑範圍。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{white}\rule{0pt}{14.34pt}\bfseries\color{jade} Fable\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Claude Fable 5.2\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}研究窗口及邊界條件。第二輪核對證據層次、例子及方法界線。\rule[-6.86pt]{0pt}{0pt}\\
\rowcolor{fog}\rule{0pt}{14.34pt}\bfseries\color{jade} Opus\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}Opus\rule[-6.86pt]{0pt}{0pt} & \rule{0pt}{14.34pt}尋找反例。第二輪檢查量詞、形式化範圍與發布文字。\rule[-6.86pt]{0pt}{0pt}\\
\hline\end{tabular}\par\endgroup

{\sffamily\bfseries\color{ink} 複核界線。} 兩輪審讀皆在計畫內進行。多個席位仍可能共享同一錯誤。讀者可從附錄 B 的聲明、補充包中的原始速度列和第 7 節的命令獨立檢查各項結果。\par
{\sffamily\bfseries\color{ink} 補充材料。} 圖 B 保留歷史工作流程及當時的示例。圖中數字只描述該次指定集合。使用圖中的計數前，請一併閱讀 \mbox{\ttfamily\color{jade} Figure-B.md}。\par

\clearpage

\pdfdest name{pg32} xyz
\def\topic{參考文獻　／　References}
\fontsize{11.30}{17.90}\selectfont\setlength{\parskip}{10.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}參考文獻　問題、早期結果與極值\par}
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [1]}　J. M. Wills (1967). Zwei Sätze über inhomogene diophantische Approximation von Irrationalzahlen. Monatsh. Math. 71(3):263–269. doi:\allowbreak{}\PTlink{https://doi.org/10.1007/BF01298332}{10.1007/\allowbreak{}BF01298332}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [2]}　U. Betke, J. M. Wills (1972). Untere Schranken für zwei diophantische Approximations-Funktionen. Monatsh. Math. 76(3):214. doi:\allowbreak{}\PTlink{https://doi.org/10.1007/BF01322924}{10.1007/\allowbreak{}BF01322924}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [3]}　T. W. Cusick (1973). View-obstruction problems. Aequationes Math. 9:165–170. doi:\allowbreak{}\PTlink{https://doi.org/10.1007/BF01832623}{10.1007/\allowbreak{}BF01832623}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [4]}　T. W. Cusick (1974). View-obstruction problems in n-dimensional geometry. J. Combin. Theory Ser. A 16(1):1–11. doi:\allowbreak{}\PTlink{https://doi.org/10.1016/0097-3165(74)90066-1}{10.1016/\allowbreak{}0097-3165(74)90066-1}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [5]}　T. W. Cusick, C. Pomerance (1984). View-obstruction problems, III. J. Number Theory 19(2):131–139. doi:\allowbreak{}\PTlink{https://doi.org/10.1016/0022-314X(84)90097-0}{10.1016/\allowbreak{}0022-314X(84)90097-0}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [6]}　T. Bohman, R. Holzman, D. Kleitman (2001). Six lonely runners. Electron. J. Combin. 8(2):R3. doi:\allowbreak{}\PTlink{https://doi.org/10.37236/1602}{10.37236/\allowbreak{}1602}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [7]}　J. Renault (2004). View-obstruction: a shorter proof for 6 lonely runners. Discrete Math. 287(1–3):93–101. doi:\allowbreak{}\PTlink{https://doi.org/10.1016/j.disc.2004.06.008}{10.1016/\allowbreak{}j.disc.2004.06.008}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [8]}　J. Barajas, O. Serra (2008). The lonely runner with seven runners. Electron. J. Combin. 15(1):R48. doi:\allowbreak{}\PTlink{https://doi.org/10.37236/772}{10.37236/\allowbreak{}772}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [9]}　L. Goddyn, E. B. Wong (2006). Tight instances of the lonely runner. Integers 6:A38.\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [10]}　T. Tao (2018). Some remarks on the lonely runner conjecture. Contrib. Discrete Math. 13(2). doi:\allowbreak{}\PTlink{https://doi.org/10.11575/cdm.v13i2.62728}{10.11575/\allowbreak{}cdm.v13i2.62728}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [11]}　N. Kravitz (2021). Barely lonely runners and very lonely runners. Combinatorial Theory 1. doi:\allowbreak{}\PTlink{https://doi.org/10.5070/C61055383}{10.5070/\allowbreak{}C61055383}\par

\clearpage

\pdfdest name{pg33} xyz
\def\topic{參考文獻　／　References}
\fontsize{11.30}{17.90}\selectfont\setlength{\parskip}{10.00pt}\abovedisplayskip=5pt\belowdisplayskip=5pt\abovedisplayshortskip=4pt\belowdisplayshortskip=4pt
{\sffamily\bfseries\fontsize{19.0}{25.1}\selectfont\color{ink}參考文獻　取時、有限檢查與形式化\par}
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [12]}　L. Rifford (2022). On the time for a runner to get lonely. Acta Appl. Math. 180:15. doi:\allowbreak{}\PTlink{https://doi.org/10.1007/s10440-022-00515-9}{10.1007/\allowbreak{}s10440-022-00515-9}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [13]}　T. Bohman, F. Peng (2022). Coprime mappings and lonely runners. Mathematika 68(3):784–804. doi:\allowbreak{}\PTlink{https://doi.org/10.1112/mtk.12131}{10.1112/\allowbreak{}mtk.12131}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [14]}　R. D. Malikiosis, F. Santos, M. Schymura (2025). Linearly-exponential checking is enough for the Lonely Runner Conjecture and some of its variants. Forum Math. Sigma 13:e164. doi:\allowbreak{}\PTlink{https://doi.org/10.1017/fms.2025.10107}{10.1017/\allowbreak{}fms.2025.10107} (arXiv:\PTlink{https://arxiv.org/abs/2411.06903}{2411.06903})\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [15]}　M. Rosenfeld (2026). The lonely runner conjecture holds for eight runners. Math. Comp. doi:\allowbreak{}\PTlink{https://doi.org/10.1090/mcom/4243}{10.1090/\allowbreak{}mcom/\allowbreak{}4243} (arXiv:\PTlink{https://arxiv.org/abs/2509.14111}{2509.14111}, 2025-09-17)\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [16]}　M. Rosenfeld (2025). The lonely runner conjecture holds for nine runners. arXiv:\PTlink{https://arxiv.org/abs/2512.01912}{2512.01912}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [17]}　T. Trakulthongchai (2026). Nine and ten lonely runners. Electron. J. Combin. 33(2):P2.46. doi:\allowbreak{}\PTlink{https://doi.org/10.37236/14972}{10.37236/\allowbreak{}14972} (arXiv:\PTlink{https://arxiv.org/abs/2511.22427}{2511.22427})\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [18]}　T. Sungkawichai, T. Trakulthongchai (2026). Eleven, twelve, and thirteen lonely runners. Math. Comp. doi:\allowbreak{}\PTlink{https://doi.org/10.1090/mcom/4304}{10.1090/\allowbreak{}mcom/\allowbreak{}4304} (arXiv:\PTlink{https://arxiv.org/abs/2604.23906}{2604.23906})\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [19]}　J. Allikvere (2026). Fourteen and fifteen lonely runners. arXiv:\PTlink{https://arxiv.org/abs/2609.02604v2}{2609.02604v2}（2026-09-24，預印本，尚未正式發表）。證書見 doi:\allowbreak{}\PTlink{https://doi.org/10.5281/zenodo.22066772}{10.5281/\allowbreak{}zenodo.22066772} 與 doi:\allowbreak{}\PTlink{https://doi.org/10.5281/zenodo.22667683}{10.5281/\allowbreak{}zenodo.22667683}。\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [20]}　V. Bonfioli (2026). The lonely runner conjecture for eight and nine runners: a kernel-checked proof. doi:\allowbreak{}\PTlink{https://doi.org/10.5281/zenodo.24359604}{10.5281/\allowbreak{}zenodo.24359604}\par
\par\hangindent=26pt\hangafter=1\raggedright {\sffamily\bfseries\color{ink} [21]}　D. H. Silver (2026). Unconditional computer-assisted proofs and Lean 4 verification of the lonely runner conjecture up to 18 runners. doi:\allowbreak{}\PTlink{https://doi.org/10.5281/zenodo.24641893}{10.5281/\allowbreak{}zenodo.24641893}。$N\le10$ 的無條件 Lean 內核證明模組 \mbox{\ttfamily\color{jade} LRC89} 見 doi:\allowbreak{}\PTlink{https://doi.org/10.5281/zenodo.25420817}{10.5281/\allowbreak{}zenodo.25420817}。$N\ge11$ 的 Lean 主定理以外部證書為假設。\par

\end{document}